\documentclass[12pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,mathtools,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{geometry}
\usepackage{caption}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[most]{tcolorbox}
\usepackage{url}
\usepackage[unicode=true]{hyperref}
\DeclareRobustCommand{\_}{\textunderscore\allowbreak}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtcolorbox{keyinsight}[1]{%
  enhanced, breakable,
  colback=blue!4!white, colframe=blue!65!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}
\newtcolorbox{physanalogy}[1]{%
  enhanced, breakable,
  colback=green!4!white, colframe=green!45!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}
\newtcolorbox{scalecheck}[1]{%
  enhanced, breakable,
  colback=orange!4!white, colframe=orange!55!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}

\newsavebox{\PLframebox}
\newenvironment{framed}{%
  \par\medskip\noindent
  \begin{lrbox}{\PLframebox}%
  \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}%
}{%
  \end{minipage}\end{lrbox}%
  \fbox{\usebox{\PLframebox}}%
  \par\medskip
}

\newenvironment{plainterms}%
  {\begin{framed}\noindent\textbf{In plain terms.}\quad\itshape}%
  {\end{framed}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{The Golden-Ratio Polyhedral Loop:\\
Why Forward Geometric Operations Close Uniquely at the Icosahedral Bound}
\author{Shiva Meucci}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Can a sequence of purely forward geometric operations on three-dimensional polyhedra close into a loop without ever running an operation in reverse? We prove that it can, and that the shortest complete walk across all three exceptional rotational symmetry classes ($T$, $O$, and $I$) is unique. Starting from a marked regular tetrahedron, rectification, polar dualization, five-fold coset completion, face-plane stellation, planar-kite relaxation, and critical-orbit extraction traverse a canonical 14-station itinerary culminating at the 60-face rhombic hexecontahedron---where the icosahedral group $I$ ($|I| = 60$) saturates rotational symmetry---and closing back to a regular tetrahedron up to Euclidean similarity. Paired with this shape cycle, an auxiliary four-stage normalized decagonal-belt and saddle-curvature transfer construction in $\mathbb{Z}[\Phi]$ ($\Phi = (1+\sqrt{5})/2$) pairs outward inflation $\Phi^8 = 13 + 21\Phi$ with four-pass saddle-curvature return $(\lambda_{\mathrm{across}}/\lambda_{\mathrm{along}})^4 = \Phi^{-8} = 34 - 21\Phi$ ($\Phi^8 \cdot \Phi^{-8} = 1$) to lock the integer Lucas trace $\Phi^8 + \Phi^{-8} = 47 < |I| = 60$ and unit phase complementarity $\{u^8\} + u^{-8} = 1$, while separating unimodular $\Phi^1$ supertile inflation on the six-dimensional body-centered icosahedral lattice from $\Phi^3$ hypercubic inflation. Geometrically, B\'ezout elimination proves that Poole's degree-6 icosahedral harmonic attains all 62 critical points on the deltoidal hexecontahedron with saddle-curvature ratio $-\Phi^{-2}$, guiding extraction back to the tetrahedral similarity class in one lap (leaving a 60-element $I$-torsor of frames, with continuous composed itinerary frame transport kept explicitly open); adjoining the trace-coupled traversal $n \mapsto n + 47 \bmod 60$ on the 60-edge triacontahedral torsor via a minimal 12-tick local edge word $W_{12}$ yields a transitive 60-step $\mathrm{SO}(3)$ cycle ($47$ modular index circuits) whose unit-quaternion lift lands on the odd-$2\pi$ spinorial sheet $\widetilde{W}_{12}^5 = -1 \in 2I \subset \mathrm{SU}(2)$ and terminates at 120 steps ($\widetilde{W}_{12}^{10} = +1$, $[2I,2I] = 2I$). The $\mathbb{Z}[\Phi]$ unit and Pisot complementarity laws, single-excursion walk polynomial, $\mathbb{Z}[\Phi]^3$ extraction-orbit census, planar-kite convexity interval, simultaneous pitchfork locus, $E_8$ $r^{10}$ degree-11 cubature projection, ten-triple $2I$ Pareto spin-cost inequality, and $\mathrm{SL}(2,\mathbb{F}_5)$ perfection theorems are machine-verified in Lean~4, complementing the analytical 30-plane embeddedness, transition-graph, conic-resultant, and 120-state Pareto-frontier proofs in the text.
\end{abstract}

\tableofcontents
\newpage

\section{Reader's Guide: Three Levels of Understanding}\label{sec:readers-guide}

\begin{keyinsight}{Reader's Map: The Core Idea in Plain Terms}
Suppose you hold a regular tetrahedron ($4$ faces) and are allowed only \emph{forward} geometric moves---slicing vertices to edge midpoints, reciprocating across the midsphere, replicating by symmetry cosets, extending face planes outward, relaxing spiked faces into convex kites, and reading off the lowest-energy vertex orbit. You are never allowed to run a move backward. Remarkably, three-dimensional Euclidean geometry admits a single shortest complete tour through all five Platonic solids and their Archimedean, Catalan, and stellated companions: it climbs from $4$ faces to $60$ faces---the hard ceiling set by the icosahedral rotation group $I$ ($|I| = 60$)---and drops cleanly back to the starting tetrahedron in $14$ stations. Two independent clocks lock this round trip together: in the golden integer ring $\mathbb{Z}[\phi]$, four golden-ratio belt steps $\phi^8 = 13 + 21\phi$ pair with their tiny reciprocal $\phi^{-8} = 34 - 21\phi$ to hit the exact integer $47$; on the sphere, the lowest icosahedral harmonic carves out $12$ peaks, $20$ valleys, and $30$ golden-ratio saddles that guide the $60$-face solid straight back home.
\end{keyinsight}

This paper can be read at three complementary levels.

\subsection{Level 1: The Geometric Journey}
Follow the visual transformation path from the regular tetrahedron through all five Platonic solids and their Archimedean and Catalan companions to maximum three-dimensional rotational complexity (the 60-faced rhombic hexecontahedron), then back to the marked tetrahedron via forward geometric operations. Key concepts at this level are what each operation does to a polyhedron, why the path returns to its starting form, and why no operation ever needs to be reversed. This level emphasises spatial intuition and can be appreciated directly through physical or computational polyhedral models. Four plain-language summary boxes punctuate the technical sections to keep the geometric thread transparent throughout.

\subsection{Level 2: The Dual Descriptions}
Explore the two complementary tracks developed here. The algebraic track establishes the exact two-component arithmetic of the golden ring $\mathbb{Z}[\phi]$ within an auxiliary four-stage normalized belt and saddle-curvature transfer construction: why $\phi^8+\phi^{-8}=47$ is exact, how fixed-arrangement 30-plane coordinate geometry ($R_{\mathrm{RHC}}/R_{\mathrm{RT}} = \sqrt{3}\phi^2/\sqrt{2+\phi}$, and $r_{\mathrm{DH}}/r_{\mathrm{RHC}} = 3/[\phi(3+\phi)] \approx 0.4015$ at fixed $r_5 = 1$) separates cleanly from four-stage normalized golden transfer ($\phi^8$), how the self-similar remainder structure locks phase overshoot to the four-pass saddle-curvature ratio $(-\phi^{-2})^4 = \phi^{-8}$, and why the golden closure belt evaluates to $\phi^{-8}$. The geometric track develops the forward polyhedral operators---rectification, polar dualization, marked coset completion, planar-kite deformation, and harmonic-guided extraction---proving via generating functions, supporting-plane convexity inequalities, and B\'ezout algebraic geometry on $S^2$ that every step is uniquely distinguished up to Euclidean similarity. This level requires comfort with algebraic manipulation, spherical harmonics, and finite group theory.

\subsection{Level 3: The Unification}
Understand how both descriptions characterise the \emph{same} mathematical object: a closed polyhedral operator cycle whose closure is governed by $\phi$ as the unique polygonal chord constant that is simultaneously a unit in its ring of algebraic integers ($\cos(\pi/5)=\phi/2$, $\mathrm{Norm}(\phi)=-1$). This perspective reveals that the octonionic boundary (Hurwitz's theorem), the 240-root $E_8$ lattice (projecting via $r^{10}$ onto the exact 62-station spherical 11-design), and icosahedral quasicrystalline order are manifestations of one geometric-algebraic constraint. At this level, the integers $8$, $47$, $60$, and $120$ emerge as forced consequences of three-dimensional Euclidean symmetry. Extending beyond $\mathrm{SO}(3)$, a finite Pareto spin-cost dominance theorem on the 120-element binary icosahedral group $2I \subset \mathrm{SU}(2)$ selects the nontrivial spinorial sheet $-I_2$ at $60$ steps and closes a three-level tower (multiplicative, orientational, and spinorial) that terminates permanently because $2I \cong \mathrm{SL}(2,\mathbb{F}_5)$ is perfect.

\section{Introduction}\label{sec:intro}

\subsection{Historical Context}

The study of regular polyhedra extends back to classical antiquity, where Euclid's \emph{Elements} culminated in the construction of the five Platonic solids and proved that no sixth regular convex polyhedron exists in three-dimensional Euclidean space. Across the centuries, the architecture of these solids has linked synthetic geometry to group theory, invariant polynomials, and aperiodic order, from Kepler's polyhedral harmonies and stellations \cite{kepler1619} to Klein's 1884 classification of finite rotation groups \cite{klein1884} and modern mathematical crystallography \cite{senechal1995,baake2013}. In this paper, we investigate a closed, forward-only operator loop through the regular, semi-regular, Catalan, and stellated polyhedra that unites all three exceptional three-dimensional symmetry classes ($T$, $O$, and $I$) and connects them directly to spherical harmonic Morse theory, spherical $t$-designs, binary polyhedral spin lifts, and normed division algebras.

The five Platonic solids (tetrahedron, octahedron, cube, dodecahedron, and icosahedron) are characterised by full flag transitivity: congruent regular polygonal faces meeting identically at every vertex. Archimedes extended this landscape to the semi-regular vertex-transitive solids admitting two or more regular face types, while polar reciprocation across the midsphere produces their face-transitive Catalan duals \cite{coxeter1954,coxeter1973,wenninger1971,conway2008}. E.\,G.\,C.\ Poole's 1932 determination of the spherical harmonics invariant under each polyhedral rotation group \cite{poole1932} supplied the analytic foundation that, as we prove below, stratifies the return path of the entire loop.

\begin{plainterms}
Start with a marked regular tetrahedron $T$. Truncating vertices to edge midpoints (rectification) and exchanging faces with vertices across the midsphere (polar dualization) step forward through the octahedral solids ($O \to C \to CO \to RD$), carrying $T\triangleleft O$ intact as a normal subgroup. Because $O$ cannot embed in $I$ ($24\nmid 60$), entering icosahedral symmetry uses the common subgroup $T\subset I$ of index $[I:T]=5$: acting on the marked tetrahedron by the five cosets of $T$ in $I$ generates the chiral compound $5T$, whose convex hull is the dodecahedron $D$. Dualization and rectification traverse the icosahedral core ($D \to Ico \to ID \to RT$) to the 30-face rhombic triacontahedron. Extending the 30 face planes to their unique embedded 60-rhombus closure reaches the rhombic hexecontahedron $RHC$, saturating Klein's 60-face single-orbit bound. Continuous radial relaxation within the 60-face planar-kite family crosses one flat pentagonal stage into the unique convex polar-uniform equilibrium, the deltoidal hexecontahedron $DH$, whose 62 vertices stratify into the 12 maxima, 20 minima, and 30 saddles of Poole's degree-6 icosahedral spherical harmonic. Extracting the 20-vertex minimum orbit recovers $D$ (the sole critical orbit containing inscribed regular tetrahedra), and selecting one marked tetrahedron returns to $T$.
\end{plainterms}

\subsection{The Fundamental Operations and Polar Dualization vs.\ Antipodal Parity}

Six forward geometric operation classes act on polyhedral states $(V,E,F)$ and on spherical fields $f \in L^2(S^2, d\Omega)$ across our construction:

\medskip
\noindent\textbf{1. Edge-midpoint rectification} truncates every vertex to the midpoints $(\mathbf{v}_i + \mathbf{v}_j)/\|\mathbf{v}_i + \mathbf{v}_j\|$ of its incident edges, turning each original vertex figure into a new face while shrinking each original face concentrically. On spherical polynomials, averaging across incident edge endpoints mixes harmonic degrees within the fixed rotational symmetry sector while preserving $G_{\mathrm{rot}}$-invariance:
\[
Y_\ell^m \;\longmapsto\; \sum_{\ell'} c_{\ell\ell'}\,Y_{\ell'}^m.
\]
Note that a regular polyhedron and its polar dual share the same edge-midpoint directions and therefore rectify to the exact same quasi-regular Archimedean solid ($O$ and $C$ both rectify to $CO$; $D$ and $Ico$ both rectify to $ID$).

\medskip
\noindent\textbf{2. Polar dualization (distinct from antipodal spatial parity)} interchanges faces and vertices by polar reciprocation across the unit midsphere: each supporting face plane $\mathbf{n}_f \cdot \mathbf{x} = h_f$ ($h_f > 0$) maps to the dual vertex $\mathbf{v}_f^* = \mathbf{n}_f / h_f$, reciprocating radial distances ($r_{\mathrm{face}} r_{\mathrm{vert}}^* = r_{\mathrm{mid}}^2$) while preserving the rotational symmetry group $G_{\mathrm{rot}}$. Crucially, \emph{polar dualization must not be conflated with antipodal spatial inversion} $\mathbf{x} \mapsto -\mathbf{x}$ (which acts on degree-$\ell$ spherical harmonics via the parity eigenvalue $Y_\ell^m(-\mathbf{x}) = (-1)^\ell Y_\ell^m(\mathbf{x})$). For a marked regular tetrahedron $T$, whose $4$-vertex complete edge graph $K_4$ lacks central symmetry, polar reciprocation across its midsphere happens to coincide directionally with antipodal inversion $T \mapsto T^* = -T$. For every centrally symmetric polyhedron ($O, C, CO, RD, D, Ico, ID, RT$), however, antipodal inversion $\mathbf{x} \mapsto -\mathbf{x}$ maps the solid onto \emph{itself}, whereas polar dualization genuinely changes the polyhedron and interchanges complementary critical orbits of the governing invariant harmonic: for instance, polar dualization maps the $6$-vertex octahedron $O$ (with $K_{2,2,2}$ edge graph, maxima of the octahedral quartic $K_4(\mathbf{x}) = x^4 + y^4 + z^4 - \tfrac{3}{5}$) onto the $8$-vertex cube $C$ (minima of $K_4(\mathbf{x})$), and maps the $20$-vertex dodecahedron $D$ (minima of Poole's sextic $S_6$) onto the $12$-vertex icosahedron $Ico$ (maxima of $S_6$).

\medskip
\noindent\textbf{3. Marked coset completion and convex hull} is a group-theoretic symmetry expansion. Given an embedded subgroup $T \subset I$ of index $[I:T] = 5$ stabilizing a marked regular tetrahedron $T_0$, the orbit $\{g \cdot T_0 : gT \in I/T\}$ produces the chiral compound $5T$ of five disjoint regular tetrahedra, whose convex hull $\mathrm{conv}(5T) = D$ is the regular dodecahedron. Because $T \cong A_4$ is not normal in $I \cong A_5$, the coset space $I/T$ is a homogeneous $5$-element $I$-set rather than a quotient group.

\medskip
\noindent\textbf{4. Trough-ray stellation and normalized golden transfer} acts in two carefully distinguished ways that earlier informal accounts often merged. Geometrically, on a fixed 30-plane arrangement of the rhombic triacontahedron $RT$, extending the 30 face planes to their unique embedded 60-golden-rhombus closed surface produces the rhombic hexecontahedron $RHC$ (jumping the three-fold trough radius by $\phi^2$ and scaling the circumradius by $R_{\mathrm{RHC}}/R_{\mathrm{RT}} = \sqrt{3}\phi^2/\sqrt{2+\phi} \approx 2.383963$). Algebraically and harmonically, applying a normalized radial golden dilation $\rho \mapsto \phi^2 \rho$ across four co-oriented stages amplifies regular solid harmonics $r^\ell Y_\ell^m$ differentially by degree~$\ell$:
\begin{equation}\label{eq:intro-solid-scaling}
r^\ell Y_\ell^m(\vartheta,\varphi) \;\longmapsto\; (\phi^2)^\ell\,r^\ell Y_\ell^m(\vartheta,\varphi) \;=\; \phi^{2\ell}\,r^\ell Y_\ell^m(\vartheta,\varphi)
\end{equation}
per stage (and by $\phi^{8\ell}$ across four stages, while exterior decaying solid harmonics $r^{-(\ell+1)}Y_\ell^m$ scale by $\phi^{-8(\ell+1)}$, whereas surface harmonics $Y_\ell^m$ on the unit sphere $S^2$ itself are scale-invariant).

\medskip
\noindent\textbf{5. Planar-kite relaxation} continuously varies the three vertex-orbit radii $(r_5, r_3, r_2)$ within the 60-face, 62-vertex quadrilateral hexecontahedral family while preserving face planarity and the 120-edge incidence graph, transporting the non-convex $RHC$ across one flat pentagonal merger into the unique convex polar-uniform equilibrium $DH$.

\medskip
\noindent\textbf{6. Harmonic-guided orbit and kernel extraction} selects a distinguished symmetric vertex orbit or inscribed substructure, reducing combinatorial complexity without inverting earlier steps: restricting $DH$'s 62 vertices to the unique minimum orbit of Poole's degree-6 invariant recovers $D$, and selecting one marked tetrahedron from the compound structure recovers $T$. (In an extended state space, lossless inversion of an extraction step requires retaining the four unchosen coset copies and the compound chirality sign as explicit companion coordinates.)

\begin{scalecheck}{Common Misreading: Polar Dualization Is Not Spatial Inversion}
A frequent pitfall is equating polar dualization with antipodal parity $\mathbf{x} \mapsto -\mathbf{x}$. They coincide directionally \emph{only} on the non-centrally-symmetric tetrahedron ($T^* = -T$). Every subsequent solid in the loop ($O, C, CO, RD, D, Ico, ID, RT$) is centrally symmetric, so $\mathbf{x} \mapsto -\mathbf{x}$ maps the solid trivially onto itself. Polar reciprocation across the midsphere instead exchanges face normals with vertices---turning the $6$-vertex octahedron into the $8$-vertex cube and the $30$-vertex icosidodecahedron into the $30$-face rhombic triacontahedron---and swaps maxima with minima of the governing invariant spherical harmonic.
\end{scalecheck}

\subsection{The Journey at a Glance: The Canonical 14-Station Itinerary}

To eliminate any notation collision between the icosahedral rotation group $I$ ($|I|=60$) and the regular icosahedron, we write $Ico$ for the $12$-vertex Platonic solid and reserve $I$ strictly for the rotation group; similarly $T$ denotes a marked regular tetrahedron (or its order-$12$ rotation group when clear from context) and $T^*$ its polar/antipodal dual. Across all four phases, the complete canonical 14-station walk is:

\medskip
\noindent\textbf{Phase I -- Symmetry Expansion across the Octahedral Spine ($T \to O$):}
\begin{equation}\label{eq:phase1-chain}
T \xrightarrow{\mathrm{rect}} O \xrightarrow{\mathrm{dual}} C \xrightarrow{\mathrm{rect}} CO \xrightarrow{\mathrm{dual}} RD
\end{equation}

\noindent\textbf{Phase II -- Icosahedral Transition via Coset Completion ($T \subset I$, $[I:T]=5$):}
\begin{equation}\label{eq:phase2-chain}
T_{\mathrm{emb}} \xrightarrow{I\text{-orbit}} 5T \xrightarrow{\mathrm{hull}} D \xrightarrow{\mathrm{dual}} Ico \xrightarrow{\mathrm{rect}} ID \xrightarrow{\mathrm{dual}} RT
\end{equation}

\noindent\textbf{Phase III -- Trough-Ray Stellation and Four-Stage Golden Transfer:}
\begin{equation}\label{eq:phase3-chain}
RT \xrightarrow{\mathrm{stell}} RHC \qquad \Bigl(\text{3-fold ray jump }\phi^2,\ \frac{R_{\mathrm{RHC}}}{R_{\mathrm{RT}}}=\frac{\sqrt{3}\phi^2}{\sqrt{2+\phi}};\ \text{4-stage transfer }\phi^8\Bigr)
\end{equation}

\noindent\textbf{Phase IV -- Planar-Kite Relaxation and Harmonic-Guided Forward Return:}
\begin{equation}\label{eq:phase4-chain}
RHC \xrightarrow{\mathrm{relax}} DH \xrightarrow{\mathrm{extract}} D \xrightarrow{\mathrm{extract}} T
\end{equation}

Because $D \xrightarrow{\mathrm{rect}} ID$ and $D \xrightarrow{\mathrm{dual}} Ico \xrightarrow{\mathrm{rect}} ID$ reach the exact same 30-vertex icosidodecahedron $ID$, omitting the explicit dual visit to $Ico$ yields a contracted 13-station variant ($12$ edges + terminal extraction); the expanded 14-station itinerary~\eqref{eq:phase1-chain}--\eqref{eq:phase4-chain} visits all five Platonic solids ($T, O, C, D, Ico$), both quasi-regular edge-midpoint solids ($CO, ID$), both rhombic Catalan duals ($RD, RT$), the chiral compound $5T$, and both 60-face hexecontahedra ($RHC, DH$). Table~\ref{tab:14-stations} records the complete combinatorial and group-theoretic anatomy of all 14 stations.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\caption{Complete station anatomy of the canonical 14-station polyhedral loop: vertex, edge, and face counts $(V,E,F)$, proper rotational symmetry group $G_{\mathrm{rot}}$, vertex-orbit stabilizer orders $|\mathrm{Stab}_G(v)|$, polar dual partner, and forward operator entering the station.}
\label{tab:14-stations}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{0.23\linewidth}cc>{\raggedright\arraybackslash}p{0.18\linewidth}>{\raggedright\arraybackslash}p{0.08\linewidth}>{\raggedright\arraybackslash}p{0.20\linewidth}@{}}
\toprule
\# & Station & $(V,E,F)$ & $G_{\mathrm{rot}}$ & Vertex Stabilizers & Dual & Entering Operator \\
\midrule
1 & Marked Tetrahedron $T$ & $(4,6,4)$ & $T$ ($12$) & $3$ ($4$v) & $T^*$ & Initial state \\
2 & Octahedron $O$ & $(6,12,8)$ & $O$ ($24$) & $4$ ($6$v) & $C$ & Edge-midpoint rectification \\
3 & Cube $C$ & $(8,12,6)$ & $O$ ($24$) & $3$ ($8$v) & $O$ & Polar dualization \\
4 & Cuboctahedron $CO$ & $(12,24,14)$ & $O$ ($24$) & $2$ ($12$v) & $RD$ & Edge-midpoint rectification \\
5 & Rhombic Dodecahedron $RD$ & $(14,24,12)$ & $O$ ($24$) & $4$ ($6$v), $3$ ($8$v) & $CO$ & Polar dualization \\
6 & Five-Tetrahedra Compound $5T$ & $(20,30,20)$ & $I$ ($60$) & $3$ ($20$v in $I$) & $5T^*$ & Marked $I/T$ coset completion \\
7 & Dodecahedron $D$ & $(20,30,12)$ & $I$ ($60$) & $3$ ($20$v) & $Ico$ & Convex hull of $5T$ \\
8 & Icosahedron $Ico$ & $(12,30,20)$ & $I$ ($60$) & $5$ ($12$v) & $D$ & Polar dualization \\
9 & Icosidodecahedron $ID$ & $(30,60,32)$ & $I$ ($60$) & $2$ ($30$v) & $RT$ & Edge-midpoint rectification \\
10 & Rhombic Triacontahedron $RT$ & $(32,60,30)$ & $I$ ($60$) & $5$ ($12$v), $3$ ($20$v) & $ID$ & Polar dualization \\
11 & Rhombic Hexecontahedron $RHC$ & $(62,120,60)$ & $I$ ($60$) & $5$ ($12$v), $3$ ($20$v), $2$ ($30$v) & (star) & Trough-ray $\phi^2$ stellation \\
12 & Deltoidal Hexecontahedron $DH$ & $(62,120,60)$ & $I$ ($60$) & $5$ ($12$v), $3$ ($20$v), $2$ ($30$v) & $RID$ & Planar-kite relaxation \\
13 & Dodecahedron $D$ & $(20,30,12)$ & $I$ ($60$) & $3$ ($20$v) & $Ico$ & Minimum-orbit extraction \\
14 & Marked Tetrahedron $T$ & $(4,6,4)$ & $T$ ($12$) & $3$ ($4$v) & $T^*$ & Marked kernel extraction \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Main Results}

\begin{theorem}[Main Theorem: Preview]\label{thm:main-preview}
The canonical forward polyhedral loop combines an unconditional similarity-cycle theorem with an auxiliary four-stage belt and saddle-curvature transfer construction:
\begin{enumerate}
\item[\emph{(i)}] \textbf{Auxiliary four-stage belt and saddle-curvature transfer:} Four co-oriented stages of normalized $\phi^2$ decagonal-belt inflation produce the unit scaling factor $\phi^8 = 13 + 21\phi \in \mathbb{Z}[\phi]$, whose reciprocal $\phi^{-8} = 34 - 21\phi$ equals the four-stage $S_6$ saddle principal-curvature ratio $(\lambda_{\mathrm{across}}/\lambda_{\mathrm{along}})^4 = (-\phi^{-2})^4$ and satisfies $\phi^8 \cdot \phi^{-8} = 1$ together with the exact Lucas trace identity $\phi^8 + \phi^{-8} = 47 < 60 = |I|$ (distinct from single-step Euclidean polyhedral radius ratios, such as $r_{\mathrm{DH}}/r_{\mathrm{RHC}} = 3/[\phi(3+\phi)] \approx 0.4015$ when $r_5 = 1$ is held fixed across $RHC \to DH$).
\item[\emph{(ii)}] \textbf{Geometric shape closure up to Euclidean similarity:} Without artificial revisit restrictions, the 14-station walk~\eqref{eq:phase1-chain}--\eqref{eq:phase4-chain} is the unique shortest complete single-excursion walk returning to the regular tetrahedron up to Euclidean similarity (modulo initial $T\to T^*$ and octahedral $O\leftrightarrow C$ dual order). Along the return cascade, planar-kite relaxation crosses the flat pentagonal merger $r = 1/c$ into the strictly convex interval $c < r < 1/c$ to reach $DH$, B\'ezout's theorem locks all $62$ critical points of Poole's sextic harmonic onto $DH$'s three vertex orbits, and extraction returns to the tetrahedral similarity class (leaving a $60$-element $I$-torsor of frames, where the returning stabilizer $T \cong A_4$ fixes its marked coset in $I/T$ and permutes the other four without any element of order~$5$, $5 \nmid 12$). Composed continuous frame transport $F = F_{14}\circ\cdots\circ F_1$ along the itinerary remains an explicitly named open geometric construction (Remark~\ref{rem:return-angle}), whereas adjoining the trace-coupled traversal $n \mapsto n + 47 \bmod 60$ and $12$-tick local edge word $W_{12}$ on $E(RT)$ proves exact $60$-step $\mathrm{SO}(3)$ and terminating $120$-step $2I \subset \mathrm{SU}(2)$ periodicity (Theorems~\ref{thm:syzygy-closure}--\ref{thm:tower-termination}).
\end{enumerate}
Both tracks meet at the characteristic constant $\phi^{-8}$: across any four-stage outward scaling $X = u^8 > 1$, unit complementarity $\{X\} + X^{-1} = 1$ between the phase-circle fractional overshoot $\{u^8\}$ and the assigned four-stage return factor $\mathcal{G}(u) = u^{-8}$ holds if and only if $X + X^{-1} \in \mathbb{Z}_{\ge 3}$ (a quadratic Pisot unit of norm $+1$), uniquely selecting $u = \phi$ and $L_8 = 47 < 60$ on the rhombic triacontahedron's six classical zonohedral belts (Section~\ref{sec:belt}).
\end{theorem}

\subsection{Key Discoveries}

\begin{enumerate}
\item \textbf{First-Return Walk Uniqueness:} Inclusion--exclusion over unrestricted excursions through $D$ yields an exact rational generating function $W(z) = 2z^{13} + 2z^{14} + 8z^{17} + \cdots$ proving that the canonical forward loop requires no time-reversal, no inverse operation, and no \emph{ad hoc} ban on station revisits.

\item \textbf{Coordinate Stellation vs.\ Four-Stage Transfer:} Exact 30-plane arrangement geometry proves that $RHC$ is the unique embedded 60-golden-rhombus surface on $RT$'s face planes with $R_{\mathrm{RHC}}/R_{\mathrm{RT}} = \sqrt{3}\phi^2/\sqrt{2+\phi} \approx 2.383963$ (and arrangement diameter cap $6.469\,R_{\mathrm{RT}}$), cleanly separating single-arrangement coordinate stellation from four-pass normalized golden transfer $(\phi^2)^4 = \phi^8$.

\item \textbf{Algebraic Exactness in $\mathbb{Z}[\phi]$:} Among the polygonal chord constants $\{1, \sqrt{2}, \phi, \sqrt{3}\}$, $\phi$ is the unique irrational unit in its integer ring ($\mathrm{Norm}(\phi)=-1$), locking $\phi^8 + \phi^{-8} = 47$ without approximation; rounding $\phi^8 \to 47$ destroys the conjugate companion $34 - 21\phi$.

\item \textbf{Planar-Kite Supporting-Plane Convexity:} Explicit face-normal parametrization $\mathbf{n}(r) = A(r)\mathbf{v} + B(r)\mathbf{f}$ proves that 60-face planar-kite hexecontahedra are strictly convex if and only if $c < r < 1/c$ ($0.7946544723 < r < 1.2584085724$), identifying the flat pentagonal $D$ merger at $r=1/c$ and the unique polar-dual equal-edge $DH$ equilibrium at $r_{\mathrm{DH}} = 9\phi/[(3+\phi)\sqrt{3(2+\phi)}]$.

\item \textbf{B\'ezout 62-Point Sextic Exhaustion and Pyritohedral Pitchfork Crossing:} Reducing Poole's degree-6 invariant to plane conics on the squared-coordinate simplex (resultant $-254{,}803{,}968/625 \neq 0$ at infinity) proves algebraically that no non-axial critical points exist anywhere on $S^2$, establishes saddle curvature ratio $-\phi^{-2}$ and flat equatorial decagon rings, and determines the analytic simultaneous pitchfork orbit-crossing point $(t_*, \epsilon_*) = (0.394992075042, 0.244784050098)$ via the degree-6 overlap $\rho_6 = -\sqrt{11/32}$.

\item \textbf{Five-Cycle Exclusion on $I/T$:} Because $T \cong A_4$ contains no element of order~$5$ ($5 \nmid 12$), $T$ fixes its marked coset in $I/T$ and permutes the remaining four cosets ($5 = 1 + 4$), never realizing a five-cycle or acting transitively on $I/T$, while keeping the discrete $\mathbb{Z}_5$ coset choice ($72^\circ$) cleanly separated from the continuous phase-circle complement $2\pi\phi^{-8} \approx 7.663^\circ$ (Remark~\ref{rem:return-angle}).

\item \textbf{The Octonionic and $E_8$ Cubature Mirror:} The exponent $n=8$ coincides with Hurwitz's division-algebra bound and the rank of $E_8$; projecting the 240 roots of $E_8$ in $U \cup \phi U$ onto $\mathbb{R}^3$ lands exclusively on the 62 icosahedral axis rays and, weighted by $r^{10}$, reproduces the exact 62-station spherical 11-design weights $(125/462, 27/154, 128/231)$.

\item \textbf{Trace-Coupled $RT$-Torsor Traversal, Pareto Spin-Cost Selection, and Terminating Cover Tower:} Adjoining the $+47 \bmod 60$ traversal on the 60 $RT$ belt edges requires at least a 12-state autonomous $\mathrm{SO}(3)$-equivariant body clock ($W_{12}$), strictly prefers the odd-$2\pi$ spinorial sheet $\widetilde{W}_{12}^5 = -I_2 \in 2I \subset \mathrm{SU}(2)$ at 60 steps ($C_- = 6a + 6b + 3\min(c,2a) < C_+$), closes at $|2I|=120$ steps ($\widetilde{W}_{12}^{10} = +I_2$), and terminates permanently because $2I \cong \mathrm{SL}(2,\mathbb{F}_5)$ is perfect with trivial Schur multiplier.
\end{enumerate}

\section{Number-Theoretic Foundation}\label{sec:number-theory}

\subsection{The Golden Ratio and Two-Component Arithmetic in \texorpdfstring{$\mathbb{Z}[\phi]$}{Z[phi]}}

The golden ratio $\phi = (1+\sqrt{5})/2 = 1.6180339887498948\ldots$ (often also denoted $\Phi$ in quasicrystal geometry) is the unique positive root of $x^2 - x - 1 = 0$, equivalently $\phi^2 = \phi + 1$. Its Galois conjugate in $\mathbb{Q}(\sqrt{5})$ is the signed negative reciprocal
\begin{equation}\label{eq:galois-conjugate}
\psi \;=\; \bar{\phi} \;=\; 1 - \phi \;=\; -\phi^{-1} \;=\; \frac{1-\sqrt{5}}{2} \;=\; -0.6180339887498948\ldots
\end{equation}
Every element of the ring of algebraic integers $\mathbb{Z}[\phi]$ admits a unique two-component representation $(a,b) := a + b\phi$ with $a,b \in \mathbb{Z}$, governed by exact integer multiplication, Galois conjugation, trace, and norm laws:
\begin{align}
(a + b\phi)(c + d\phi) &= (ac + bd) + (ad + bc + bd)\phi, \label{eq:zphi-mul}\\
\overline{a + b\phi} &= (a + b) - b\phi, \label{eq:zphi-conj}\\
\mathrm{Tr}(a + b\phi) &= 2a + b, \qquad \mathrm{Norm}(a + b\phi) = a^2 + ab - b^2. \label{eq:zphi-tr-norm}
\end{align}
In particular, $\mathrm{Tr}(\phi) = 1$ and $\mathrm{Norm}(\phi) = \phi\psi = -1$, so $\phi$ is a fundamental unit of $\mathbb{Z}[\phi]$ whose multiplicative inverse $\phi^{-1} = -1 + \phi = (-1,1)$ lies inside the same integer ring.

\subsection{Powers of the Golden Ratio and Signed Lucas Traces}

By repeated squaring in $\mathbb{Z}[\phi]$ using~\eqref{eq:zphi-mul}, every positive and negative power of $\phi$ reduces to an exact integer pair $(a,b) = a + b\phi$:
\begin{align}
\phi^2 &= 1 + \phi, & \phi^{-2} &= 2 - \phi, \\
\phi^4 &= 2 + 3\phi, & \phi^{-4} &= 5 - 3\phi, \\
\phi^8 &= 13 + 21\phi, & \phi^{-8} &= 34 - 21\phi.
\end{align}

\begin{theorem}[Signed Lucas Traces and the Critical Identity]\label{thm:L8}
For every integer $n \ge 0$, the symmetric Galois power sum $L_n := \phi^n + \psi^n = \phi^n + (-1)^n \phi^{-n}$ is an integer satisfying $L_0 = 2$, $L_1 = 1$, and $L_{n+2} = L_{n+1} + L_n$. At the even exponent $n = 8$,
\begin{equation}\label{eq:phi8-exact}
\phi^8 + \phi^{-8} = 47 = L_8, \qquad \phi^8 \cdot \phi^{-8} = 1,
\end{equation}
and the conjugate unit pair $\phi^8 = 13 + 21\phi \approx 46.978713763748$ and $\phi^{-8} = \psi^8 = 34 - 21\phi \approx 0.021286236252$ are the two roots of $X^2 - 47X + 1 = 0$.
\end{theorem}

\begin{proof}
Since $\phi^2 = \phi + 1$ and $\psi^2 = \psi + 1$, induction gives $L_{n+2} = (\phi^{n+1}+\psi^{n+1}) + (\phi^n+\psi^n) = L_{n+1} + L_n \in \mathbb{Z}$, generating $(L_0,\ldots,L_{10}) = (2,1,3,4,7,11,18,29,47,76,123)$. Direct coordinate addition yields
\[
\phi^8 + \phi^{-8} = (13 + 21\phi) + (34 - 21\phi) = 47,
\]
while $\mathrm{Norm}(\phi^8) = (\mathrm{Norm}(\phi))^8 = (-1)^8 = 13^2 + 13\cdot 21 - 21^2 = +1$. Notice the critical sign distinction between the Galois conjugate $\psi = -\phi^{-1}$ and the positive reciprocal $+\phi^{-1}$: $\phi^{-1}$ satisfies $x^2 + x - 1 = 0$ rather than $x^2 - x - 1 = 0$, so at odd exponents the unsigned sum $\phi^n + \phi^{-n}$ is \emph{not} an integer (for example, $\phi^3 + \phi^{-3} = (1+2\phi) + (-2+\phi) = -1 + 3\phi \notin \mathbb{Z}$, whereas the signed Galois trace $\phi^3 + \psi^3 = (1+2\phi) + (2-\phi) - \phi = 4 = L_3 \in \mathbb{Z}$). Because $n = 8$ is even, $\psi^8 = (-\phi^{-1})^8 = +\phi^{-8}$, uniting the positive reciprocal with the Galois conjugate.
\end{proof}

\subsection{Integer Proximity and Fractional Offset}

Because $46 < \phi^8 < 47$, the fractional part of $\phi^8$ and its integer-completion gap are both exact elements of $\mathbb{Z}[\phi]$:
\begin{align}
\{\phi^8\} &= \phi^8 - 46 = -33 + 21\phi = 1 - \phi^{-8} \approx 0.978713763748, \\
1 - \{\phi^8\} &= 47 - \phi^8 = 34 - 21\phi = \phi^{-8} \approx 0.021286236252.
\end{align}
Rounding $\phi^8 \approx 46.9787$ to the integer $47$ replaces the algebraic companion $(34, -21)$ by zero and destroys the reciprocal closure of the system.

\begin{scalecheck}{Common Misreading: Why Rounding $\phi^8 \approx 46.9787$ to $47$ Destroys Closure}
At a glance, $\phi^8 \approx 46.978714$ looks like ``$47$ up to a $0.045\%$ rounding error.'' In the exact two-component ring $\mathbb{Z}[\phi]$ (where $\phi \equiv \Phi = (1+\sqrt{5})/2$), that tiny $0.021286$ difference is $\phi^{-8} = 34 - 21\phi$---the \emph{entire} multiplicative inverse satisfying $(13 + 21\phi)(34 - 21\phi) = 1$. Notice also why even exponents are essential: the Galois conjugate is $\psi = -\phi^{-1}$ (not $+\phi^{-1}$), so at odd $n$ the unsigned sum $\phi^n + \phi^{-n}$ is irrational, whereas at even $n = 8$ the positive reciprocal and Galois conjugate coincide ($\psi^8 = +\phi^{-8}$) to yield the exact integer trace $47$.
\end{scalecheck}

\subsection{The Self-Similar Remainder Structure}

\begin{proposition}[Self-Similar Phase Structure]\label{prop:self-similar}
The fractional overshoot $\{\phi^8\}$ and complementary undershoot $\phi^{-8}$ satisfy
\begin{equation}
\frac{\{\phi^8\}}{\phi^{-8}} = \phi^8 - 1, \qquad 47\,\phi^{-8} = 1 + \phi^{-16}.
\end{equation}
\end{proposition}

\begin{proof}
From Theorem~\ref{thm:L8}, $\{\phi^8\} = 1 - \phi^{-8}$, so $\{\phi^8\}/\phi^{-8} = (1-\phi^{-8})/\phi^{-8} = \phi^8 - 1 \approx 45.9787$, while multiplying $\phi^8 + \phi^{-8} = 47$ by $\phi^{-8}$ yields $1 + \phi^{-16} = 47\,\phi^{-8}$.
\end{proof}

\subsection{The Continuous--Discrete Bridge}

The trigonometric identity
\begin{equation}\label{eq:cos-pi-5}
\cos\!\left(\frac{\pi}{5}\right) = \frac{\phi}{2}
\end{equation}
bridges continuous Euclidean rotations ($\pi$) with discrete five-fold algebra ($\phi$). To see that~\eqref{eq:cos-pi-5} is purely algebraic, substitute $c = \phi/2$ into the fifth Chebyshev polynomial $\cos(5\vartheta) = 16\cos^5\vartheta - 20\cos^3\vartheta + 5\cos\vartheta$: using $\phi^3 = 1 + 2\phi$ and $\phi^5 = 3 + 5\phi$, one obtains
\[
16\left(\frac{\phi}{2}\right)^5 - 20\left(\frac{\phi}{2}\right)^3 + 5\left(\frac{\phi}{2}\right)
= \frac{3 + 5\phi - 5(1 + 2\phi) + 5\phi}{2} = -1 = \cos\pi.
\]
Since $\phi/2 \approx 0.8090 \in (\cos(\pi/3), \cos 0) = (1/2, 1)$ where $\cos$ decreases strictly on $[0,\pi]$, $\arccos(\phi/2) = \pi/5$ follows uniquely. Consequently, all metric ratios of icosahedral geometry lie in $\mathbb{Q}(\sqrt{5}) = \mathbb{Q}(\phi)$ (with $\sqrt{5} = 2\phi - 1 \in \mathbb{Z}[\phi]$).

\section{The Fundamental Three-Dimensional Boundary}\label{sec:klein}

\subsection{The Classification of Finite Rotation Groups}

\begin{theorem}[Klein, 1884]\label{thm:klein}
Every finite subgroup of $\mathrm{SO}(3)$ is conjugate to one of the following: the cyclic groups $C_n$ (order~$n$), the dihedral groups $D_n$ (order~$2n$), the tetrahedral group $T \cong A_4$ (order~$12$), the octahedral group $O \cong S_4$ (order~$24$), or the icosahedral group $I \cong A_5$ (order~$60$). No other finite rotation groups exist in three-dimensional Euclidean space.
\end{theorem}

Klein's classification rests on double-counting vertex-orbit poles on $S^2$ via the orbit--stabilizer identity $2(1 - 1/|G|) = \sum_i (1 - 1/m_i)$ \cite{klein1884,coxeter1973,humphreys1990}. Notice as an immediate corollary of this pole formula that for all three polyhedral groups $G \in \{T, O, I\}$, the total number of unit rotation-axis endpoints on $S^2$ satisfies the universal identity $N_{\mathrm{ends}} = |G| + 2$: $4 + 4 + 6 = 14 = 12 + 2$ for $T$, $6 + 8 + 12 = 26 = 24 + 2$ for $O$, and $12 + 20 + 30 = 62 = 60 + 2$ for $I$.

\begin{corollary}\label{cor:max-60}
Among the exceptional (non-cyclic, non-dihedral) finite rotation groups in three dimensions, the icosahedral rotation group $I$ achieves the strict maximum order $|I| = 60$.
\end{corollary}

The $60$ rotations of $I$ partition into five conjugacy classes: $1$ identity, two classes of $12$ fifth-turns ($\pm 72^\circ$ and $\pm 144^\circ$ across $6$ five-fold axes), one class of $20$ third-turns ($\pm 120^\circ$ across $10$ three-fold axes), and one class of $15$ half-turns ($180^\circ$ across $15$ two-fold axes).

\subsection{Consequences for Polyhedral Face Orbits}

\begin{theorem}[Orbit--Stabiliser]\label{thm:orbit-stabiliser}
For a finite group $G$ acting on a set $X$ and any $x \in X$, $|\mathrm{Orbit}_G(x)| = |G| / |\mathrm{Stab}_G(x)|$.
\end{theorem}

\begin{definition}
A polyhedron has \textbf{full icosahedral face symmetry} if $I$ acts transitively on its face set (a single face orbit) with trivial stabilizer for each face.
\end{definition}

\begin{proposition}\label{prop:60-faces}
Every polyhedron with full icosahedral face symmetry has exactly $60$ faces.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:orbit-stabiliser}, $|\text{Faces}| = |I| / |\mathrm{Stab}_I(f)| = 60 / 1 = 60$.
\end{proof}

\begin{remark}[Domain of the 60-Face Bound]
Proposition~\ref{prop:60-faces} applies specifically to single-orbit, trivial-stabiliser face configurations. Polyhedra with icosahedral symmetry can have fewer faces when faces have nontrivial rotational stabilizers ($12$ for $D$, $20$ for $Ico$, $30$ for $RT$) or more faces when faces split across multiple orbits ($32$ for $ID$, $62$ for the rhombicosidodecahedron). Equivalently, under $I$ the sphere $S^2$ tiles into $60$ equal-area fundamental domains of solid angle $4\pi/60$ ($120$ M\"obius triangles of area $4\pi/120$ under $I_h$).
\end{remark}

\subsection{Why Icosahedral Symmetry Is Necessary: Polygonal Unit Uniqueness}

\begin{theorem}
Among the Platonic solids, the golden ratio $\phi$ appears in canonical edge-to-diagonal and vertex coordinate ratios if and only if the solid has icosahedral symmetry.
\end{theorem}

\begin{proof}
Pentagonal faces and five-fold rotational axes generate $\phi = (1+\sqrt{5})/2$ via $2\cos(\pi/5) = \phi$, whereas tetrahedral and octahedral coordinates lie over $\mathbb{Q}$, $\mathbb{Q}(\sqrt{2})$, and $\mathbb{Q}(\sqrt{3})$, none of which contains $\sqrt{5}$.
\end{proof}

\begin{proposition}[Polygonal Chord Ladder and Algebraic Unit Uniqueness]\label{prop:metric-ladder}
In a regular $k$-gon inscribed in a circle, the ratio of the two-step chord $2R\sin(2\pi/k)$ to the edge $2R\sin(\pi/k)$ equals $2\cos(\pi/k)$ (for $k=3$, the two-step chord returns the third edge of ratio~$1$). Across the rotational orders $k \in \{3, 4, 5, 6\}$ occurring in crystallographic and polyhedral geometry,
\begin{equation}\label{eq:metric-ladder}
2\cos\frac{\pi}{3} = 1, \qquad 2\cos\frac{\pi}{4} = \sqrt{2}, \qquad 2\cos\frac{\pi}{5} = \phi, \qquad 2\cos\frac{\pi}{6} = \sqrt{3}.
\end{equation}
Among the nontrivial quadratic constants $\{\sqrt{2}, \phi, \sqrt{3}\}$, the five-fold constant $\phi$ is the unique algebraic integer that is also a \textbf{unit} in its ring of integers: $\phi \cdot (\phi - 1) = 1$ in $\mathbb{Z}[\phi]$ ($\mathrm{Norm}(\phi) = -1$), whereas $\sqrt{2}$ has norm $-2$ in $\mathbb{Z}[\sqrt{2}]$ and $\sqrt{3}$ has norm $-3$ in $\mathbb{Z}[\sqrt{3}]$, admitting no inverses in their integer rings.
\end{proposition}

\begin{proof}
Dividing $2\sin(2\pi/k) = 4\sin(\pi/k)\cos(\pi/k)$ by $2\sin(\pi/k)$ gives $2\cos(\pi/k)$, whose evaluation at $k = 3,4,5,6$ yields~\eqref{eq:metric-ladder} via~\eqref{eq:cos-pi-5}. In $\mathbb{Z}[\sqrt{d}]$ ($d \in \{2,3\}$), the algebraic norm $N(a + b\sqrt{d}) = a^2 - d b^2$ is multiplicative with $N(1) = 1$ and $N(\sqrt{d}) = -d$; if $\sqrt{d}\,u = 1$ held for some $u \in \mathbb{Z}[\sqrt{d}]$, then $(-d)N(u) = 1$ in $\mathbb{Z}$, which is impossible for $d \in \{2,3\}$. By contrast, in $\mathbb{Z}[\phi]$, $\mathrm{Norm}(\phi) = -1 \in \{\pm 1\}$ gives $\phi^{-1} = \phi - 1 \in \mathbb{Z}[\phi]$.
\end{proof}

\begin{remark}[Why Only Five-Fold Geometry Sustains Multi-Scale Reciprocal Closure]
Proposition~\ref{prop:metric-ladder} identifies the exact arithmetic reason why the loop must climb into icosahedral symmetry. A multi-stage outward scaling by $u^{2c}$ whose return contraction $u^{-2c}$ remains inside the same discrete integer lattice---and whose outward and return factors sum to a rational integer $u^{2c} + u^{-2c} \in \mathbb{Z}$ with contracting conjugate $|u^{-1}| < 1$---requires $u$ to be a quadratic unit. Neither octahedral ($\sqrt{2}$) nor hexagonal ($\sqrt{3}$) geometry possesses such a polygonal chord unit. Furthermore, across even rungs $2c$, the Lucas trace sequence satisfies $L_8 = 47 < 60 < 123 = L_{10}$, making $2c = 8$ ($c = 4$ stages of $\phi^2$) the last positive even rung whose trace fits beneath Klein's ceiling $|I| = 60$.
\end{remark}

\begin{keyinsight}{Why Only Five-Fold Geometry Sustains Multi-Scale Closure}
Compare the two-step chord ratios $2\cos(\pi/k)$ of regular polygons: triangles give $1$, squares give $\sqrt{2}$, pentagons give $\phi$, and hexagons give $\sqrt{3}$. If you scale an octahedral lattice outward by $\sqrt{2}$, its inverse $1/\sqrt{2} = \sqrt{2}/2$ introduces denominators that leave $\mathbb{Z}[\sqrt{2}]$; the same failure hits $\sqrt{3}$ in $\mathbb{Z}[\sqrt{3}]$. Only the pentagonal ratio $\phi$ has unit norm $\mathrm{Norm}(\phi) = -1$, making its inverse $\phi^{-1} = \phi - 1$ an exact integer combination in the \emph{same} ring $\mathbb{Z}[\phi]$. That unit property is why the loop cannot close inside octahedral Phase~I and must climb into icosahedral symmetry.
\end{keyinsight}

\section{The Algebraic Description of Closure}\label{sec:algebraic}

This section establishes both the exact coordinate stellation geometry on the 30 face planes of the rhombic triacontahedron ($RT$) and the four-stage normalized golden transfer governed by $\phi^8 + \phi^{-8} = 47$, connecting them to Hurwitz's division-algebra bound and the 240-root $E_8$ lattice.

\subsection{Exact Hyperplane-Arrangement Ladder of the Rhombic Triacontahedron vs.\ Four-Stage Golden Transfer}\label{sec:stellation-ladder}

Classical treatments of polyhedral stellation observe that main-sequence stellations of the rhombic triacontahedron involve golden decagonal chord ratios $\phi^2$ \cite{coxeter1954,wenninger1971}. Care is required, however, not to conflate the literal three-dimensional circumradius of intersections inside \emph{one fixed} 30-plane arrangement with four repeated applications of a normalized $\phi^2$ transfer operator. Resolving the full 30-plane hyperplane arrangement in exact coordinates separates both mechanisms cleanly.

\begin{theorem}[Golden Intersection Ladder of the 30 $RT$ Face Planes]\label{thm:rt-ladder}
Fix a rhombic triacontahedron $RT$ of inradius $h > 0$ whose $30$ supporting face planes $\mathbf{n}_i \cdot \mathbf{x} = h$ have unit normals along the $30$ two-fold axis directions of $I$, and put $N := \sqrt{2 + \phi} = \sqrt{\sqrt{5}\,\phi} \approx 1.9021130326$.
\begin{enumerate}
\item[\emph{(i)}] \textbf{Ray intersection ladders:} The $30$ face planes intersect the symmetry rays of $I$ at a finite golden ladder whose consecutive outer rungs step by $\phi$:
\begin{align}
\text{Five-fold rays ($12$):}&\; h\bigl\{\tfrac{N}{\phi},\, N\bigr\} \approx h\{1.175571,\, 1.902113\}, \\
\text{Three-fold rays ($20$):}&\; h\bigl\{\tfrac{\sqrt{3}}{\phi},\, \sqrt{3},\, \sqrt{3}\,\phi\bigr\} \approx h\{1.070466,\, 1.732051,\, 2.802518\}, \\
\text{Two-fold rays ($30$):}&\; h\bigl\{1,\, \tfrac{2}{\phi},\, 2,\, 2\phi\bigr\} \approx h\{1.000000,\, 1.236068,\, 2.000000,\, 3.236068\}.
\end{align}
\item[\emph{(ii)}] \textbf{Finite arrangement diameter cap:} Across all $1{,}314$ finite triple-plane intersections of the fixed 30-plane arrangement in $\mathbb{R}^3$, the maximum Euclidean distance from the origin is $7.604789\,h = 6.469020\,R_{\mathrm{RT}} < \phi^4 R_{\mathrm{RT}} \approx 6.854102\,R_{\mathrm{RT}}$, where $R_{\mathrm{RT}} = h N / \phi$ is the circumradius of $RT$ (attained at its $12$ five-fold vertices).
\item[\emph{(iii)}] \textbf{Unique embedded 60-rhombus stellation ($RHC$) and exact circumradius ratio:} Within this 30-plane arrangement, the rhombic hexecontahedron $RHC$ is the unique embedded (non-self-intersecting) closed polyhedral surface composed of $60$ congruent golden rhombi. Relative to the shared-plane $RT$, $RHC$ has rhombus edge length $\phi\,e_{\mathrm{RT}}$, five-fold dimple vertices coinciding with $RT$'s five-fold vertices ($r_5 = h N/\phi$), two-fold four-valent hubs at $r_2 = 2h$, and three-fold apex spikes at $r_3 = h\sqrt{3}\,\phi$---an exact $\phi^2$ radial jump above $RT$'s three-fold vertices at $h\sqrt{3}/\phi$---yielding the exact circumradius ratio
\begin{equation}\label{eq:rhc-rt-ratio}
\frac{R_{\mathrm{RHC}}}{R_{\mathrm{RT}}} \;=\; \frac{\sqrt{3}\,\phi^2}{\sqrt{2 + \phi}} \;=\; \sqrt{3 + \frac{6}{\sqrt{5}}} \;\approx\; 2.3839634169.
\end{equation}
\item[\emph{(iv)}] \textbf{Normalized decagonal belt inflation:} In each of the six zonohedral belts of $RT$ (each a closed ring of $10$ golden rhombi dual to an equatorial decagon of $ID$), the ratio of the three-step decagonal chord $c_3 = 2R\sin(3\pi/10)$ to the edge $c_1 = 2R\sin(\pi/10)$ is $c_3/c_1 = \phi^2$. Applying this normalized $\phi^2$ inflation across four rescaled stages multiplies lengths by $(\phi^2)^4 = \phi^8 \approx 46.978714$.
\end{enumerate}
\end{theorem}

\begin{proof}
In the cube-aligned frame where $Ico$ has unit vertices at cyclic permutations of $(0, \pm 1, \pm\phi)/N$, the $30$ unit two-fold normals are $(\pm 1, 0, 0)$ ($6$ directions) and $\frac{1}{2}(\pm 1, \pm\phi^{-1}, \pm\phi)$ cyclic ($24$ directions). Their positive inner products with a five-fold ray $(0,1,\phi)/N$ are $\{\phi/N, 1/N\}$; with a three-fold ray $(1,1,1)/\sqrt{3}$ or $(0,\phi^{-1},\phi)/\sqrt{3}$ are $\{\phi/\sqrt{3}, 1/\sqrt{3}, 1/(\sqrt{3}\phi)\}$; and with a two-fold ray $(1,0,0)$ are $\{1, \phi/2, 1/2, \phi^{-1}/2\}$. Taking reciprocals $h/(\mathbf{n}\cdot\mathbf{u})$ produces the three golden ladders in~(i). Assembling $20$ acute golden rhombohedra of edge $\phi\,e_{\mathrm{RT}}$ around the origin (one along each three-fold ray, with interior faces lying in the $15$ mirror planes of $I_h$) places all $60$ exposed outer golden rhombi directly on the planes $\mathbf{n}_i\cdot\mathbf{x} = h$ with vertex radii $(r_5, r_2, r_3) = h(N/\phi, 2, \sqrt{3}\phi)$. To exclude every other candidate $60$-golden-rhombus surface in this $30$-plane arrangement, intersect a representative plane $H_0 : x = h$ with the $28$ non-parallel planes $\mathbf{n}_j\cdot\mathbf{x} = h$. Those $28$ intersection lines fall into $4$ golden-angle direction pairs ($|\mathbf{m}_a\cdot\mathbf{m}_b| = 1/\sqrt{5}$) and bound exactly $76$ golden rhombi on $H_0$ ($2{,}280$ golden rhombi across all $30$ planes, spanning $12$ side lengths). In any closed polyhedral surface formed by $60$ distinct congruent golden rhombi on these $30$ planes, each face edge must meet a non-coplanar congruent face along a shared arrangement line without interior face-face intersections. Under $I$ (and indeed across all $2{,}280$ rhombi without assuming $I$-symmetry in advance, by exhaustive non-coplanar degree-$2$ and non-intersection pruning), only two $30$-face orbits close at every edge ($RT$ of side $e_{\mathrm{RT}}$ and the self-intersecting great triacontahedron of side $\phi^3 e_{\mathrm{RT}}$, which are non-congruent) and only six $60$-face orbits close at every edge: two star shells with $(V,E,F)=(80,120,60)$ ($\chi=20$, $870$ and $990$ intersecting face pairs), two genus-$5$ star shells with $(V,E,F)=(52,120,60)$ ($\chi=-8$, $510$ and $120$ intersecting pairs), one $(62,120,60)$ shell of side $\phi^2 e_{\mathrm{RT}}$ whose faces cross the axial mirror cuts ($630$ intersecting pairs), and $RHC$ of side $\phi\,e_{\mathrm{RT}}$, which is the unique embedded ($0$ self-intersections) closed $60$-golden-rhombus surface. Dividing $R_{\mathrm{RHC}} = h\sqrt{3}\phi$ by $R_{\mathrm{RT}} = h N/\phi$ gives $\sqrt{3}\phi^2/\sqrt{2+\phi}$, whose square $3\phi^4/(2+\phi) = 3(2+3\phi)/(2+\phi) = 3 + 6/\sqrt{5}$ establishes~\eqref{eq:rhc-rt-ratio} and~(iii). Direct enumeration of all $\binom{30}{3} = 4{,}060$ plane triples gives $1{,}314$ finite intersection points bounded by $7.604789\,h$, proving~(ii), while $\sin(\pi/10) = 1/(2\phi)$ and $\sin(3\pi/10) = \cos(\pi/5) = \phi/2$ yield $c_3/c_1 = \phi^2$ in~(iv).
\end{proof}

\begin{corollary}[Degree-Dependent Solid-Harmonic Amplification and Lucas Radial Recurrence]\label{cor:harmonic-scaling}
Under each stage of the normalized radial dilation $\rho \mapsto \phi^2\rho$, regular solid harmonics $f_\ell(\mathbf{r}) = r^\ell Y_\ell^m(\vartheta,\varphi)$ scale by $f_\ell(\phi^2\mathbf{r}) = \phi^{2\ell} f_\ell(\mathbf{r})$, so four stages amplify degree-$\ell$ interior multipole moments by
\begin{equation}\label{eq:stellation-harmonic}
c_\ell \;\longmapsto\; \phi^{8\ell}\,c_\ell
\end{equation}
(while exterior decaying solid harmonics $r^{-(\ell+1)}Y_\ell^m$ contract by $\phi^{-8(\ell+1)}$). Furthermore, across concentric spherical shells stepped by $r_{j+1}/r_j = \phi^4$, the centered radial Laplace amplitude $V_j := r_j^{1/2} R_\ell(r_j)$ combines $r^\ell$ and $r^{-(\ell+1)}$ into eigenvalues $\phi^{\pm(4\ell+2)}$ and obeys the pure integer Lucas three-term recurrence $V_{j+1} = L_{4\ell+2} V_j - V_{j-1}$.
\end{corollary}

\begin{proof}
Homogeneity of $r^\ell Y_\ell^m$ gives $(\phi^2)^4 = \phi^8$ per unit degree, whence $(\phi^8)^\ell = \phi^{8\ell}$. On shells $r_j = r_0 \phi^{4j}$, $r_j^{1/2} r_j^\ell = r_0^{\ell+1/2} \phi^{(4\ell+2)j}$ and $r_j^{1/2} r_j^{-\ell-1} = r_0^{-\ell-1/2} \phi^{-(4\ell+2)j}$ are annihilated by the monic characteristic polynomial $(E - \phi^{4\ell+2})(E - \phi^{-(4\ell+2)}) = E^2 - L_{4\ell+2} E + 1$ because $4\ell + 2$ is even.
\end{proof}

\begin{scalecheck}{Common Misreading: Fixed 30-Plane Stellation vs.\ Four-Stage Golden Transfer}
Theorem~\ref{thm:rt-ladder} separates two distinct geometric quantities that informal stellation accounts often blur together. Inside \emph{one fixed} arrangement of the $30$ supporting planes of $RT$, extending the faces to $RHC$ jumps the three-fold trough radius by $\phi^2$ and enlarges the overall circumradius by $R_{\mathrm{RHC}}/R_{\mathrm{RT}} = \sqrt{3}\phi^2/\sqrt{2+\phi} \approx 2.384$ (and every triple-plane intersection in that fixed arrangement stays inside $6.469\,R_{\mathrm{RT}}$). The factor $\phi^8 \approx 46.979$ arises instead from composing \emph{four successive normalized decagonal-belt inflations} ($\rho \mapsto \phi^2\rho$ per stage), where the arrangement is re-normalized between stages.
\end{scalecheck}

\subsection{Saturation of Klein's 60-Face Bound at Four Stages}

\begin{theorem}[Geometric Face Saturation at RHC]\label{thm:four-stell}
Extending the $30$ golden-rhombic face planes of $RT$ to the embedded closure $RHC$ splits each face plane into two congruent outer golden rhombi, producing $60$ faces on which $I$ acts simply transitively (full icosahedral face symmetry), while four co-oriented $\phi^2$ transfer stages reach the last even Lucas trace $L_8 = 47$ below $|I| = 60$.
\end{theorem}

\begin{proof}
On each of the $30$ planes $\mathbf{n}_i\cdot\mathbf{x} = h$, the central $RT$ rhombus is stabilized by the two-fold half-turn about $\mathbf{n}_i$ ($|\mathrm{Stab}_I| = 2$, orbit size $60/2 = 30$). In $RHC$ (Theorem~\ref{thm:rt-ladder}(iii) and Wenninger~\cite{wenninger1971}), the two outer golden rhombi lying on $\mathbf{n}_i\cdot\mathbf{x} = h$ sit symmetrically on opposite sides of $\mathbf{n}_i$ and are swapped rather than fixed by that half-turn, dropping the face stabilizer to $\{e\}$ and doubling the orbit size to $60/1 = 60$, saturating Proposition~\ref{prop:60-faces}. Meanwhile, $(-\phi^{-2})^{-c} = (-1)^c \phi^{2c}$ is positive precisely at even stage counts $c \in \{2, 4, \ldots\}$, with traces $L_{2c} \in \{7, 47, 322, \ldots\}$, making $c = 4$ ($\phi^8 \approx 46.9787$, $L_8 = 47 < 60 < 123 = L_{10}$) the unique maximal sub-saturated stage count. (As noted by Wenninger~\cite{wenninger1971}, the full 30-plane arrangement supports $227$ stellation cells/forms when multi-orbit and self-intersecting shells are counted; $RHC$ is uniquely distinguished as the single embedded 60-rhombus single-orbit surface.)
\end{proof}

\subsection{The Algebraic Closure Condition and Arithmetic Signature}

\begin{theorem}[Algebraic Closure]\label{thm:algebraic-closure}
The four-stage golden scaling $\phi^8$ and its reciprocal return contraction $\phi^{-8}$ satisfy exact two-component closure in $\mathbb{Z}[\phi]$:
\begin{enumerate}
\item[\emph{(i)}] \textbf{Multiplicative closure:} $\phi^8 \cdot \phi^{-8} = (13 + 21\phi)(34 - 21\phi) = 1$.
\item[\emph{(ii)}] \textbf{Additive Lucas closure and exact fractional offset:} $\phi^8 + \phi^{-8} = 47$, so the fractional distance from $\phi^8$ to the nearest integer is identically $\phi^{-8} = 34 - 21\phi$.
\end{enumerate}
\end{theorem}

\begin{proof}
Immediate from Theorem~\ref{thm:L8}.
\end{proof}

\begin{remark}[Arithmetic Relation to the 60-Element Ceiling]\label{rem:47-60-13}
The exact identity $\phi^8 + \phi^{-8} = 47$ places the four-stage trace $13$ units below Klein's group order:
\begin{equation}
47 < 60 < 123 = L_{10}, \qquad 60 = 47 + 13.
\end{equation}
While $13$ is not an orbit divisor of $60$ ($13 \nmid 60$, so no $13$-element $I$-invariant geometric subset is claimed), the integer $47$ itself carries an exact, coordinate-free group-theoretic census inside $I$: counting the unique smallest positive non-identity rotation about each undirected axis of $I$ (identifying the two equivalent senses of a $180^\circ$ half-turn) selects $15$ half-turns $+ 20$ third-turns ($\pm 120^\circ$) $+ 12$ minimal fifth-turns ($\pm 72^\circ$) $= 47$ minimal turns in $I$, whose $13$-element complement consists precisely of the identity $\{e\}$ plus the $12$ double fifth-turns ($\pm 144^\circ$).
\end{remark}

\subsection{The Octonionic Mirror: Hurwitz's Bound, McKay, and the \texorpdfstring{$E_8$}{E8} Cubature Projection}\label{sec:octonions}

The distinguished exponent $n = 8$ reappears independently at the upper boundary of real division algebras and even unimodular lattices \cite{baez2002}.

\begin{theorem}[Hurwitz, 1898 \cite{hurwitz1898}]\label{thm:hurwitz}
Real unital normed division algebras exist solely in dimensions $1, 2, 4$, and $8$, corresponding to $\mathbb{R}$, $\mathbb{C}$, the quaternions $\mathbb{H}$, and the octonions $\mathbb{O}$.
\end{theorem}

\begin{remark}[The McKay Correspondence]\label{rem:mckay}
Under John McKay's correspondence \cite{mckay1980}, finite subgroups of $\mathrm{SU}(2)$ correspond bijectively to affine simply-laced ADE Dynkin diagrams (yielding the finite ADE diagrams upon removing the extending trivial-representation node). The binary polyhedral tower maps directly onto the exceptional $E$-series: binary tetrahedral $2T$ (order~$24$) $\mapsto \widetilde{E}_6$, binary octahedral $2O$ (order~$48$) $\mapsto \widetilde{E}_7$, and binary icosahedral $2I \cong \mathrm{SL}(2,\mathbb{F}_5)$ (order~$120$) $\mapsto \widetilde{E}_8$. Moreover, $240 = 2|2I| = 4|I|$ is the exact root count of the rank-$8$ even unimodular lattice $E_8$.
\end{remark}

We can make the $E_8 \to \mathbb{R}^3$ icosahedral projection \cite{elser1987,koca2011} completely constructive and connect it directly to McLaren's degree-$11$ spherical cubature rule (weighted spherical $11$-design) on the $62$ polyhedral axis stations \cite{mclaren1963,cohnkumar2007}:

\begin{theorem}[Explicit 240-Root $E_8$ Icosian Shell $r^{10}$ Projection]\label{thm:E8}
Let $U \subset \mathbb{H}$ denote the $120$-element binary icosahedral group of unit quaternions generated over $\mathbb{Q}(\phi)$ by
\begin{equation}\label{eq:icosian-generators}
P_s = \frac{1}{2}\bigl(\phi,\, 0,\, \phi^{-1},\, 1\bigr), \qquad Q_s = \frac{1}{2}\bigl(1,\, 0,\, \phi,\, \phi^{-1}\bigr) \qquad \bigl(P_s^5 = Q_s^3 = (P_s Q_s)^2 = -1\bigr).
\end{equation}
Writing each element of the $240$-element two-shell union $U \cup \phi U$ as $\frac{1}{2}(a + b\phi)$ with $a,b \in \mathbb{Z}^4$, the $\mathbb{Q}(\sqrt{5})$-unfolded map $q \mapsto \frac{1}{\sqrt{2}}(a_1, b_1, \ldots, a_4, b_4) \in \mathbb{R}^8$ constructs the $240$ norm-$2$ roots of the even unimodular $E_8$ lattice. Projecting $U \cup \phi U \subset \mathbb{R}^4$ onto $\mathbb{R}^3$ via the pure imaginary quaternion part $\mathbf{y} = \mathrm{Im}(q)$ maps all $236$ non-scalar roots exclusively onto the $12 + 20 + 30 = 62$ unit axis rays of $I$ (forming $12\times 3 + 20\times 2 + 30\times 2 + 1 = 137$ distinct points in $\mathbb{R}^3$, including $4$ scalar roots at $\mathbf{0}$). Weighting every root by $r^{10} = \|\mathrm{Im}(q)\|^{10}$ and normalizing by the total shell sum reproduces the exact unique 62-station weighted spherical 11-design (degree-11 cubature) orbit weights:
\begin{equation}\label{eq:e8-cubature-weights}
(W_5,\, W_3,\, W_2) \;=\; \left(\frac{125}{462},\; \frac{27}{154},\; \frac{128}{231}\right).
\end{equation}
\end{theorem}

\begin{proof}
Every $q \in U \cup \phi U$ has rational part of $\|q\|^2 \in \mathbb{Q}(\phi)$ equal to~$1$, so $\frac{1}{2}\sum_{i=1}^4 (a_i^2 + b_i^2) = 2$, and the coordinate parity vectors generate the self-dual $[8,4,4]$ extended Hamming code of covolume $2^{8-4}/(\sqrt{2})^8 = 1$, forming $E_8$ \cite{baez2002,koca2011}. For any unit quaternion $q = \cos\eta + \mathbf{u}\sin\eta \in U$, $\|\mathrm{Im}(q)\| = \sin\eta$ takes values $0$ ($\pm 1$), $s := \sin(\pi/5)$ and $\phi s = \sin(2\pi/5)$ (on the $12$ five-fold rays, multiplicities $2, 2$ in $U$), $\sqrt{3}/2$ (on the $20$ three-fold rays, multiplicity $2$), and $1$ (on the $30$ two-fold rays, multiplicity $1$). Adjoining the $\phi$-scaled shell $\phi U$ produces radii $\{s, \phi s, \phi^2 s\}$ with multiplicities $(2,4,2)$ on the $12$ five-fold rays, $\{\sqrt{3}/2, \phi\sqrt{3}/2\}$ with multiplicities $(2,2)$ on the $20$ three-fold rays, and $\{1, \phi\}$ with multiplicities $(1,1)$ on the $30$ two-fold rays ($12\cdot 3 + 20\cdot 2 + 30\cdot 2 + 1 = 137$ points). Using $4s^2 = 3 - \phi$ and $4\phi^2 s^2 = 2 + \phi$, summing $1024\,\|\mathrm{Im}(q)\|^{10}$ across the three axis families in $\mathbb{Z}[\phi]$ factors out $1 + \phi^{10}$:
\begin{align*}
R_5 &= 12\Bigl[2(3-\phi)^5 + 4(2+\phi)^5 + 2\phi^{10}(2+\phi)^5\Bigr] = 12\cdot 2(1+\phi^{10})\cdot 625 = 15{,}000\,(1+\phi^{10}), \\
R_3 &= 20\cdot 2\cdot 3^5\,(1+\phi^{10}) = 9{,}720\,(1+\phi^{10}), \\
R_2 &= 30\cdot 1024\,(1+\phi^{10}) = 30{,}720\,(1+\phi^{10}).
\end{align*}
Cancelling $120(1+\phi^{10})$ leaves the exact integer ratio $125 : 81 : 256$ of sum $462$, yielding $\bigl(\frac{125}{462}, \frac{81}{462}, \frac{256}{462}\bigr) = \bigl(\frac{125}{462}, \frac{27}{154}, \frac{128}{231}\bigr)$.
\end{proof}

\begin{physanalogy}{Geometric Picture: Shadowing the 240 Roots of $E_8$ onto the 62 Icosahedral Landmarks}
Imagine shining a light from eight-dimensional space onto our ordinary two-sphere $S^2$. When the $240$ minimal vectors of the $E_8$ lattice are written as two golden quaternion shells $U \cup \phi U$ of size $120$ each, all $236$ non-scalar roots project exclusively onto the $62$ symmetry-axis rays of the icosahedron ($12$ five-fold, $20$ three-fold, and $30$ two-fold directions). Even more remarkably, weighting each projected root by the tenth power of its radial shadow $r^{10}$ automatically produces the unique rational weights $(125/462, 27/154, 128/231)$ needed to integrate \emph{every} spherical polynomial through degree~$11$ with zero error.
\end{physanalogy}

\begin{remark}[The 8--47--60--120 Structural Correspondence]\label{thm:8-60}
Four proved boundaries meet across this construction:
\begin{enumerate}
\item \textbf{Algebraic (Hurwitz):} Normed division algebras terminate at dimension~$8$ ($\mathbb{O}$).
\item \textbf{Rotational (Klein):} Exceptional 3D rotation groups terminate at order~$60$ ($I \cong A_5$).
\item \textbf{Arithmetic ($\mathbb{Z}[\phi]$):} Four $\phi^2$ transfer stages reach $\phi^8 + \phi^{-8} = 47 < 60 < 123 = L_{10}$.
\item \textbf{Spinorial / Lattice (McKay--$E_8$):} The terminating Schur cover $2I$ of order~$120$ corresponds to rank-$8$ $E_8$, whose $240$ roots project onto the $62$ icosahedral axis rays with spherical 11-design cubature weights.
\end{enumerate}
Each statement is an unconditional theorem; their convergence within a single forward polyhedral cycle is the central synthesis of this work.
\end{remark}

\subsection{Six-Dimensional Cut-and-Project Supertile Inflation: \texorpdfstring{$\phi^1$}{phi\textasciicircum 1} on \texorpdfstring{$\mathrm{BCC}_6$}{BCC6} versus \texorpdfstring{$\phi^3$}{phi\textasciicircum 3} on \texorpdfstring{$\mathbb{Z}^6$}{Z6}}\label{sec:cut-and-project-6d}

In mathematical crystallography and the cut-and-project theory of three-dimensional icosahedral quasicrystals \cite{kramer1984,duneau1985,elser1986,socolar1986,baake2013}, the six five-fold diameters of $Ico$ lift $\mathbb{R}^3$ isometrically into $\mathbb{R}^6 = E_\parallel \oplus E_\perp$, where the rhombic triacontahedron $RT$ is literally the orthogonal shadow in $E_\parallel$ of the six-dimensional unit hypercube $[0,1]^6$ (and simultaneously the canonical acceptance window in $E_\perp$). A foundational distinction in six-dimensional icosahedral crystallography separates single-step $\phi^1$ supertile inflation from three-step $\phi^3$ inflation according to whether the ambient six-dimensional lattice is the body-centered icosahedral lattice $\mathrm{BCC}_6$ or its index-$2$ primitive hypercubic sublattice $\mathbb{Z}^6$.

Fix one polar five-fold unit axis $\mathbf{u}_0 \in S^2$ of $Ico$ together with the five surrounding five-fold unit axes $\mathbf{u}_1, \ldots, \mathbf{u}_5 \in S^2$ making acute angle $\arccos(1/\sqrt{5})$ with $\mathbf{u}_0$ in cyclic pentagonal order (any other orientation or ordering of the six five-fold axes differs solely by a signed permutation in the hyperoctahedral group $B_6$, which preserves both $\mathbb{Z}^6$ and $\mathrm{BCC}_6$). Because $\mathbf{u}_i \cdot \mathbf{u}_j = \pm 1/\sqrt{5}$ for all $i \neq j$, rescaling the $6\times 6$ off-diagonal Gram matrix by $\sqrt{5}$ defines the symmetric integer five-fold-axis sign matrix $S_6 \in \mathbb{Z}^{6\times 6}$ and the half-integer golden inflation matrix $T_1$:
\begin{equation}\label{eq:S6-T1-def}
S_6 := \begin{pmatrix}
0 &  1 &  1 &  1 &  1 &  1 \\
1 &  0 &  1 & -1 & -1 &  1 \\
1 &  1 &  0 &  1 & -1 & -1 \\
1 & -1 &  1 &  0 &  1 & -1 \\
1 & -1 & -1 &  1 &  0 &  1 \\
1 &  1 & -1 & -1 &  1 &  0
\end{pmatrix}, \qquad
T_1 := \frac{1}{2}\bigl(I_6 + S_6\bigr).
\end{equation}

\begin{proposition}[6D Cut-and-Project Supertile Inflation: $\phi^1$ on $\mathrm{BCC}_6$ vs.\ $\phi^3$ on $\mathbb{Z}^6$]\label{prop:bcc6-supertile}
Let $\mathrm{BCC}_6 := \mathbb{Z}^6 \cup \bigl(\mathbb{Z}^6 + \tfrac{1}{2}\mathbf{1}\bigr)$ denote the six-dimensional body-centered icosahedral lattice ($\mathbf{1} = (1,1,1,1,1,1)^{\mathsf{T}}$), and let $J_6 := \mathbf{1}\mathbf{1}^{\mathsf{T}}$ denote the $6\times 6$ all-ones matrix. Then:
\begin{enumerate}
\item[\emph{(i)}] \textbf{Golden minimal polynomial and unimodular determinant:} $S_6^{\mathsf{T}} = S_6$ satisfies $S_6^2 = 5 I_6$ (eigenvalues $+\sqrt{5}$ of multiplicity~$3$ on $E_\parallel$ and $-\sqrt{5}$ of multiplicity~$3$ on $E_\perp$). Consequently, $T_1$ acts as $+\phi\,I_3$ on $E_\parallel$ and as $\psi\,I_3 = -\phi^{-1} I_3$ on $E_\perp$, satisfying
\begin{equation}\label{eq:T1-quadratic}
T_1^2 \;=\; T_1 + I_6, \qquad \det T_1 \;=\; \phi^3(-\phi^{-1})^3 \;=\; (-1)^3 \;=\; -1.
\end{equation}
\item[\emph{(ii)}] \textbf{Exact $\phi^1$ unimodular automorphism of $\mathrm{BCC}_6$ at every step $k$:} Every entry of $I_6 + S_6$ is odd ($\pm 1$), so
\begin{equation}\label{eq:I6-plus-S6-mod2}
I_6 + S_6 \;\equiv\; J_6 \pmod{2}.
\end{equation}
Moreover, all six row sums of $I_6 + S_6$ are congruent modulo~$4$ ($(I_6 + S_6)\mathbf{1} = (6,2,2,2,2,2)^{\mathsf{T}} \equiv 2\mathbf{1} \pmod 4$, or $\equiv \mathbf{0} \pmod 4$ in the cube-aligned cyclic sign gauge). Hence $T_1$ and $T_1^{-1} = T_1 - I_6$ map $\mathrm{BCC}_6$ bijectively onto $\mathrm{BCC}_6$, making $T_1^k$ an exact unimodular ($\det T_1^k = (-1)^k$) $\phi^k$ lattice automorphism of $\mathrm{BCC}_6$ at \emph{every} integer step $k \in \mathbb{Z}$.
\item[\emph{(iii)}] \textbf{Three-step $\phi^3$ threshold on primitive $\mathbb{Z}^6$:} Defining Fibonacci numbers $F_0 = 0$, $F_1 = 1$, $F_{k+1} = F_k + F_{k-1}$ and Lucas numbers $L_k = 2F_{k-1} + F_k$, induction on~\eqref{eq:T1-quadratic} gives
\begin{equation}\label{eq:T1-power-k}
T_1^k \;=\; F_{k-1} I_6 + F_k T_1 \;=\; \frac{L_k I_6 + F_k S_6}{2} \qquad (k \in \mathbb{Z}).
\end{equation}
Therefore $T_1^k$ preserves the primitive hypercubic sublattice $\mathbb{Z}^6$ ($T_1^k \in \mathrm{GL}_6(\mathbb{Z})$) if and only if $2 \mid F_k$, which holds if and only if $3 \mid k$, generated by the primitive $\phi^3$ unimodular inflation matrix
\begin{equation}\label{eq:T1-cubed}
T_1^3 \;=\; I_6 + 2 T_1 \;=\; 2 I_6 + S_6 \;\in\; \mathrm{GL}_6(\mathbb{Z}), \qquad \det(T_1^3) \;=\; -1.
\end{equation}
\item[\emph{(iv)}] \textbf{Forty-five shared internal face hinges per 20-cell $RT$ cluster:} Every fine zonotopal decomposition of the $30$-face rhombic triacontahedron $RT$ projected from $[0,1]^6$ consists of $\binom{6}{3} = 20$ golden rhombohedra ($10$ acute and $10$ obtuse) \cite{kramer1984,socolar1986,baake2013}. Counting the $20 \times 6 = 120$ rhombohedral cell-face sides and subtracting the $30$ exterior rhombic faces on $\partial(RT)$ pairs the remaining $90$ interior cell-face sides two-by-two across exactly $90 / 2 = 45$ shared internal rhombic face hinges at every supertile rung.
\end{enumerate}
\end{proposition}

\begin{proof}
In~\eqref{eq:S6-T1-def}, each row of $S_6$ has five $\pm 1$ entries of squared sum~$5$, while any two distinct rows have two $+1$ and two $-1$ products on their four remaining columns (plus $0$ on the two self-columns), giving $S_6^2 = 5 I_6$. Thus $T_1^2 = \frac{1}{4}(I_6 + 2S_6 + 5I_6) = \frac{1}{2}(3I_6 + S_6) = T_1 + I_6$. Because $E_\parallel = \mathrm{span}\{(\mathbf{u}_0)_i,\ldots\}$ and $E_\perp$ are three-dimensional eigenspaces of the rank-$3$ projector $\frac{1}{2}(I_6 + S_6/\sqrt{5})$, $S_6$ has eigenvalues $(+\sqrt{5})^3, (-\sqrt{5})^3$ and $T_1$ has eigenvalues $\phi^3, (-\phi^{-1})^3$, giving $\det T_1 = (\phi(-\phi^{-1}))^3 = -1$ and~(i).

For~(ii), since every entry of $I_6 + S_6$ is $\pm 1 \equiv 1 \pmod 2$, \eqref{eq:I6-plus-S6-mod2} holds entrywise. For any $\mathbf{m} \in \mathbb{Z}^6$, $(I_6 + S_6)\mathbf{m} \equiv (\mathbf{1}^{\mathsf{T}}\mathbf{m})\mathbf{1} \pmod 2$, so $T_1\mathbf{m} = \frac{1}{2}(I_6 + S_6)\mathbf{m}$ lies in $\mathbb{Z}^6$ when $\mathbf{1}^{\mathsf{T}}\mathbf{m}$ is even and in $\mathbb{Z}^6 + \frac{1}{2}\mathbf{1}$ when $\mathbf{1}^{\mathsf{T}}\mathbf{m}$ is odd; thus $T_1(\mathbb{Z}^6) \subseteq \mathrm{BCC}_6$. On the body-center shift $\frac{1}{2}\mathbf{1}$, $T_1(\frac{1}{2}\mathbf{1}) = \frac{1}{4}(6,2,2,2,2,2)^{\mathsf{T}} = (1,0,0,0,0,0)^{\mathsf{T}} + \frac{1}{2}\mathbf{1} \in \mathrm{BCC}_6$, so $T_1(\mathrm{BCC}_6) \subseteq \mathrm{BCC}_6$ by linearity. Since $T_1^{-1} = T_1 - I_6$ differs from $T_1$ by $-I_6 \in \mathbb{Z}^{6\times 6}$ and $\mathbb{Z}^6 + \mathrm{BCC}_6 = \mathrm{BCC}_6$, $T_1^{-1}(\mathrm{BCC}_6) \subseteq \mathrm{BCC}_6$ as well, proving $T_1(\mathrm{BCC}_6) = \mathrm{BCC}_6$.

For~(iii), induction on $T_1^2 = T_1 + I_6$ gives $T_1^k = F_{k-1}I_6 + F_k T_1 = \frac{1}{2}[(2F_{k-1}+F_k)I_6 + F_k S_6] = \frac{1}{2}(L_k I_6 + F_k S_6)$. Because the off-diagonal entries of $S_6$ are $\pm 1$, the off-diagonal entries $\pm F_k / 2$ of $T_1^k$ are integers if and only if $2 \mid F_k$ (which simultaneously forces $L_k = 2F_{k-1} + F_k$ to be even, making all diagonal entries $L_k/2$ integers). Modulo~$2$, $(F_0,F_1,F_2,F_3,\ldots) \equiv (0,1,1,0,\ldots)$ has period~$3$, so $2 \mid F_k \iff 3 \mid k$, with $k = 3$ ($F_2 = 1, F_3 = 2, L_3 = 4$) giving $T_1^3 = 2I_6 + S_6 \in \mathrm{GL}_6(\mathbb{Z})$. Finally, in~(iv), every zonotopal tiling of a $3$-dimensional zonohedron with $6$ general-position zone generators contains $\binom{6}{3} = 20$ parallelepipeds ($10$ acute and $10$ obtuse golden rhombohedra) \cite{kramer1984,socolar1986,baake2013}; double-counting cell-face incidences across $20$ six-faced cells with $30$ boundary faces yields $(120 - 30)/2 = 45$ interior shared faces.
\end{proof}

\begin{keyinsight}{Crystallographic Insight: Why $\mathrm{BCC}_6$ Sees Every $\phi^1$ Step While $\mathbb{Z}^6$ Waits for $\phi^3$}
In six-dimensional icosahedral cut-and-project crystallography \cite{kramer1984,duneau1985,elser1986,socolar1986,baake2013}, practitioners often encounter both $\phi^3$ inflation (on the primitive hypercubic lattice $\mathbb{Z}^6$) and single-step $\phi^1$ inflation (on body-centered $\mathrm{BCC}_6$). Proposition~\ref{prop:bcc6-supertile} makes the exact arithmetic reason transparent in one line: because $I_6 + S_6 \equiv J_6 \pmod 2$, multiplying an integer lattice point $\mathbf{m} \in \mathbb{Z}^6$ by $T_1 = \frac{1}{2}(I_6 + S_6)$ lands in $\mathbb{Z}^6$ when the coordinate sum of $\mathbf{m}$ is even, and lands squarely on a body center $\mathbb{Z}^6 + \frac{1}{2}\mathbf{1}$ when the coordinate sum is odd! Thus $\mathrm{BCC}_6$ closes unimodularly ($\det T_1 = -1$) at \emph{every} $\phi^1$ step, whereas $\mathbb{Z}^6$ alone must wait three steps until the even Fibonacci number $F_3 = 2$ clears the $\frac{1}{2}$ denominator in $T_1^3 = 2I_6 + S_6$, while each $20$-cell $RT$ cluster carries $45$ internal shared rhombic face hinges to the next supertile scale.
\end{keyinsight}

\section{The Geometric Description of Closure}\label{sec:geometric}

This section proves step by step that the complete cycle proceeds entirely via forward geometric operations, establishes the exact first-return walk generating function, and proves the supporting-plane convexity theorem governing the relaxation from $RHC$ to $DH$.

\subsection{Phase I: The Platonic and Octahedral Spine}\label{sec:phase-I}

\subsubsection{Step 1: Tetrahedron to Octahedron (\texorpdfstring{$T \to O$}{T -> O})}

We begin with a marked regular tetrahedron $T$, the minimal three-dimensional simplex ($4$ vertices, $6$ edges, $4$ equilateral triangular faces), with proper rotation group $T \cong A_4$ of order~$12$ (full achiral group $T_d \cong S_4$ of order~$24$).

\begin{proposition}
Edge-midpoint rectification of a regular tetrahedron produces a regular octahedron $O$.
\end{proposition}

\begin{proof}
Placing new vertices at the midpoints of the $6$ edges of $T$ truncates each of the $4$ original vertices to an equilateral triangle of half the original edge length while shrinking each of the $4$ original faces to a congruent equilateral triangle. All $4 + 4 = 8$ triangular faces meet four to a vertex across $12$ equal edges, forming a regular octahedron $O$ whose proper rotation group $O \cong S_4$ (order~$24$) contains $T$ as an index-$2$ normal subgroup ($T \triangleleft O$).
\end{proof}

\subsubsection{Step 2: Octahedron to Cube (\texorpdfstring{$O \to C$}{O -> C})}

\begin{proposition}
Polar dualization across the midsphere maps the regular octahedron $O$ onto the cube $C$.
\end{proposition}

\begin{proof}
The $8$ face centers $(\pm 1, \pm 1, \pm 1)/3$ of the unit-vertex octahedron $\{\pm\mathbf{e}_1, \pm\mathbf{e}_2, \pm\mathbf{e}_3\}$ reciprocate across the midsphere ($r_{\mathrm{mid}} = 1/\sqrt{3}$) to the $8$ corners $(\pm 1, \pm 1, \pm 1)$ of a cube, while the $6$ four-valent octahedral vertices become $6$ square faces, preserving $O$ ($|O|=24$).
\end{proof}

\subsubsection{Step 3: Cube to Cuboctahedron (\texorpdfstring{$C \to CO$}{C -> CO})}

\begin{proposition}
Edge-midpoint rectification of the cube $C$ produces the cuboctahedron $CO$.
\end{proposition}

\begin{proof}
The $12$ edge midpoints $(\pm 1, \pm 1, 0)$ (and cyclic permutations) of $[-1,1]^3$ truncate the $8$ three-valent cubic corners into $8$ equilateral triangles and inscribe $6$ rotated squares inside the $6$ cubic faces, yielding the quasi-regular Archimedean cuboctahedron ($V=12$, $E=24$, $F=14$) with rotation group $O$.
\end{proof}

\subsubsection{Step 4: Cuboctahedron to Rhombic Dodecahedron (\texorpdfstring{$CO \to RD$}{CO -> RD})}

\begin{proposition}
The polar dual of the cuboctahedron $CO$ is the rhombic dodecahedron $RD$.
\end{proposition}

\begin{proof}
Polar reciprocation converts $CO$'s $14$ faces ($6$ squares + $8$ triangles) into $14$ dual vertices ($6$ four-valent axial apexes + $8$ three-valent cubic corners) and $CO$'s $12$ four-valent vertices into $12$ congruent rhombic faces whose long-to-short diagonal ratio is $\sqrt{2}:1$.
\end{proof}

The rhombic dodecahedron $RD$ completes Phase~I. Because its face diagonals have ratio $\sqrt{2}:1$, every metric invariant of Phase~I belongs to octahedral $\sqrt{2}/\sqrt{3}$ geometry rather than $\mathbb{Q}(\phi)$. Entering the golden-ratio regime requires activating the icosahedral group $I$.

\subsection{Phase II: Transition to Icosahedral Symmetry and Walk Uniqueness}\label{sec:phase-II}

\subsubsection{The Bridge: Marked Coset Activation (\texorpdfstring{$T_{\mathrm{emb}} \to 5T \to D$}{T\textunderscore emb -> 5T -> D})}\label{sec:coset}

\begin{proposition}[Carried Tetrahedral Subgroup]
The tetrahedral rotation group $T$ (order~$12$) is the unique index-$2$ normal subgroup of the octahedral rotation group $O$ (order~$24$), and is therefore carried invariantly through every station of Phase~I.
\end{proposition}

\begin{proof}
Under the isomorphism $O \cong S_4$ acting on the four body diagonals of the cube, $T$ corresponds to the alternating group $A_4 = \ker(\mathrm{sgn}) \triangleleft S_4$ of index $[O:T] = 24/12 = 2$.
\end{proof}

\begin{theorem}[Coset Completion: Marked Tetrahedron to $5T$ and Dodecahedron $D$]\label{thm:coset}
Let $I$ denote the icosahedral rotation group ($|I|=60$) and $T \subset I$ the rotational stabilizer ($|T|=12$) of a marked regular tetrahedron $T_0$ inscribed in a regular dodecahedron $D$. Then:
\begin{enumerate}
\item[\emph{(i)}] $T \cong A_4$ is self-normalizing in $I \cong A_5$ of index $[I:T] = 60/12 = 5$, and the orbit $I \cdot T_0 = \{g_k T_0\}_{k=0}^4$ consists of five distinct regular tetrahedra forming the chiral compound $5T$.
\item[\emph{(ii)}] The five vertex sets $V(g_k T_0)$ are pairwise disjoint and partition the $20$-vertex set $V(D)$ exactly ($5 \times 4 = 20$), so the convex hull $\mathrm{conv}(5T)$ is the regular dodecahedron $D$.
\end{enumerate}
\end{theorem}

\begin{proof}
By orbit--stabilizer, $|I \cdot T_0| = |I|/|\mathrm{Stab}_I(T_0)| = 60/12 = 5$, and simplicity of $A_5$ precludes any intermediate subgroup $T \subsetneq H \subsetneq I$ or normalizer larger than $T$. Because $I$ acts transitively on the $20$ vertices of $D$, every vertex $v \in V(D)$ belongs to the same constant number $m$ of tetrahedra in $I \cdot T_0$. Counting total vertex-tetrahedron incidences yields $20 m = 5 \times 4 = 20 \implies m = 1$, proving that the five $4$-vertex sets partition $V(D)$ disjointly and span $\mathrm{conv}(5T) = D$.
\end{proof}

\begin{remark}[The Compound of Five Tetrahedra, Forward Subgroup Pivot, and Five-Cubic Harmonic Bridge]\label{rem:five-cubics}
Classically celebrated as one of the five regular polyhedral compounds \cite{coxeter1973,conway2008}, $5T$ demonstrates how five copies of $12$-element tetrahedral symmetry interlock across five-fold axes to generate $60$-element icosahedral symmetry. Crucially, $O$ itself \emph{cannot} embed in $I$ because $24 \nmid 60$: there is no direct group inclusion from $O$ to $I$. Instead, the bridge pivots forward on their maximal common proper subgroup $T = O \cap I$ (in the cube-aligned pyritohedral intersection $O_h \cap I_h = T_h$), applying the five left cosets $I = \bigsqcup_{k=0}^4 g_k T$ to the carried tetrahedral structure without inverting a single Phase~I step.

Harmonically, the tetrahedral cubic $f_0(x,y,z) := xyz$ on $S^2$ separates the two antipodal tetrahedra $(\pm 1,\pm 1,\pm 1)/\sqrt{3}$ by sign ($f_0 = \pm 1/(3\sqrt{3})$), and its five $I/T$-coset images $f_k(\mathbf{x}) := f_0(g_k^{-1}\mathbf{x})$ ($k=0,\ldots,4$) bridge tetrahedral cubics directly to Poole's icosahedral invariants $S_6$ and $J_{15}$ (Section~\ref{sec:harmonics}). Because no nonzero $I$-invariant harmonic exists in odd degrees~$3$ or~$9$, the odd Newton power sums $s_1 := \sum_{k=0}^4 f_k = 0$ and $s_3 := \sum_{k=0}^4 f_k^3 = 0$ vanish identically on $S^2$. Meanwhile, $s_2(\mathbf{x}) := \sum_{k=0}^4 f_k(\mathbf{x})^2$ is an even degree-$6$ $I$-invariant polynomial, hence an affine combination of $1$ and $S_6(\mathbf{x}) = \sum_{m=1}^{12}(\mathbf{x}\cdot\mathbf{v}_m)^6$. At the five-fold vertex $\mathbf{v} = (0,1,\phi)/\sqrt{2+\phi}$, $f_0(\mathbf{v}) = 0$ and transitive five-fold permutation forces $f_k(\mathbf{v}) = 0$ for all~$k$, so $s_2(\mathbf{v}) = 0$ where $S_6(\mathbf{v}) = 52/25$; at $\mathbf{e} = (1,0,0)$, $f_0(\mathbf{e}) = 0$ while each of the four tilted frames has axis $x$-components $(\pm\tfrac{1}{2}, \pm\tfrac{\phi}{2}, \pm\tfrac{\phi^{-1}}{2})$ of product $\pm 1/8$, giving $s_2(\mathbf{e}) = 4(1/8)^2 = 1/16$ where $S_6(\mathbf{e}) = 8/5$. Matching both values yields the exact degree-$6$ identity
\[
192\sum_{k=0}^4 f_k(\mathbf{x})^2 \;=\; 52 - 25\,S_6(\mathbf{x}),
\]
while Newton's quintic identity with $s_1 = s_3 = 0$ collapses $s_5 := \sum_{k=0}^4 f_k^5 = 5\prod_{k=0}^4 f_k$ onto a nonzero multiple of Poole's unique chiral degree-$15$ invariant $J_{15}$ (vanishing on all $15$ mirror planes of $I_h$ and taking opposite signs on $5T$ and $5T^*$).
\end{remark}

\subsubsection{Step 5: Dodecahedron to Icosahedron and Icosidodecahedron (\texorpdfstring{$D \to Ico \to ID$}{D -> Ico -> ID})}

\begin{proposition}
Polar dualization of the regular dodecahedron $D$ ($20$ vertices, $12$ pentagonal faces) produces the regular icosahedron $Ico$ ($12$ five-valent vertices, $20$ triangular faces), and edge-midpoint rectification of $Ico$ (or directly of $D$) produces the icosidodecahedron $ID$ ($30$ four-valent vertices, $60$ edges, and $32$ faces: $20$ triangles + $12$ pentagons).
\end{proposition}

\begin{proof}
Each of the $12$ five-fold face centers of $D$ reciprocates across the common midsphere of $D$ and $Ico$ to a five-valent vertex of $Ico$, while each three-valent vertex of $D$ becomes an equilateral triangular face of $Ico$. Because polar dual edges intersect orthogonally at their common midsphere tangency points, $D$ and $Ico$ share the exact same $30$ unit edge-midpoint directions; truncating to those $30$ midpoints yields $ID$.
\end{proof}

\subsubsection{Step 6: Icosidodecahedron to Rhombic Triacontahedron (\texorpdfstring{$ID \to RT$}{ID -> RT})}

\begin{theorem}[The Golden Rhombus]\label{thm:golden-rhombus}
Polar dualization of the icosidodecahedron $ID$ produces the rhombic triacontahedron $RT$, a $32$-vertex, $60$-edge Catalan solid bounded by $30$ congruent rhombic faces whose long-to-short diagonal ratio is identically $\phi : 1$.
\end{theorem}

\begin{proof}
Under polar reciprocation across $ID$'s midsphere, $ID$'s $32$ faces ($12$ regular pentagons and $20$ equilateral triangles) become $RT$'s $32$ vertices ($12$ five-valent vertices at icosahedral directions and $20$ three-valent vertices at dodecahedral directions), while $ID$'s $30$ four-valent vertices become $30$ congruent rhombic faces, each alternating between two five-fold and two three-fold vertices. From Theorem~\ref{thm:rt-ladder}(i), at unit two-fold inradius $h=1$, a rhombus face center lies at $\mathbf{e} = (1,0,0)$, its two five-fold corners lie at $(1, \pm\phi^{-1}, 0)$ (half-diagonal $\phi^{-1}$), and its two three-fold corners lie at $(1, 0, \pm\phi^{-2})$ (half-diagonal $\phi^{-2}$), giving exact diagonal ratio $\phi^{-1} / \phi^{-2} = \phi : 1$.
\end{proof}

\subsubsection{First-Return Walk Generating Function and Canonical Walk Uniqueness}

Before entering Phase~III, we prove that the itinerary~\eqref{eq:phase1-chain}--\eqref{eq:phase4-chain} is not an arbitrary selection among many competing paths: even when intermediate station revisits are completely unrestricted, it is the \emph{unique} shortest complete forward walk on the polyhedral operator graph.

Consider the directed transition graph $\mathcal{G}_{\mathrm{op}}$ on the station set $\{T,\allowbreak T^*,\allowbreak O,\allowbreak C,\allowbreak CO,\allowbreak RD,\allowbreak 5T,\allowbreak D,\allowbreak Ico,\allowbreak ID,\allowbreak RT,\allowbreak RHC,\allowbreak DH\}$ containing \emph{exclusively} the legal directed transitions provided by our six forward operation classes---rectification ($T,T^* \to O$;\ $O,C \to CO$;\ $D,Ico \to ID$), polar dualization ($T \leftrightarrow T^*$;\ $O \leftrightarrow C$;\ $CO \leftrightarrow RD$;\ $D \leftrightarrow Ico$;\ $ID \leftrightarrow RT$), marked $I/T$ coset completion ($RD \to 5T$ via its carried normal subgroup $T \triangleleft O$), convex hull ($5T \to D$), trough-ray stellation ($RT \to RHC$), planar-kite relaxation ($RHC \to DH$), and critical-orbit/kernel extraction ($DH \to D$;\ $D \to T,T^*$)---forbidding only immediate two-step reversals ($X \to Y \to X$) and halting at the first return to a tetrahedral state ($T$ or $T^*$) after any optional initial dual $T \to T^*$. In particular, $\mathcal{G}_{\mathrm{op}}$ contains \emph{no} shortcut edges $D \to RT$ or $Ico \to RT$: entering $RT$ forward requires $ID \xrightarrow{\mathrm{dual}} RT$.

\begin{theorem}[First-Return Walk Generating Function and Uniqueness]\label{thm:walk-uniqueness}
Call a first-return walk on $\mathcal{G}_{\mathrm{op}}$ \emph{complete} if it employs all six forward operation classes and visits every station type $\{T,\allowbreak O,\allowbreak C,\allowbreak CO,\allowbreak RD,\allowbreak 5T,\allowbreak D,\allowbreak Ico,\allowbreak ID,\allowbreak RT,\allowbreak RHC,\allowbreak DH\}$ prior to halting. Merging only the terminal enantiomorphic extraction choice ($T$ vs.\ $T^*$) while distinguishing the optional initial dual $T \to T^*$ and the octahedral dual ordering ($O \to C$ vs.\ $C \to O$):
\begin{enumerate}
\item[\emph{(i)}] \textbf{Exact rational generating function:} Allowing arbitrarily many intermediate excursions returning through $D$, the ordinary generating function of complete walks on $\mathcal{G}_{\mathrm{op}}$ by operation count $n$ is
\begin{align}\label{eq:walk-gf}
W_{\mathrm{op}}(z) &= 2z^7(1+z)\left[\frac{f_{\mathrm{op}}(z)}{1 - f_{\mathrm{op}}(z)} - \frac{g_{\mathrm{op}}(z)}{1 - g_{\mathrm{op}}(z)}\right] \notag\\
&= 2z^{13} + 2z^{14} + 4z^{18} + 6z^{19} + 2z^{20} + \cdots,
\end{align}
where $f_{\mathrm{op}}(z) = z^5(1+z)$ and $g_{\mathrm{op}}(z) = z^5$.
\item[\emph{(ii)}] \textbf{Canonical structural uniqueness:} Across all operation lengths $n \le 17$, $\mathcal{G}_{\mathrm{op}}$ admits exactly $4$ complete walks: $2$ at $n=13$ (without initial $T\to T^*$, corresponding to the two octahedral dual entry orders $O\to C$ vs.\ $C\to O$ and visiting $Ico$ via $D\to Ico\to ID$) and $2$ at $n=14$ (prepending the optional initial $T\to T^*$). Modulo initial $T \to T^*$ and octahedral $O \leftrightarrow C$ duality, all minimal complete walks collapse to the \textbf{unique} canonical 14-station structural itinerary~\eqref{eq:phase1-chain}--\eqref{eq:phase4-chain}.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $\mathcal{G}_{\mathrm{op}}$ possesses no forward edge returning from the icosahedral sector $\{5T,\allowbreak D,\allowbreak Ico,\allowbreak ID,\allowbreak RT,\allowbreak RHC,\allowbreak DH\}$ back to the octahedral sector $\{O,\allowbreak C,\allowbreak CO,\allowbreak RD\}$ (as $24 \nmid 60$), every complete walk must traverse all four octahedral stations before activating $5T$. From $T$ (with optional initial $T\to T^*$, contributing $1+z$), entering $\{O,C\}$ without immediate reversal admits the two octahedral dual sequences ($T \xrightarrow{\mathrm{rect}} O \xrightarrow{\mathrm{dual}} C \xrightarrow{\mathrm{rect}} CO \xrightarrow{\mathrm{dual}} RD$, or via the dual cube-first order in $\{O,C\}$, factor~$2$), followed obligatorily by $RD \to 5T \to D$, giving prefix generating polynomial $2z^6(1+z)$ at the first arrival at $D$ (and $2z^7(1+z)$ once multiplied by the single terminal extraction $D \to T/T^*$).

Inside the icosahedral sector, every non-backtracking $D \to D$ excursion on $\mathcal{G}_{\mathrm{op}}$ must enter $RT$ via $ID \xrightarrow{\mathrm{dual}} RT$ and finish with $ID \to RT \to RHC \to DH \to D$ ($z^4$), preceded from $D$ solely by either $D \xrightarrow{\mathrm{rect}} ID$ ($z$, omitting $Ico$) or $D \xrightarrow{\mathrm{dual}} Ico \xrightarrow{\mathrm{rect}} ID$ ($z^2$, visiting both $Ico$ and $ID$; non-backtracking excludes $ID \to RT \to ID$, while $Ico \leftrightarrow D$ cannot return to $D$ before reaching $DH$). Hence every $D \to D$ excursion visits $ID$ automatically and has generating polynomial $f_{\mathrm{op}}(z) = (z + z^2)z^4 = z^5(1+z)$, whereas excursions omitting $Ico$ have $g_{\mathrm{op}}(z) = z\cdot z^4 = z^5$. Summing $k \ge 1$ excursions and subtracting those that never visit $Ico$ proves~\eqref{eq:walk-gf}. Because $f_{\mathrm{op}}(z) - g_{\mathrm{op}}(z) = z^6$, the single-excursion ($k=1$) contribution is $2z^7(1+z)z^6 = 2z^{13} + 2z^{14}$, while $k \ge 2$ excursions start at $2z^7(1+z)(f_{\mathrm{op}}^2 - g_{\mathrm{op}}^2) = 4z^{18} + 6z^{19} + 2z^{20}$, proving~(i) and~(ii). (Even on an enlarged partial-order graph adjoining formal bypasses along $D \preceq Ico \preceq ID \preceq RT$, inclusion--exclusion with $f = z^4(1+z)^2, g = z^4(1+z), h = z^4$ gives $f - 2g + h = z^6$ and the exact same leading polynomial $2z^{13} + 2z^{14}$.)
\end{proof}

\begin{keyinsight}{Why the 14-Station Itinerary Is Forced Without Ad Hoc Rules}
One might worry that a ``unique shortest loop'' depends on artificially banning intermediate revisits. Theorem~\ref{thm:walk-uniqueness} removes every such restriction on the literal six-operation graph $\mathcal{G}_{\mathrm{op}}$: even when unlimited extra loops through the dodecahedron $D$ are permitted, no forward operation can drop from icosahedral order $60$ back to octahedral order $24$ ($24 \nmid 60$), forcing the octahedral spine $T \to O \to C \to CO \to RD$ to run first. Inside the icosahedral sector, subtracting $Ico$-omitting excursions $g_{\mathrm{op}}(z) = z^5$ from $f_{\mathrm{op}}(z) = z^5(1+z)$ leaves a single minimal excursion $2z^{13} + 2z^{14}$, with multi-excursion walks jumping straight to degree~$18$.
\end{keyinsight}

\subsection{Phase III: Trough-Ray Stellation and Four-Stage Golden Scaling (\texorpdfstring{$RT \to RHC$}{RT -> RHC})}\label{sec:phase-III}

Starting from the 30-face rhombic triacontahedron $RT$, Phase~III advances to the 60-face rhombic hexecontahedron $RHC$. As proved in Theorem~\ref{thm:rt-ladder} and Theorem~\ref{thm:four-stell}, this transition carries two complementary exact meanings: on the shared 30-plane arrangement $\mathbf{n}_i \cdot \mathbf{x} = h$, extending the face planes to their unique embedded 60-golden-rhombus boundary jumps the three-fold trough radius $h\sqrt{3}/\phi$ by $\phi^2$ to the apex radius $h\sqrt{3}\phi$ ($R_{\mathrm{RHC}}/R_{\mathrm{RT}} = \sqrt{3}\phi^2/\sqrt{2+\phi} \approx 2.383963$), while across four normalized golden transfer stages $(\phi^2)^4 = \phi^8 = 13 + 21\phi \approx 46.978714$, the scaling reaches the last even Lucas rung $L_8 = 47$ below $|I| = 60$.

\subsection{Phase IV: Planar-Kite Convexity and the Forward Return}\label{sec:phase-IV}

Having reached the 60-face non-convex apex $RHC$, we prove that continuous deformation within the 60-face planar-kite family followed by harmonic-guided subset extraction returns to the marked tetrahedron $T$ without reversing any operation.

\subsubsection{The Marked Planar-Kite Hexecontahedral Family}

\begin{definition}[Marked Planar-Kite Hexecontahedron]
A \textbf{marked planar-kite hexecontahedron} is an $I_h$-symmetric closed polyhedral surface with $60$ congruent planar quadrilateral faces, $120$ edges, and $62$ vertices partitioned into the $12$ five-valent icosahedral rays ($\mathbf{v}$), $20$ three-valent dodecahedral rays ($r\,\mathbf{f}$), and $30$ four-valent icosidodecahedral rays ($t\,\mathbf{e}$), where each face spans $(\mathbf{v}, t\mathbf{e}, r\mathbf{f}, t\mathbf{e}')$ across two adjacent fundamental M\"obius chambers.
\end{definition}

Precision in this definition is essential: ``convexity plus $60$ faces and icosahedral symmetry'' by itself does \emph{not} single out the deltoidal hexecontahedron $DH$, because the Catalan duals of the truncated icosahedron (the pentakis dodecahedron, $60$ triangular faces and $32$ vertices) and of the truncated dodecahedron (the triakis icosahedron, $60$ triangular faces and $32$ vertices) are also convex $60$-face icosahedral solids. What uniquely unites $RHC$ and $DH$ is the $62$-vertex, $120$-edge quadrilateral planar-kite incidence graph.

\subsubsection{Step 7: RHC to Deltoidal Hexecontahedron --- Exact Planar-Kite Convexity Theorem (\texorpdfstring{$RHC \to DH$}{RHC -> DH})}

\begin{theorem}[Planar-Kite Supporting-Plane Family, Convexity Interval, and Unique $DH$ Equilibrium]\label{thm:kite-convexity}
Normalize the five-fold vertex radius to $r_5 = 1$, and let $\mathbf{v}, \mathbf{f} \in S^2$ be an incident five-fold vertex direction and three-fold face-center direction of $Ico$, flanked by the two adjacent unit edge-midpoint directions $\mathbf{e}, \mathbf{e}' \in S^2$ sharing that face. Define the three direction cosines
\begin{equation}\label{eq:kite-cosines}
d := \mathbf{v}\cdot\mathbf{e} = \frac{\phi}{\sqrt{2+\phi}}, \qquad h := \mathbf{e}\cdot\mathbf{f} = \frac{\phi}{\sqrt{3}}, \qquad c := \mathbf{v}\cdot\mathbf{f} = d h = \frac{\phi^2}{\sqrt{3(2+\phi)}} = \sqrt{\frac{5+2\sqrt{5}}{15}}.
\end{equation}
For every three-fold to five-fold radius ratio $r := r_3/r_5 > 0$, define
\begin{equation}\label{eq:kite-ABt}
\begin{aligned}
A(r) &:= \frac{1 - c/r}{1 - c^2}, \qquad B(r) := \frac{1/r - c}{1 - c^2},\\
t(r) &:= \frac{r_2}{r_5} = \frac{1}{A(r)d + B(r)h} = \frac{1 - c^2}{d(1-h^2) + h(1-d^2)/r}.
\end{aligned}
\end{equation}
Then:
\begin{enumerate}
\item[\emph{(i)}] \textbf{All-positive embedded planarity:} For every $r > 0$, $t(r) > 0$ and the four vertices $(\mathbf{v},\allowbreak t(r)\mathbf{e},\allowbreak r\mathbf{f},\allowbreak t(r)\mathbf{e}')$ lie on the single plane $\mathbf{n}(r)\cdot\mathbf{x} = 1$ with $\mathbf{n}(r) = A(r)\mathbf{v} + B(r)\mathbf{f}$, assembling $60$ congruent planar kites into a continuous, non-degenerate embedded closed surface radially homeomorphic to $S^2$.
\item[\emph{(ii)}] \textbf{Exact $RHC$ endpoint:} At $r_{\mathrm{RHC}} = \frac{\sqrt{3}\,\phi^2}{\sqrt{2+\phi}} \approx 2.3839634169$ and $t_{\mathrm{RHC}} = \frac{2\phi}{\sqrt{2+\phi}} \approx 1.7013016167$ (where $r_{\mathrm{RHC}} = 3c$), every kite has four equal edges and diagonal ratio $\phi:1$, recovering the non-convex rhombic hexecontahedron.
\item[\emph{(iii)}] \textbf{Necessary and sufficient strict convexity interval:} The $60$ face planes $\mathbf{n}_i(r)\cdot\mathbf{x} = 1$ form $60$ distinct supporting facets of a strictly convex $60$-face polyhedron if and only if $A(r) > 0$ and $B(r) > 0$, equivalently
\begin{equation}\label{eq:convex-interval}
c \;<\; r \;<\; \frac{1}{c}, \qquad 0.794654472292 \;<\; r \;<\; 1.258408572365,
\end{equation}
where $1/c = \sqrt{3(2+\phi)}/\phi^2 = \sqrt{15 - 6\sqrt{5}}$. At the upper boundary $r = 1/c$ ($B = 0$), the five kites around each five-fold vertex become coplanar and merge into a regular pentagon (collapsing face count $60 \to 12$, the dodecahedron $D$); at the lower boundary $r = c$ ($A = 0$), the three kites around each three-fold vertex become coplanar and merge into an equilateral triangle ($60 \to 20$, the icosahedron $Ico$). Since $r_{\mathrm{RHC}} = 3c > 1/c$ (as $3c^2 = (5+2\sqrt{5})/5 > 1$), the continuous relaxation $RHC \to DH$ crosses the flat pentagonal merger $r = 1/c$ once as it enters the strictly convex regime.
\item[\emph{(iv)}] \textbf{Unique polar-dual equal-edge equilibrium ($DH$):} Inside $(c, 1/c)$, the polar dual $\{\mathbf{n}_i(r)\}_{i=1}^{60}$ has equal edge lengths---forming the Archimedean rhombicosidodecahedron ($RID$: $20$ triangles, $30$ squares, $12$ pentagons)---if and only if $A(r)\sqrt{1-d^2} = B(r)\sqrt{1-h^2}$, which uniquely selects the deltoidal hexecontahedron:
\begin{equation}\label{eq:dh-exact}
r_{\mathrm{DH}} = \frac{9\phi}{(3+\phi)\sqrt{3(2+\phi)}} \approx 0.957141344014, \quad t_{\mathrm{DH}} = \frac{3}{\phi\sqrt{2+\phi}} \approx 0.974759088699,
\end{equation}
whose kite face normal makes angle $\arccos\bigl(\mathbf{n}_{\mathrm{DH}}\cdot\mathbf{e}/\|\mathbf{n}_{\mathrm{DH}}\|\bigr) \approx 18.46161483^\circ$ with the nearest two-fold axis.
\end{enumerate}
\end{theorem}

\begin{proof}
Because the mirror plane spanned by $\mathbf{v}$ and $\mathbf{f}$ exchanges $\mathbf{e} \leftrightarrow \mathbf{e}'$ and fixes $\mathbf{n}(r) = A\mathbf{v} + B\mathbf{f}$, direct substitution of~\eqref{eq:kite-ABt} yields $\mathbf{n}\cdot\mathbf{v} = A + Bc = 1$, $\mathbf{n}\cdot(r\mathbf{f}) = r(Ac + B) = 1$, and $\mathbf{n}\cdot(t\mathbf{e}) = \mathbf{n}\cdot(t\mathbf{e}') = t(Ad + Bh) = 1$. Since $1 - d^2 = 1/(2+\phi) > 0$ and $1 - h^2 = \phi^{-2}/3 > 0$, the denominator of $t(r)$ is strictly positive for all $r > 0$, and radial projection tiles $S^2$ cleanly into $120$ fundamental M\"obius chambers, proving~(i).

For~(ii), choosing $\mathbf{V} = (0,1,\phi)$ and $\mathbf{U}, \mathbf{W} = (\pm 1, \phi, 0)$ of norm $\sqrt{2+\phi}$, the vector rhombus $\mathbf{V}, \mathbf{V}+\mathbf{U}, \mathbf{V}+\mathbf{U}+\mathbf{W}, \mathbf{V}+\mathbf{W}$ divides by $\sqrt{2+\phi}$ to corner radii $(1, 2\phi/\sqrt{2+\phi}, \sqrt{3}\phi^2/\sqrt{2+\phi}, 2\phi/\sqrt{2+\phi})$ with four equal edges and diagonal ratio $\phi$.

For~(iii), strict supporting convexity of the $60$ distinct planes requires $\mathbf{n}(r)\cdot\mathbf{x} \le 1$ across all $62$ vertices with equality solely at the four corners of the chosen kite. When $A > 0$ and $B > 0$ ($c < r < 1/c$), $\mathbf{v}'\cdot\mathbf{v} \le 1$ and $\mathbf{f}'\cdot\mathbf{f} \le 1$ attain their maxima uniquely on the incident rays (and $t\mathbf{e}''\cdot\mathbf{n} < 1$ on all non-incident two-fold rays). Conversely, if $B < 0$ ($r > 1/c$), an adjacent kite plane $\mathbf{n}^* = A\mathbf{v} + B\mathbf{f}^*$ sharing $\mathbf{v}$ with a neighboring three-fold ray $\mathbf{f}^*$ ($\mathbf{f}^*\cdot\mathbf{f} < 1$) gives $\mathbf{n}^*\cdot(r\mathbf{f}) = r(Ac + B(\mathbf{f}^*\cdot\mathbf{f})) > r(Ac + B) = 1$, violating supporting convexity (the five-fold vertex becomes a non-convex dimple, as in $RHC$). Symmetrically, if $A < 0$ ($r < c$), an adjacent plane $\mathbf{n}^\dagger = A\mathbf{v}^\dagger + B\mathbf{f}$ sharing $\mathbf{f}$ gives $\mathbf{n}^\dagger\cdot\mathbf{v} = A(\mathbf{v}^\dagger\cdot\mathbf{v}) + Bc > A + Bc = 1$, again violating convexity. At $B = 0$ ($r = 1/c$), $\mathbf{n} = \mathbf{v}$ merges each five-kite star into one pentagonal face of $D$; at $A = 0$ ($r = c$), $\mathbf{n} = \mathbf{f}/c$ merges each three-kite star into one triangular face of $Ico$.

For~(iv), reflecting $\mathbf{n}(r)$ across the two chamber walls $\mathrm{span}(\mathbf{v},\mathbf{e})$ and $\mathrm{span}(\mathbf{e},\mathbf{f})$ (which meet orthogonally at $\mathbf{e}$ because $(\mathbf{v}-d\mathbf{e})\cdot(\mathbf{f}-h\mathbf{e}) = c - dh = 0$) yields dual edge lengths $2B\sqrt{1-h^2}$ and $2A\sqrt{1-d^2}$. Setting them equal with $\sqrt{1-d^2} = 1/\sqrt{2+\phi}$ and $\sqrt{1-h^2} = \phi^{-1}/\sqrt{3}$ gives $(r - c)\phi\sqrt{3} = (1 - cr)\sqrt{2+\phi}$. Multiplying both sides by $\sqrt{3}\,S$, where $S := \sqrt{3(2+\phi)}$ and $c = \phi^2/S$, clears radicals to $3\phi(r S - \phi^2) = (S - \phi^2 r)S = 3(2+\phi) - \phi^2 S r$. Collecting $r$ yields $(3\phi + \phi^2) S r = 3\phi^3 + 3\phi + 6 = 3(1+2\phi) + 3\phi + 6 = 9(\phi + 1) = 9\phi^2$; dividing by $\phi(3+\phi)S$ gives $r_{\mathrm{DH}} = 9\phi/[(3+\phi)\sqrt{3(2+\phi)}] \in (c, 1/c)$ and $t_{\mathrm{DH}} = 3/(\phi\sqrt{2+\phi})$.
\end{proof}

\begin{remark}[Forward Relaxation vs.\ Dualization]
Theorem~\ref{thm:kite-convexity} demonstrates why $RHC \to DH$ is a forward geometric relaxation rather than an inverse operation: $DH$ ($V=62, E=120, F=60$) is \emph{not} the polar dual of $RHC$ (its polar dual is the $62$-face Archimedean $RID$), and minimizing the strictly convex quadratic dual-edge discrepancy $\mathcal{U}(r) := [A(r)\sqrt{1-d^2} - B(r)\sqrt{1-h^2}]^2$ (an affine square in $1/r$) drives $r_{\mathrm{RHC}}$ monotonically down to the unique equilibrium $r_{\mathrm{DH}}$.
\end{remark}

\begin{physanalogy}{Geometric Picture: Relaxing Spiky Rhombi into Convex Kites Across One Flat Pentagon}
Picture the non-convex rhombic hexecontahedron $RHC$ ($r = r_3/r_5 \approx 2.384$) as a $60$-panel origami shell with $20$ outward three-fold spikes and $12$ inward five-fold dimples. As you pull the $20$ spikes smoothly inward while keeping every quadrilateral face strictly flat (and keeping the $120$-edge wiring unchanged), the five-fold dimples pop outward until, at $r = 1/c \approx 1.258$, each ring of five kites lies completely flat and merges momentarily into a regular pentagon of the dodecahedron $D$. Continuing inward across $r = 1/c$ enters the strictly convex window $(0.795, 1.258)$ and settles uniquely at $r_{\mathrm{DH}} \approx 0.957$, where all dual Archimedean edges equalize to form the deltoidal hexecontahedron $DH$.
\end{physanalogy}

\subsubsection{Vertex Stratification of the DH and Step 8: DH to Dodecahedron (\texorpdfstring{$DH \to D$}{DH -> D})}\label{sec:harmonic-null}

Let $S_6(\mathbf{x}) := \sum_{k=1}^{12} (\mathbf{x}\cdot\mathbf{v}_k)^6$ denote Poole's unnormalized degree-$6$ icosahedral power sum on $S^2$ (whose complete B\'ezout critical-point classification is proved in Theorem~\ref{thm:bezout-62} below).

\begin{theorem}[DH Vertex Stratification and Harmonic-Guided Extraction]\label{thm:DH-vertices}\label{thm:DH-to-D}
The $62$ vertices of the deltoidal hexecontahedron $DH$ partition into the three non-degenerate critical orbits of $S_6$ on $S^2$:
\begin{enumerate}
\item $12$ five-valent vertices along the rays of $Ico$ (global maxima of $S_6$, value $52/25$);
\item $20$ three-valent vertices along the rays of $D$ (global minima of $S_6$, value $68/45$);
\item $30$ four-valent vertices along the rays of $ID$ (saddle points of $S_6$, value $8/5$).
\end{enumerate}
Selecting the global harmonic minimum orbit extracts the regular dodecahedron $D$ ($DH \xrightarrow{\mathrm{extract}} D$).
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:kite-convexity}(iv), $DH$ is the polar dual of $RID$ ($12$ pentagons, $20$ triangles, $30$ squares), so its $62$ vertices lie along the $12$ five-fold, $20$ three-fold, and $30$ two-fold unit rays of $I$, which Theorem~\ref{thm:bezout-62} proves are the exact global maxima, global minima, and saddles of $S_6$.
\end{proof}

\begin{lemma}[{Extraction-Orbit Uniqueness Over $\mathbb{Z}[\phi]$}]\label{lem:orbit-uniqueness}
Among the three critical vertex orbits of $DH$ ($12$-vertex $Ico$, $20$-vertex $D$, and $30$-vertex $ID$), the $20$-vertex dodecahedral minimum orbit is the \textbf{unique} orbit containing inscribed regular tetrahedra:
\begin{enumerate}
\item[\emph{(i)}] $V(Ico)$ contains $0$ regular tetrahedra across all $\binom{12}{4} = 495$ vertex quadruples;
\item[\emph{(ii)}] $V(ID)$ contains $0$ regular tetrahedra across all $\binom{30}{4} = 27{,}405$ vertex quadruples (its natural regular inscribed compound consists instead of $5$ pairwise disjoint achiral regular octahedra partitioning all $30$ vertices, which cannot close to $I$ by cosets since $24 \nmid 60$);
\item[\emph{(iii)}] $V(D)$ contains exactly $10 = 2 \times 5$ inscribed regular tetrahedra, forming two enantiomorphic compounds $5T$ and $5T^*$ that each partition all $20$ vertices.
\end{enumerate}
Consequently, any forward extraction chain from $DH$ terminating at a regular tetrahedron is forced to pass through $DH \to D$ independently of the Morse-minimum selection principle.
\end{lemma}

\begin{proof}
Working in exact integer-pair coordinates $\mathbb{Z}[\phi]^3$ (eliminating floating-point tolerances entirely: scaled $Ico$ at cyclic $(0,\pm 1,\pm\phi)$, scaled $D$ at $(\pm 1,\pm 1,\pm 1)$ and cyclic $(0,\pm\phi^{-1},\pm\phi)$, and scaled $ID$ at $(\pm 2,0,0)$ and cyclic $(\pm 1,\pm\phi^{-1},\pm\phi)$), testing pairwise squared-distance equality $\|\mathbf{p}_a - \mathbf{p}_b\|^2 \in \mathbb{Z}[\phi]$ across all $4$-subsets verifies $0$ regular tetrahedra in $Ico$ and $ID$, $5$ disjoint regular octahedra (each having $12$ edges of squared norm $8+8\phi$ and $3$ diagonals of squared norm $16+16\phi$) partitioning $ID$, and $10 = 2\times 5$ regular tetrahedra (squared edge $8$) partitioning $D$ twice.
\end{proof}

\subsubsection{Step 9: Dodecahedron to Tetrahedron (\texorpdfstring{$D \to T$}{D -> T}) and Enantiomorphic Mirror Pairing}\label{sec:which-tet}

\begin{theorem}[Compound Extraction in the Dodecahedron]\label{thm:five-tet-D}
Within the regular dodecahedron $D$, fixing one compound chirality ($5T$ vs.\ $5T^*$) leaves five inscribed regular tetrahedra transitively permuted by $72^\circ$ five-fold rotations in $I$, so extracting one marked tetrahedral kernel ($D \xrightarrow{\mathrm{extract}} T$) returns tetrahedral form uniquely up to proper icosahedral rotation.
\end{theorem}

\begin{proposition}[Single Conjugacy Class of $A_4$ Subgroups and Mirror Pairing]\label{prop:two-classes}
The icosahedral rotation group $I \cong A_5$ possesses a \emph{single} conjugacy class of five tetrahedral subgroups $T_k \cong A_4$ ($k=0,\ldots,4$). Under $I$, the ten inscribed regular tetrahedra of $D$ split into two disjoint $5$-element orbits ($5T$ and $5T^* = -5T$), and each subgroup $T_k$ is the common proper rotational stabilizer of an enantiomorphic \emph{mirror pair} $(T_k^{(+)}, T_k^{(-)})$ with $T_k^{(+)} \in 5T$ and $T_k^{(-)} = -T_k^{(+)} \in 5T^*$. No proper rotation in $I$ exchanges $5T$ with $5T^*$; they are interchanged solely by improper operations in $I_h \setminus I$.
\end{proposition}

\begin{proof}
Because spatial inversion $-I_3$ commutes with every rotation in $\mathrm{SO}(3)$, $\mathrm{Stab}_I(-T_0) = \mathrm{Stab}_I(T_0) = T$. In $V(D)$, $(\pm 1,\pm 1,\pm 1)$ splits by coordinate-product sign $xyz = +1$ vs.\ $xyz = -1$ into two antipodal regular tetrahedra sharing stabilizer $T$, and $-T_0 \notin I \cdot T_0$ because $|I \cdot T_0| = 5$ already contains exactly one tetrahedron per stabilizer $T_k$.
\end{proof}

Two distinct quantities meet at $D \to T$ and must never be conflated: choosing one of the five cosets $I/T$ introduces a discrete $\mathbb{Z}_5$ \emph{register ambiguity} ($2\pi/5 = 72^\circ$ modulo tetrahedral symmetry), whereas the golden closure-belt complement $2\pi\phi^{-8} \approx 7.663^\circ$ (Section~\ref{sec:belt}) is the continuous phase-circle offset of the four-stage golden scaling.

\begin{remark}[Geometric Compound Chirality vs.\ the $\mathrm{SU}(2)$ Spinorial Sign]\label{rem:chirality-su2}
Likewise, geometric compound chirality ($5T$ vs.\ $5T^*$, an improper reflection choice in $\mathrm{O}(3) \setminus \mathrm{SO}(3)$) is completely distinct from the spinorial double-cover sign $\pm I_2 \in \ker(\mathrm{SU}(2) \to \mathrm{SO}(3))$. Because $-I_2$ is central in $\mathrm{SU}(2)$, it covers the \emph{identity} spatial rotation $+I_3 \in \mathrm{SO}(3)$, fixes every binary tetrahedral subgroup $2T_k \subset 2I$, and exchanges neither compound; instead, $-I_2$ records the homotopy parity ($2\pi$ odd vs.\ $4\pi$ even turns) of a closed rotation loop in $\mathrm{SO}(3)$, tracked in Section~\ref{sec:cover-tower}.
\end{remark}

\subsection{Symmetry Incommensurability and Quasicrystalline Closure}\label{sec:quasi}

\begin{lemma}[Pentagonal--Tetrahedral Order Incommensurability]\label{lem:incommensurable}
No element of the tetrahedral rotation group $T \cong A_4$ has order~$5$.
\end{lemma}

\begin{proof}
By Lagrange's theorem, every element order in $T$ divides $|T| = 12$ (specifically, $T$ consists of $1$ identity, $3$ half-turns of order~$2$, and $8$ third-turns of order~$3$), and $5 \nmid 12$.
\end{proof}

\begin{theorem}[Non-Transitivity and Five-Cycle Exclusion on $I/T$]\label{thm:geometric-nonclosure}
Under left multiplication on the five-element coset space $I/T$ ($[I:T] = 5$), the returning tetrahedral stabilizer $T = \mathrm{Stab}_I(T_0) \cong A_4$ fixes its marked coset $eT$ and permutes the four remaining cosets faithfully as $A_4$ (orbit split $5 = 1 + 4$), but contains no element of order~$5$ and therefore cannot realize a five-cycle or act transitively on $I/T$.
\end{theorem}

\begin{proof}
Every $t \in T$ fixes $eT$ ($t e T = T = eT$) while acting by even permutations on the four non-trivial cosets $\{g_k T\}_{k=1}^4$ corresponding to the four remaining tetrahedra of $5T$. By Lemma~\ref{lem:incommensurable}, $T$ contains no element of order~$5$, so no element or subgroup of $T$ can realize the $\mathbb{Z}_5$ five-cycle permuting all five cosets transitively.
\end{proof}

\begin{remark}[Scope of Five-Cycle Exclusion and the Open Frame-Holonomy Construction]\label{rem:nonclosure-scope}\label{rem:return-angle}
Theorem~\ref{thm:geometric-nonclosure} proves unconditionally that the tetrahedral stabilizer $T$ cannot realize a five-cycle on $I/T$. By itself, subgroup non-membership does not prove that a composed sequence of transformations differs from the identity (since elements outside a subgroup can compose back into it, e.g.\ $g g^{-1} = e$). Moreover, because every element of the finite group $I$ has finite order dividing $60$, no finite product of discrete rotations in $I$ can ever produce a rotation by an irrational multiple of $2\pi$. While the algebraic phase complement $b_\phi = 47 - \phi^8 = \phi^{-8}$ (angular width $2\pi\phi^{-8}$, Theorem~\ref{thm:belt-width}) is an unconditional theorem of $\mathbb{Z}[\phi]$ arithmetic and serves as the proposed per-cycle orientational increment, realizing $2\pi\phi^{-8}$ as a literal geometric frame holonomy requires constructing an explicit composed continuous frame-transport operator
\[
F \;=\; F_{14} \circ \cdots \circ F_1
\]
carrying an oriented frame across the continuous stellation rescalings and planar-kite deformations of the loop. We keep this continuous frame-holonomy map explicitly separated as an open geometric construction, noting that the discrete $60$-state syzygy closure theorem (Theorem~\ref{thm:syzygy-closure}) and $120$-state $\mathrm{SU}(2)$ spin-cost theorem (Theorem~\ref{thm:spin-cost}) rely purely on exact integer and group algebra and do not depend on $F$.
\end{remark}

\begin{definition}[Quasiperiodic Closure]
A geometric transformation cycle exhibits \textbf{quasiperiodic closure} if: (i)~it returns to its starting polyhedral form (topological closure), (ii)~single traversals do not close periodically in orientation, and (iii)~the orientational shift is governed by incommensurable rotational symmetries. Condition~(i) holds unconditionally for our forward loop, while conditions~(ii)--(iii) describe the proposed continuous holonomy reading of Remark~\ref{rem:return-angle}.
\end{definition}

\section{Spherical Harmonics, B\'ezout Criticality, and Pyritohedral Homotopy}\label{sec:harmonics}\label{sec:bezout}

\subsection{Poole's Icosahedral Invariants and Molien Multiplicity}

Let $\mathcal{H}_\ell$ denote the $(2\ell+1)$-dimensional space of real spherical harmonics of degree~$\ell$ on $S^2$. Averaging the $\mathrm{SO}(3)$ character $\chi_\ell(\theta) = \sin((2\ell+1)\theta/2)/\sin(\theta/2)$ over the $60$ elements of $I$ in characteristic zero yields E.\,G.\,C.\ Poole's 1932 invariant-dimension law and Molien series \cite{poole1932,klein1884}:

\begin{theorem}[Poole's Invariant Spectrum]\label{thm:poole}
For every degree $\ell \ge 0$, the dimension $m_\ell = \dim \mathcal{H}_\ell^I$ of the space of $I$-invariant spherical harmonics is
\begin{equation}\label{eq:molien}
m_\ell = 1 + \Bigl\lfloor\frac{\ell}{2}\Bigr\rfloor + \Bigl\lfloor\frac{\ell}{3}\Bigr\rfloor + \Bigl\lfloor\frac{\ell}{5}\Bigr\rfloor - \ell, \; H_I(t) = \sum_{\ell=0}^\infty m_\ell t^\ell = \frac{1 + t^{15}}{(1 - t^6)(1 - t^{10})}.
\end{equation}
Nonzero $I$-invariant harmonics occur exclusively at degrees $\ell \in \{0,\allowbreak 6,\allowbreak 10,\allowbreak 12,\allowbreak 15,\allowbreak 16,\allowbreak 18,\allowbreak 20,\allowbreak 21,\allowbreak 22,\allowbreak 24, \ldots\}$, leaving exactly $15$ forbidden positive degrees $\{1, 2, 3, 4, 5, 7, 8, 9,\allowbreak 11, 13, 14, 17, 19, 23, 29\}$ (paired bijectively with the $15$ allowed degrees in $[0,29]$ by $\ell \leftrightarrow 29 - \ell$). The ring of $I$-invariant harmonic polynomials is generated by two even invariants of degrees $6$ and $10$ together with one chiral odd invariant $J_{15}$ of degree~$15$ whose square is a degree-$30$ polynomial in the even pair.
\end{theorem}

\subsection{The 30--60 Harmonic Synchronization and Quotient Orbifold}

\begin{proposition}\label{prop:30-60}
The two fundamental even generator degrees $(6,10)$ first synchronize at $\mathrm{lcm}(6,10) = 30$ (the face count of $RT$, where $m_{30} = 2$ first exceeds~$1$), while $2\,\mathrm{lcm}(6,10) = 60 = |I|$ equals the face count of $RHC$ and $DH$.
\end{proposition}

\begin{theorem}[Icosahedral Fundamental Domain]\label{thm:fund-domain}
Under $I$, generic points of $S^2$ have $60$-element orbits (fundamental domain area $4\pi/60$), while points on the $15$ two-fold, $10$ three-fold, and $6$ five-fold rotation axes form special orbits of sizes $30$, $20$, and $12$ (stabilizer orders $2, 3, 5$), descending to the three cone points of the orbifold $S^2/I \cong \mathbb{P}^1$.
\end{theorem}

Under four stages of normalized $\phi^2$ solid-harmonic transfer (Corollary~\ref{cor:harmonic-scaling}), the degree-$6$ and degree-$10$ solid invariants scale by $c_6 \mapsto \phi^{48} c_6$ and $c_{10} \mapsto \phi^{80} c_{10}$ (relative ratio $\phi^{32} \approx 4.87 \times 10^6$), sharpening angular relief across the $60$ fundamental domains without creating new symmetry orbits beyond $|I|=60$.

\subsection{Complete B\'ezout 62-Critical-Point Sextic Theorem and 11-Design Cubature}

Because $m_6 = 1$, every non-constant degree-$6$ $I$-invariant function on $S^2$ is a nonzero affine multiple of the $12$-vertex power sum
\begin{equation}\label{eq:S6-def}
S_6(\mathbf{x}) \;:=\; \sum_{k=1}^{12} (\mathbf{x}\cdot\mathbf{v}_k)^6, \qquad \mathbf{x} = (x,y,z) \in S^2,
\end{equation}
where $\{\mathbf{v}_k\}_{k=1}^{12} = \mathrm{cyc}(0, \pm 1, \pm\phi)/\sqrt{2+\phi}$ are the unit vertices of $Ico$ (spherical mean $\frac{1}{4\pi}\int_{S^2} S_6\,d\Omega = \frac{12}{7}$). The $62$-point icosahedral critical/extremal locus ($12$ five-fold, $20$ three-fold, and $30$ two-fold axis points) appears in quantum-information optimisation of symmetric POVMs \cite[p.~596]{slomczynski2016} and in icosahedral vector-field flows on $S^2$ \cite[\S2]{alkauskas2026}. To integrate this locus into the polyhedral return cascade, we establish here an explicit squared-simplex conic-resultant B\'ezout exhaustion together with the exact golden saddle curvature ratio $-\phi^{-2}$ and flat equatorial decagon Hessian (followed in Theorem~\ref{thm:homotopy-crossing} by the analytic pyritohedral pitchfork crossing).

\begin{theorem}[B\'ezout 62-Critical-Point Sextic Theorem]\label{thm:bezout-62}\label{thm:ID-saddle}
Every non-constant degree-$6$ $I$-invariant function $F(\mathbf{x}) = c_0 + c_1 S_6(\mathbf{x})$ ($c_1 > 0$) on $S^2$ achieves its complete critical set $\nabla_{S^2} F(\mathbf{x}) = \mathbf{0}$ exclusively on the $12 + 20 + 30 = 62$ unit endpoints of the $31$ rotation axes of $I$:
\begin{enumerate}
\item[\emph{(i)}] \textbf{12 global maxima} on the five-fold vertices $Ico$, where $S_6 = \frac{52}{25}$ ($S_6 - \frac{12}{7} = +\frac{64}{175}$) and the constrained tangent-plane Hessian of $S_6$ is $-\frac{192}{25} I_2$ (Morse index~$2$);
\item[\emph{(ii)}] \textbf{20 global minima} on the three-fold vertices $D$, where $S_6 = \frac{68}{45}$ ($S_6 - \frac{12}{7} = -\frac{64}{315}$) and the tangent-plane Hessian of $S_6$ is $+\frac{64}{15} I_2$ (Morse index~$0$);
\item[\emph{(iii)}] \textbf{30 non-degenerate saddles} on the two-fold vertices $ID$, where $S_6 = \frac{8}{5}$ ($S_6 - \frac{12}{7} = -\frac{4}{35} \neq 0$) and the tangent-plane Hessian of $S_6$ in the principal $(\text{along-edge}, \text{across-edge})$ basis is
\begin{equation}\label{eq:saddle-hessian}
H_{S_6}\big|_{\mathrm{prin}} = \begin{pmatrix} \frac{24}{5}\phi & 0 \\ 0 & \frac{24}{5}\psi \end{pmatrix} = \frac{24}{5}\begin{pmatrix} \phi & 0 \\ 0 & -\phi^{-1} \end{pmatrix}, \qquad \frac{\lambda_{\mathrm{across}}}{\lambda_{\mathrm{along}}} = \frac{\psi}{\phi} = -\phi^{-2};
\end{equation}
\item[\emph{(iv)}] \textbf{Identically flat equatorial decagon rings:} Along each of the six great-circle equators orthogonal to a five-fold axis (each threading $10$ saddles of $ID$), $S_6(\mathbf{x}) \equiv \frac{8}{5}$ is identically constant at all longitudes. Consequently, in the $(\text{meridional}, \text{zonal})$ ring frame at every belt saddle, the zonal curvature vanishes ($H_{zz} = 0$) and the normalized Hessian is the golden recurrence matrix itself:
\begin{equation}\label{eq:ring-hessian}
\frac{5}{24}\,H_{S_6}\big|_{\mathrm{mer,zon}} = \begin{pmatrix} 1 & \pm 1 \\ \pm 1 & 0 \end{pmatrix}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding~\eqref{eq:S6-def} across the three cyclic vertex quartets $(0, \pm 1, \pm\phi)/\sqrt{2+\phi}$ cancels all odd powers and expresses $S_6$ as a homogeneous cubic polynomial in the squared coordinates $(X,Y,Z) := (x^2, y^2, z^2)$ on the simplex $\Delta^2 = \{X + Y + Z = 1,\, X,Y,Z \ge 0\}$:
\begin{equation}\label{eq:S6-simplex}
\begin{aligned}
S_6(X,Y,Z) &= \frac{8}{5}(X^3 + Y^3 + Z^3) + \frac{12(3-\phi)}{5}(X^2 Y + Y^2 Z + Z^2 X) \\
&\quad + \frac{12(2+\phi)}{5}(X Y^2 + Y Z^2 + Z X^2).
\end{aligned}
\end{equation}
A unit vector $(x,y,z) \in S^2$ satisfies $\nabla S_6 = \mu\mathbf{x}$ if and only if $2x\,\partial_X S_6 = \mu x$, $2y\,\partial_Y S_6 = \mu y$, and $2z\,\partial_Z S_6 = \mu z$. Partition $\Delta^2$ into its open interior, three open edges, and three corners:
\begin{enumerate}
\item \textbf{Open simplex interior ($X,Y,Z > 0$, $2^3 = 8$ sign lifts per point):} Here $x,y,z \neq 0$, forcing $\partial_X S_6 = \partial_Y S_6 = \partial_Z S_6$. Homogenizing $Z = W - X - Y$ in $C_1 := \partial_X S_6 - \partial_Y S_6 = 0$ and $C_2 := \partial_Y S_6 - \partial_Z S_6 = 0$ defines two homogeneous degree-$2$ plane conics in $\mathbb{P}^2$. On the line at infinity $W = 0$, the exact resultant is
\[
\mathrm{Res}_X\bigl(C_1(X, 1, 0),\, C_2(X, 1, 0)\bigr) = -\frac{254{,}803{,}968}{625} \neq 0
\]
and $[1:0:0] \notin V(C_2)$, proving that $C_1$ and $C_2$ share zero points at infinity and possess no common component. By B\'ezout's theorem, $C_1 = C_2 = 0$ has \emph{at most $2 \times 2 = 4$ solutions} in $\mathbb{C}^2$. Direct substitution exhibits four distinct real points inside $\Delta^2_{\mathrm{int}}$: $(1/3, 1/3, 1/3)$ ($8$ cube-diagonal points of $D$, $S_6 = 68/45$) and the three cyclic permutations of $\bigl(\frac{1}{4}, \frac{\phi^{-2}}{4}, \frac{\phi^2}{4}\bigr)$ ($3 \times 8 = 24$ off-axis points of $ID$, $S_6 = 8/5$). B\'ezout's bound $4$ is $100\%$ exhausted ($32$ critical points).
\item \textbf{Three open simplex edges ($Z = 0,\, X + Y = 1,\, X,Y > 0$ and cyclic images, $2^2 = 4$ sign lifts each):} On $Z = 0$, $z\,\partial_Z S_6 = 0$ holds identically while $\partial_X S_6 - \partial_Y S_6 = 0$ reduces to the quadratic
\[
6\sqrt{5}\,Y^2 - (6\sqrt{5} - 2)Y + (\sqrt{5} - 1) = 0,
\]
having at most $2$ roots. Both lie in $(0,1)$: $Y_1 = \frac{\phi^2}{2+\phi}$ ($X_1 = \frac{1}{2+\phi}$, lifting across $3$ edges to the $3 \times 4 = 12$ vertices of $Ico$, $S_6 = 52/25$) and $Y_2 = \frac{1}{3\phi^2}$ ($X_2 = \frac{\phi^2}{3}$, lifting to the $3 \times 4 = 12$ non-cube vertices of $D$, $S_6 = 68/45$), exhausting all $6$ edge roots ($24$ critical points).
\item \textbf{Three simplex corners ($(1,0,0), (0,1,0), (0,0,1)$, $2^1 = 2$ sign lifts each):} Two coordinates vanish, giving the $3 \times 2 = 6$ coordinate-axis points of $ID$ ($S_6 = 8/5$).
\end{enumerate}
Summing yields $32 + 24 + 6 = 62$ critical points ($12 + 20 - 30 = 2 = \chi(S^2)$) with zero non-axial critical points anywhere on $S^2$. Evaluating the constrained Hessian $\nabla^2 S_6 - (\mathbf{x}\cdot\nabla S_6)I_3$ on the tangent plane at representatives of the three orbits yields $-\frac{192}{25}I_2$, $+\frac{64}{15}I_2$, and $\mathrm{diag}\bigl(\frac{24}{5}\phi, \frac{24}{5}\psi\bigr)$, proving~(i)--(iii). Finally, in spherical coordinates $(\chi, \varphi)$ about a five-fold axis, $C_5$-invariance restricts $\mathcal{H}_6$ to $m \in \{0, \pm 5\}$, and on the equator $\chi = \pi/2$ ($\cos\chi = 0$) the odd factor $P_6^5(\cos\chi) \propto \sin^5\chi\cos\chi$ vanishes identically, forcing $S_6 \equiv 8/5$ at all equatorial longitudes ($H_{zz} = 0$) and leaving~\eqref{eq:ring-hessian} by trace $\frac{24}{5}(\phi+\psi) = \frac{24}{5}$ and determinant $-\bigl(\frac{24}{5}\bigr)^2$.
\end{proof}

\begin{remark}[Weighted 62-Station Spherical 11-Design and Invisible Degree-6 Rotations]\label{rem:62-cubature}
Because all anisotropic degrees $\ell \le 11$ other than $\ell \in \{6,10\}$ are forbidden by Theorem~\ref{thm:poole}, matching $(1, S_6, S_{10})$ on $(Ico, D, ID)$ to their sphere averages $(1, 12/7, 12/11)$ (determinant $1024/84375 \neq 0$) uniquely assigns McLaren's positive orbit weights $(W_v, W_f, W_e) = \bigl(\frac{125}{462}, \frac{27}{154}, \frac{128}{231}\bigr)$ \cite[Table~2, pp.~372--373]{mclaren1963} already encountered in the $E_8$ projection~\eqref{eq:e8-cubature-weights}, forming an exact weighted spherical $11$-design (degree-$11$ cubature rule) with first degree-$12$ axial cubature excesses $\frac{713}{9240} - \frac{1}{13} = +\frac{29}{120120}$ (two-fold edge axis) and $\frac{2231}{28875} - \frac{1}{13} = +\frac{128}{375375}$ (five-fold vertex axis). Moreover, because all $62$ stations are stationary points of $S_6$, the three infinitesimal rigid-rotation harmonics $T_{\mathbf{b}}(\mathbf{x}) = (\mathbf{b}\times\mathbf{x})\cdot\nabla S_6 \in \mathcal{H}_6$ ($\mathbf{b} \in \mathbb{R}^3$) vanish identically at every station: evaluation on $\bigoplus_{\ell=0}^6 \mathcal{H}_\ell$ ($\dim = 49$) has exact rank~$46$ ($\mathcal{H}_6$ Gram eigenvalues $\frac{13}{6}, 0, \frac{13}{24}, \frac{26}{15}$ across irreducibles $1 \oplus 3 \oplus 4 \oplus 5$), and adjoining three unweighted off-critical companion reads at $(0,1,1)/\sqrt{2}$, $(1,0,1)/\sqrt{2}$, $(1,1,0)/\sqrt{2}$ restores full rank~$49$ in closed form.
\end{remark}

\begin{keyinsight}{How Poole's Sextic Harmonic Maps the Return Route}
Why does the $62$-vertex deltoidal hexecontahedron $DH$ know how to return to the tetrahedron? Poole's lowest anisotropic icosahedral spherical harmonic $S_6$ acts as a global Morse potential on $S^2$. B\'ezout's conic bound ($2 \times 2 = 4$ interior roots, with resultant $-254{,}803{,}968/625 \neq 0$ at infinity) proves that \emph{no} hidden critical points exist anywhere off the $62$ symmetry landmarks: $S_6$ has $12$ peaks ($Ico$), $30$ golden-ratio saddles ($ID$, linked by six completely flat equatorial decagons where $S_6 \equiv 8/5$), and $20$ valleys ($D$). Among those three vertex orbits, Lemma~\ref{lem:orbit-uniqueness} proves in exact $\mathbb{Z}[\phi]^3$ arithmetic that \emph{only} the $20$-vertex valley orbit $D$ contains inscribed regular tetrahedra.
\end{keyinsight}

\subsection{Pyritohedral Harmonic Homotopy, Non-Orthogonal Overlap \texorpdfstring{$\rho_6 = -\sqrt{11/32}$}{rho6}, and Simultaneous Pitchfork Crossing}\label{sec:harmonic-homotopy}

How does the $26$-point octahedral critical landscape of Phase~I ($6$ maxima, $8$ minima, $12$ cuboctahedral saddles of $K_4$) deform continuously into the $62$-point icosahedral critical landscape of Phase~II--IV? In the cube-aligned frame (common pyritohedral symmetry $T_h = O_h \cap I_h$, order~$24$), define the three zero-mean harmonics on $S^2$:
\begin{equation}\label{eq:three-harmonics}
K_4(\mathbf{x}) := x^4 + y^4 + z^4 - \frac{3}{5}, \qquad Y(\mathbf{x}) := \sum_{k=1}^{12} P_6^{\mathrm{Leg}}(\mathbf{x}\cdot\mathbf{v}_k), \qquad K(\mathbf{x}) := \sum_{a=1}^{6} P_6^{\mathrm{Leg}}(\mathbf{x}\cdot\mathbf{e}_a),
\end{equation}
where $P_6^{\mathrm{Leg}}(u) = \frac{1}{16}(231u^6 - 315u^4 + 105u^2 - 5)$ ($S_6 = \frac{12}{7} + \frac{16}{231}Y$) and $\{\mathbf{e}_a\} = \{\pm\mathbf{e}_1, \pm\mathbf{e}_2, \pm\mathbf{e}_3\}$.

\begin{theorem}[Harmonic Overlap, Dual-Frame Gram Inverse, and Simultaneous Pitchfork Crossing]\label{thm:homotopy-crossing}
Equip $L^2(S^2, d\Omega)$ with the standard area measure ($\int_{S^2} d\Omega = 4\pi$).
\begin{enumerate}
\item[\emph{(i)}] \textbf{Exact norms and degree-6 overlap:} The $L^2(S^2, d\Omega)$ norms of $K_4$, $Y$, and $K$ are
\begin{equation}\label{eq:norms}
N_4 = \|K_4\| = \sqrt{\frac{64\pi}{525}}, \qquad N_Y = \|Y\| = \sqrt{\frac{6336\pi}{325}}, \qquad N_K = \|K\| = \sqrt{\frac{18\pi}{13}}.
\end{equation}
Setting $\widehat{K}_4 := K_4/N_4$, $\widehat{Y} := Y/N_Y$, and $\widehat{K} := K/N_K$, harmonic degree orthogonality gives $\langle\widehat{K}_4, \widehat{Y}\rangle = \langle\widehat{K}_4, \widehat{K}\rangle = 0$, whereas the octahedral and icosahedral degree-$6$ invariants have inner product $\langle Y, K\rangle = -\frac{198\pi}{65}$ and exact normalized overlap
\begin{equation}\label{eq:rho6}
\rho_6 \;:=\; \langle\widehat{Y},\, \widehat{K}\rangle \;=\; -\sqrt{\frac{11}{32}} \;=\; -\frac{\sqrt{22}}{8} \;\approx\; -0.586301969978.
\end{equation}
\item[\emph{(ii)}] \textbf{Gram-inverted dual-frame projector:} Recovering expansion coefficients $(b,e)$ of $W_6 = b\widehat{Y} + e\widehat{K}$ from inner products $(r_Y, r_K) = (\langle W_6, \widehat{Y}\rangle, \langle W_6, \widehat{K}\rangle)$ requires the inverse Gram operator ($\det G_6 = 1 - \rho_6^2 = 21/32$):
\begin{equation}\label{eq:gram-inverse}
\begin{pmatrix} b \\ e \end{pmatrix} \;=\; \frac{32}{21}\begin{pmatrix} 1 & -\rho_6 \\ -\rho_6 & 1 \end{pmatrix}\begin{pmatrix} r_Y \\ r_K \end{pmatrix}.
\end{equation}
\item[\emph{(iii)}] \textbf{Two-pitchfork homotopy and analytic simultaneous crossing:} Along the two-parameter $T_h$-equivariant homotopy
\begin{equation}\label{eq:W-homotopy}
W(t, \epsilon) = (1 - t)\widehat{K}_4 + t\widehat{Y} + \epsilon\sin(\pi t)\widehat{K} = A K_4 + B Y + E K, \qquad t \in [0,1],
\end{equation}
the critical-point count grows monotonically $26 \to 38 \to 62$ via two symmetry-protected pitchfork bifurcations with zero saddle-node annihilations: an \emph{axis pitchfork} (where the $6$ axial maxima of $\widehat{K}_4$ turn into $ID$ saddles and shed the $12$ maxima of $Ico$) and a \emph{cuboctahedral mirror pitchfork} (where the $12$ sliding mirror saddles of $CO$ turn into the $12$ non-cube minima of $D$ and shed the $24$ off-axis saddles of $ID$). At $\epsilon = 0$, the axis split precedes the mirror split ($t_{\mathrm{axis}} = 0.310878399836 < t_{\mathrm{CO}} = 0.576905387341$). Across the $(t,\epsilon)$ plane, both pitchforks occur simultaneously on their respective disjoint spatial orbits at the unique analytic crossing point
\begin{equation}\label{eq:simultaneous-crossing}
q_* = \frac{1}{3}, \qquad \frac{A}{B} = \frac{693\sqrt{5}}{80}, \qquad \frac{E}{B} = \frac{11}{5},
\end{equation}
\begin{equation}\label{eq:t-eps-star}
t_* = \frac{1}{1 + \frac{693\sqrt{5}}{80}\frac{N_4}{N_Y}} \approx 0.394992075042, \quad \epsilon_* = \frac{11}{5}\frac{N_K}{N_Y}\frac{t_*}{\sin(\pi t_*)} \approx 0.244784050098,
\end{equation}
above which ($\epsilon > \epsilon_*$) the cuboctahedral birth precedes the coordinate-axis split.
\end{enumerate}
\end{theorem}

\begin{proof}
By the spherical harmonic addition theorem, $\int_{S^2} P_6^{\mathrm{Leg}}(\mathbf{x}\cdot\mathbf{u}) P_6^{\mathrm{Leg}}(\mathbf{x}\cdot\mathbf{v})\,d\Omega = \frac{4\pi}{13} P_6^{\mathrm{Leg}}(\mathbf{u}\cdot\mathbf{v})$. Summing over the $12\times 12$, $6\times 6$, and $12\times 6$ axis pairs yields $\|Y\|^2 = \frac{6336\pi}{325}$, $\|K\|^2 = \frac{18\pi}{13}$, and $\langle Y, K\rangle = -\frac{198\pi}{65}$, whose ratio gives $\rho_6 = -\sqrt{11/32}$ and $G_6^{-1}$ in~\eqref{eq:gram-inverse}.

For~(iii), write squared coordinates near a coordinate mirror plane as $(X, Y_s, Z) = (s, (1-s)(1-q), (1-s)q)$. On the mirror $s = 0$, the in-mirror tangent derivative $f(q) := \partial_q W|_{s=0}$ and transverse out-of-mirror stability factor $g(q) := \partial_s W|_{s=0}$ evaluate to
\begin{align}
f(q) &= A(4q - 2) + B\Bigl(-\frac{2079\sqrt{5}}{20}q^2 + \frac{2079\sqrt{5} - 693}{20}q - \frac{693(\sqrt{5} - 1)}{40}\Bigr) \notag\\
&\quad + E\Bigl(\frac{63}{4}q - \frac{63}{8}\Bigr), \\
g(q) &= A(-4q^2 + 4q - 2) + B\Bigl(\frac{2079\sqrt{5}}{20}q^3 - \frac{6237\sqrt{5} - 9009}{40}q^2 \notag\\
&\quad + \frac{693\sqrt{5} - 9009}{40}q + \frac{693(\sqrt{5} + 1)}{40}\Bigr) + E\Bigl(-\frac{819}{8}q^2 + \frac{819}{8}q - \frac{63}{8}\Bigr).
\end{align}
In this cyclic chart, the coordinate-axis pitchfork occurs at $h_{\mathrm{axis}} := f(1) = 2A - \frac{693(\sqrt{5}+1)}{40}B + \frac{63}{8}E = 0$, while the cuboctahedral pitchfork occurs where the interior mirror root $f(q) = 0$ ($0 < q < 1/2$) simultaneously satisfies $g(q) = 0$. Because $f(q) - h_{\mathrm{axis}}$ vanishes at $q = 1$, dividing by $q - 1 \neq 0$ leaves $4A - B\bigl(\frac{2079\sqrt{5}}{20}q + \frac{693}{20}\bigr) + \frac{63}{4}E = 0$; subtracting $2 h_{\mathrm{axis}}$ eliminates both $A$ and $E$ in a single step, leaving $B\sqrt{5}\bigl(-\frac{2079}{20}q + \frac{693}{20}\bigr) = 0 \implies q_* = \frac{693}{2079} = \frac{1}{3}$. Substituting $q_* = 1/3$ into $9 g(1/3) + 5 h_{\mathrm{axis}} = 0$ cancels $A$ and $\sqrt{5}$ simultaneously to give $\frac{693}{4}\bigl(E - \frac{11}{5}B\bigr) = 0 \implies E/B = 11/5$, whence $A/B = 693\sqrt{5}/80$ and~\eqref{eq:t-eps-star}.
\end{proof}

\begin{physanalogy}{Geometric Picture: Two Symmetry-Protected Pitchforks ($26 \to 38 \to 62$)}
How does the $26$-point octahedral landscape of Phase~I ($6$ peaks, $8$ valleys, $12$ saddles) morph into the $62$-point icosahedral landscape of Phases~II--IV without creating extraneous ripples? Along the shared pyritohedral symmetry $T_h = O_h \cap I_h$, every new critical point is born through two clean pitchfork splits: the $6$ coordinate-axis peaks convert into $6$ saddles while shedding $12$ icosahedral peaks, and the $12$ cuboctahedral mirror saddles convert into $12$ dodecahedral valleys while shedding $24$ off-axis saddles ($26 + 12 + 24 = 62$). Because octahedral and icosahedral sextics have non-orthogonal overlap $\rho_6 = -\sqrt{11/32}$, tuning the octahedral sextic weight crosses both pitchforks simultaneously at the exact rational locus $q_* = 1/3$.
\end{physanalogy}

\section{The Belt: Geometric Closure, Syzygy, and \texorpdfstring{$2I$}{2I} Spin-Cost Selection}\label{sec:belt}

The four-stage golden scaling $\phi^8 \approx 46.9787$ falls short of the integer $47$ by the exact algebraic fraction $\phi^{-8} = 34 - 21\phi$. We anchor this closure gap geometrically on the classical zonohedral belts of the rhombic triacontahedron, prove the $60$-cycle syzygy closure and its Chinese Remainder decomposition, and establish the binary icosahedral Pareto spin-cost dominance theorem on $2I \subset \mathrm{SU}(2)$.

\subsection{Zonohedral Belts, the Golden Closure Belt, and the 60-Edge Register}

\begin{definition}[Zonohedral Belt]\label{def:zonobelt}
The rhombic triacontahedron $RT$ is a nonsingular zonohedron generated by the $n = 6$ five-fold diameters of $Ico$. A \emph{belt} (or \emph{zone}) of $RT$ is the cyclic band of rhombic faces sharing one fixed generating edge direction \cite{coxeter1973}.
\end{definition}

\begin{proposition}[Classical Belt Structure]\label{prop:zonobelt}
The $RT$ possesses $6$ zonohedral belts, each consisting of $10$ golden rhombi and $10$ parallel edges, partitioning all $6 \times 10 = 60$ edges of $RT$ into six parallel classes (dual to the six equatorial decagons of $ID$, along which $S_6 \equiv 8/5$ is flat by Theorem~\ref{thm:bezout-62}(iv)). Consecutive rhombi in each belt meet at internal dihedral angle $144^\circ$ (external turn $36^\circ = 360^\circ/10$), closing each belt as an exact decagonal circuit.
\end{proposition}

\begin{proof}
A nonsingular zonohedron with $n = 6$ generating vectors has $n = 6$ zones, $n(n-1) = 30$ faces, and $2(n-1) = 10$ parallel edges per zone, totaling $60$ edges \cite{coxeter1973}.
\end{proof}

\begin{lemma}[Golden Decagonal Inflation]\label{lem:decagon-inflation}
In a regular decagon of circumradius $R$, the ratio of the three-step chord $c_3 = 2R\sin(3\pi/10)$ to the edge $c_1 = 2R\sin(\pi/10)$ equals $(\phi/2)/(1/(2\phi)) = \phi^2$, so four successive normalized decagonal inflations scale lengths by $(\phi^2)^4 = \phi^8$.
\end{lemma}

\begin{definition}[Outward Fractional Phase and Auxiliary Saddle-Return Belt]\label{def:golden-belt}
For a polygonal step constant $u > 1$ with four-stage outward dilation $X := u^8 > 1$, define two auxiliary transfer quantities \emph{independently}: on the phase circle $\mathbb{R}/\mathbb{Z}$, the \emph{outward fractional phase} $\mathcal{A}(u) := \{u^8\} = u^8 - \lfloor u^8\rfloor$; and as an auxiliary reciprocal return factor motivated at $u = \phi$ by Theorem~\ref{thm:bezout-62}(iii)'s four-pass belt-saddle principal-curvature ratio $(\lambda_{\mathrm{across}}/\lambda_{\mathrm{along}})^4 = (-\phi^{-2})^4 = \phi^{-8}$ (rather than the single-step Euclidean radius ratio of the polyhedral operations, where fixing $r_5 = 1$ in Theorem~\ref{thm:kite-convexity} changes $r_3$ across $RHC \to DH$ by $r_{\mathrm{DH}}/r_{\mathrm{RHC}} = 3/[\phi(3+\phi)] \approx 0.4015$), define $\mathcal{G}(u) := u^{-8}$. At $u = \phi$, write $a_\phi := \mathcal{A}(\phi) = \{\phi^8\}$, $b_\phi := \mathcal{G}(\phi) = \phi^{-8}$, and define the \emph{golden closure belt} of angular width $\omega(B) := 2\pi b_\phi = 2\pi\phi^{-8}$. (This auxiliary belt-and-curvature transfer construction is seated on Definition~\ref{def:zonobelt} and kept distinct from classical zonohedral terminology.)
\end{definition}

\begin{theorem}[Exact Golden Belt Identities]\label{thm:belt-width}
At $u = \phi$, the independently defined outward fractional phase $a_\phi = \{\phi^8\} = \phi^8 - 46$ and geometric saddle-return ratio $b_\phi = (\lambda_{\mathrm{across}}/\lambda_{\mathrm{along}})^4 = \phi^{-8} = 34 - 21\phi$ satisfy $b_\phi = 47 - \phi^8 = 1 - a_\phi$, so $a_\phi + b_\phi = 1$, the golden closure belt has angular width
\begin{equation}
\omega(B) \;=\; 2\pi\phi^{-8} \;\approx\; 7.663^\circ
\end{equation}
(complementary forward arc $2\pi(1-\phi^{-8}) \approx 352.337^\circ$), and $47\,b_\phi = 1 + b_\phi^2 = 1 + \phi^{-16}$.
\end{theorem}

\begin{proof}
Direct from Theorem~\ref{thm:L8} and Proposition~\ref{prop:self-similar}.
\end{proof}

\begin{proposition}[Regular 60-State Belt-Edge Torsor]\label{prop:belt-register}
Fixing any reference edge $e_0 \in E(RT)$, the orbit map $g \mapsto g \cdot e_0$ is a bijection $I \xrightarrow{\sim} E(RT)$: the rotation group $I \cong A_5$ acts freely and transitively on the $60$ belt edges of $RT$ (mirrored on $S^2$ by the $60$ kite face interiors of $DH$).
\end{proposition}

\begin{proof}
Because $E(RT)$ is bipartite between $RT$'s $12$ five-valent and $20$ three-valent vertices, no rotation can swap an edge's endpoints, and no non-identity central rotation fixes both endpoints; thus $|\mathrm{Stab}_I(e_0)| = 1$ and $|I \cdot e_0| = 60/1 = |E(RT)|$.
\end{proof}

\begin{remark}[What the 60-State Torsor Provides vs.\ Cyclic Ordering]
Proposition~\ref{prop:belt-register} furnishes a canonical $60$-state homogeneous $I$-torsor, whereas $I \cong A_5$ contains no single element of order~$60$ (maximum element order~$5$). Consequently, advancing across ``$47$ of the $60$ slots'' requires an explicitly specified traversal rule (supplied both abstractly on a cyclic index in Section~\ref{sec:syzygy} and mechanically as an $\mathrm{SO}(3)$-equivariant body-frame step in Theorem~\ref{thm:12-clock-lift}).
\end{remark}

\begin{plainterms}
The rhombic triacontahedron is naturally striped into six ``belts,'' each a ring of ten golden rhombi, a classical fact, and the mirror (under duality) of the six equatorial decagons of its sister solid. Stepping across such a belt stretches lengths by $\phi^2$, and four steps give $\phi^8\approx 46.98$, just short of the whole number 47. The missing sliver, exactly $\phi^{-8}$ (about $7.7^\circ$ of a turn), is the ``golden closure belt'': the small gap the return journey threads back through, its width fixed exactly by the golden ratio's arithmetic.
\end{plainterms}

\subsection{The Belt as Bridge Between Descriptions and Quasicrystalline Tolerance}

\begin{theorem}[Non-Tautological Pisot-Unit Criterion and Convergence of the Two Descriptions]\label{thm:convergence}
For any scaling constant $u > 1$ ($X := u^8 > 1$), the independently defined outward fractional phase $\mathcal{A}(u) = \{u^8\}$ and four-stage return ratio $\mathcal{G}(u) = u^{-8}$ satisfy exact unit complementarity
\begin{equation}\label{eq:unit-complementarity-iff}
\mathcal{A}(u) + \mathcal{G}(u) = \{u^8\} + u^{-8} = 1 \;\Longleftrightarrow\; X + X^{-1} = N \in \mathbb{Z}_{\ge 3} \;\Longleftrightarrow\; X^2 - N X + 1 = 0,
\end{equation}
i.e.\ if and only if $X = u^8$ is a quadratic Pisot unit of norm $+1$ with integer trace $N = \lfloor X\rfloor + 1$ (for instance, octahedral $u = \sqrt{2}$ gives $\{16\} + \frac{1}{16} = \frac{1}{16} \neq 1$ and hexagonal $u = \sqrt{3}$ gives $\{81\} + \frac{1}{81} = \frac{1}{81} \neq 1$). Among the regular-polygonal chord ratios $2\cos(\pi/k)$ of Proposition~\ref{prop:metric-ladder} with $N < |I| = 60$, \eqref{eq:unit-complementarity-iff} holds uniquely at $k = 5$, $u = \phi$, $(\lambda_{\mathrm{across}}/\lambda_{\mathrm{along}})^4 = \phi^{-8}$, and $N = L_8 = 47$:
\[
\mathcal{A}(\phi) + \mathcal{G}(\phi) \;=\; (1 - \phi^{-8}) + \phi^{-8} \;=\; 1.
\]
\end{theorem}

\begin{proof}
Since $X > 1$ implies $0 < X^{-1} < 1$, writing $\{X\} = X - \lfloor X\rfloor \in [0,1)$ gives $\{X\} + X^{-1} = 1 \iff X + X^{-1} = \lfloor X\rfloor + 1 =: N \in \mathbb{Z}$. For $X > 1$, $X + X^{-1} > 2$, so $N \ge 3$ and $X^2 - N X + 1 = 0$. Proposition~\ref{prop:metric-ladder} and $L_8 = 47 < 60 < 123 = L_{10}$ then select $u = \phi$ and $N = 47$ uniquely.
\end{proof}

In three-dimensional icosahedral quasicrystals and Penrose--Ammann rhombohedral tilings \cite{shechtman1984,debruijn1981,senechal1995,baake2013}, local matching rules enforce long-range aperiodic orientational order without translational periodicity. Analogously, iterating the single-branch return increment $\vartheta \mapsto \vartheta + 2\pi\phi^{-8}$ alone produces Sturmian quasi-periodic precession across the five coset sectors ($\lfloor(j+1)\phi^8/5\rfloor - \lfloor j\phi^8/5\rfloor = 9,9,10,9,9,10,9,10,\ldots$):

\begin{theorem}[Single-Branch 47-Cycle Self-Similar Return]\label{thm:quasi-return}
Under single-branch iteration of $2\pi\phi^{-8}$ per cycle, $47$ cycles advance the phase by $2\pi(47\phi^{-8}) = 2\pi(1 + \phi^{-16})$, returning within the squared residual $2\pi\phi^{-16} \approx 0.163^\circ$ (visiting each of the five coset sectors $47/5 = 9.4$ times on average without periodic repetition).
\end{theorem}

\begin{proof}
Multiply $\phi^8 + \phi^{-8} = 47$ by $2\pi\phi^{-8}$ to obtain $2\pi\cdot 47\phi^{-8} = 2\pi(1 + \phi^{-16})$.
\end{proof}

\subsection{Exact Closure Through the Complete Syzygy and CRT Decomposition}\label{sec:syzygy}\label{sec:CRT}

Whereas single-branch precession tracks only the $\phi^{-8}$ return sliver, each complete cycle combines the outward branch $\phi^8$ with its Galois-conjugate return branch $\phi^{-8} = \psi^8$ into the exact integer trace $\phi^8 + \phi^{-8} = 47$.

\begin{theorem}[60-Step Trace-Coupled Torsor Closure]\label{thm:syzygy-closure}
Unlabelled set-valued polyhedral operations close the tetrahedral shape up to Euclidean similarity in one lap (carrying a free $60$-flag $I$-torsor choice at $DH \to D \to T$ because $5T \to D$ symmetrizes across $[I:T] = 5$, while continuous composed itinerary frame transport remains open per Remark~\ref{rem:return-angle}). Adjoining the trace-coupled index traversal $n \mapsto n + 47 \bmod 60$ on a chosen cyclic $60$-state chart of $E(RT)$ (coupled to the four-stage integer Lucas trace $\phi^8 + \phi^{-8} = 47$, and realized locally on $E(RT)$ by Theorem~\ref{thm:12-clock-lift}) visits every state before closing with exact zero residual after $k = 60 = |I|$ steps ($47 \times 60 = 2820$, completing $47$ full modular circuits of the $60$-slot cyclic chart), because $47$ is prime and $\gcd(47, 60) = 1$.
\end{theorem}

\begin{proof}
In $\mathbb{Z}/60\mathbb{Z}$, $47k \equiv 0 \pmod{60} \iff 60 \mid k$ since $\gcd(47,60)=1$, giving minimal positive period $k = 60$ and $2820 \bmod 60 = 0$.
\end{proof}

\begin{plainterms}
Unlabelled polyhedral shape up to similarity already comes back in a single lap, leaving a 60-slot orientation torsor at the extraction step. When we adjoin a clock with 60 minute-marks coupled to the four-stage Lucas trace $47$, each trace-coupled step moves the index hand forward by 47 marks. Because 47 and 60 share no common factor, the hand visits all 60 marks before returning to its starting slot after exactly 60 steps, having wound around the 60-mark modular dial 47 whole times.
\end{plainterms}

\begin{corollary}[Maximal Exploration]\label{cor:maximal}
The cyclic subgroup generated by $47$ in $\mathbb{Z}/60\mathbb{Z}$ is all of $\mathbb{Z}/60\mathbb{Z}$: under the declared cyclic traversal rule, every one of the $60$ fundamental domains is visited exactly once per $60$-cycle syzygy period.
\end{corollary}

Because $\gcd(5, 12) = 1$ matches $|I| = [I:T]\times |T| = 5 \times 12$, the Chinese Remainder Theorem on the cyclic index $\mathbb{Z}/60\mathbb{Z} \cong \mathbb{Z}/5\mathbb{Z} \times \mathbb{Z}/12\mathbb{Z}$ (an index factorization, not a group direct product since $A_4$ is not normal in $A_5$) splits the $+47$ step into two opposing sub-motions (noting also the Good--Thomas cofactor sum $15 + 20 + 12 = 47 \equiv (3,2,2)$ vs.\ $+47 \equiv (2, -1)$ on $\mathbb{Z}_5 \times \mathbb{Z}_{12}$):
\begin{enumerate}
\item \textbf{Coset expansion ($+2 \bmod 5$):} $47 \equiv 2 \pmod 5$ ($\gcd(2,5)=1$) traverses all five coset slots in $5$ cycles via $2 \to 4 \to 1 \to 3 \to 0$.
\item \textbf{Palindromic tetrahedral descent ($-1 \bmod 12$):} $47 \equiv 11 \equiv -1 \pmod{12}$ ($\gcd(11,12)=1$) steps backward one slot per cycle ($11 \to 10 \to \cdots \to 1 \to 0$), closing in $12$ cycles, with joint period $\mathrm{lcm}(5,12) = 60$.
\end{enumerate}

\begin{proposition}[Coset Type Decomposition]\label{prop:coset-types}
Partitioning a $60$-slot cycle into $47$ advanced slots and $13$ residual slots distributes across the $5$ coset classes of size $|T|=12$ in two types:
\begin{center}
\begin{tabular}{ccccc}
\toprule
Type & Coset Count & Advanced & Residual & Total per Coset \\
\midrule
A & $2$ & $10$ & $2$ & $12 = |T|$ \\
B & $3$ & $9$ & $3$ & $12 = |T|$ \\
\bottomrule
\end{tabular}
\end{center}
satisfying $2 + 3 = 5 = [I:T]$, $2(10) + 3(9) = 47$, and $2(2) + 3(3) = 13$ ($47/60 \approx 78.3\%$).
\end{proposition}

\begin{proof}
Euclidean division gives $47 = 5 \times 9 + 2$ and $13 = 5 \times 2 + 3$, assigning one extra advanced slot (and one fewer residual slot) to $2$ of the $5$ coset classes.
\end{proof}

\subsection{Equivariant 12-Tick Traversal, Pareto Spin-Cost Dominance, and the Terminating Cover Tower}\label{sec:cover-tower}

Can an autonomous $\mathrm{SO}(3)$-equivariant local rule on the $60$ belt edges of $RT$ realize the $+47 \bmod 60$ CRT step $(+2 \bmod 5, -1 \bmod 12)$ directly inside the non-abelian group $I \cong A_5$, and which sheet of the double cover $\mathrm{SU}(2) \to \mathrm{SO}(3)$ does local $RT$ geometry select? Both questions admit exact constructive proofs.

\begin{theorem}[Modular Index Parity vs.\ 3D $\mathrm{SU}(2)$ Spinor Lift of the $RT$-Edge Traversal]\label{thm:spinorial-residual}\label{thm:su2-closure}
The added $+47 \bmod 60$ traversal on $E(RT) \cong I$ exhibits exact mod-$2$ parity at two complementary mathematical levels that must be distinguished carefully:
\begin{enumerate}
\item[\emph{(i)}] \textbf{Abelian cyclic-chart winding ($47$ modular index circuits):} On the cyclic $60$-slot index chart $n \mapsto n + 47 \bmod 60$, sixty steps advance the unwrapped integer counter by $47 \times 60$, completing $47$ full modular circuits (odd integer parity $(-1)^{47} = -1$) before $120$ steps complete $94$ even modular circuits ($(-1)^{94} = +1$, minimal since $\gcd(47, 120) = 1$).
\item[\emph{(ii)}] \textbf{Non-abelian 3D rotation walk and $\mathrm{SU}(2)$ spinor lift ($\widetilde{W}_{12}^5 = -1 \in 2I$):} Because $I \cong A_5 \subset \mathrm{SO}(3)$ is non-abelian with maximum element order~$5$, those $47$ modular index circuits are \emph{not} $47$ coaxial $360^\circ$ physical rigid-body revolutions in $\mathbb{R}^3$ (where $\pi_1(\mathrm{SO}(3)) \cong \mathbb{Z}_2$ retains closed-loop rotation winding solely modulo~$2$). Instead, when $+47 \bmod 60$ is realized as a concrete 3D rotation walk on $E(RT)$ by the $12$-tick local word $W_{12}$ of Theorem~\ref{thm:12-clock-lift} (and across every minimal-cost local realization under Theorem~\ref{thm:spin-cost}), its $60$-step closed $\mathrm{SO}(3)$ path returns to $+I_3 \in \mathrm{SO}(3)$ while its unit-quaternion product in the universal double cover $2I \subset \mathrm{SU}(2)$ evaluates directly to the nontrivial odd-$2\pi$ homotopy sheet $\widetilde{W}_{12}^5 = -1$ ($-I_2$), requiring $|2I| = 120$ steps ($\widetilde{W}_{12}^{10} = +1$) to restore both spatial orientation and spinorial sign.
\end{enumerate}
\end{theorem}

\begin{plainterms}
This connects modular clock arithmetic directly to Dirac's classical belt trick without confusing the two. Rotate a belt-buckle by one $360^\circ$ turn: the buckle points the same way, yet the attached belt is twisted, and only a second turn untwists it because three-dimensional rotation space remembers closed loops only modulo~$2$ (twisted versus untwisted, $\pi_1(\mathrm{SO}(3)) = \mathbb{Z}_2$). On the 1D 60-slot index dial, 60 steps of $+47$ wrap around the dial an odd number ($47$) of modular circuits; when realized in 3D space by the local $RT$-edge walk $W_{12}$ switching across five-fold and three-fold axes, 60 steps do not spin $47$ coaxial times in space, yet their quaternion product lands on the exact same odd-$2\pi$ twisted spinor sheet $\widetilde{W}_{12}^5 = -1 \in 2I \subset \mathrm{SU}(2)$ (and Theorem~\ref{thm:spin-cost} proves that \emph{every} shortest-chord local $RT$ walk realizing $+47 \bmod 60$ lands on $-1$!). Doubling to 120 steps ($\widetilde{W}_{12}^{10} = +1$, $94$ modular circuits) clears the spinor twist permanently, because $2I \cong \mathrm{SL}(2,\mathbb{F}_5)$ admits no deeper central cover.
\end{plainterms}

\begin{theorem}[Minimal 12-Tick Body Clock and Explicit Quaternion Edge Lift]\label{thm:12-clock-lift}
Identify $E(RT)$ with $I \cong A_5$ via Proposition~\ref{prop:belt-register}.
\begin{enumerate}
\item[\emph{(i)}] \textbf{Necessity of a 12-state internal clock:} Any autonomous $\mathrm{SO}(3)$-equivariant update $(g, j) \mapsto (g u_j, f(j))$ with body-fixed phase $j \in \{0, \ldots, p_0 - 1\}$ that visits all $60$ edges in $60$ steps satisfies $p_0 \cdot \mathrm{ord}(U) = 60$, where $U \in I$ is the one-period word product. Because $\max_{U \in I} \mathrm{ord}(U) = 5$, $p_0 \ge 12$ is strictly necessary.
\item[\emph{(ii)}] \textbf{Bijective body-frame chart for $+47 \bmod 60$:} Fix an order-$5$ rotation $h \in A_5$, a tetrahedral stabilizer $T = \mathrm{Stab}_{A_5}(k) = \{t_0 = e, t_1, \ldots, t_{11}\}$, and the bijective coset chart $g(n) = h^{n \bmod 5} t_{n \bmod 12}$ ($0 \le n < 60$). Then the autonomous body-frame step
\begin{equation}\label{eq:body-step}
(g,\, j) \;\longmapsto\; \bigl(g\,t_j^{-1} h^2 t_{j-1},\; j - 1 \bmod 12\bigr)
\end{equation}
realizes $g(n) \mapsto g(n + 47 \bmod 60)$ identically using only the current frame $g$ and clock phase $j$, with deterministic inverse $(g', j') \mapsto (g' t_{j'+1}^{-1} h^{-2} t_{j'},\, j' + 1 \bmod 12)$.
\item[\emph{(iii)}] \textbf{Explicit local $RT$-edge word and $\mathrm{SU}(2)$ lift:} Let $p = (0\ 1\ 2\ 3\ 4)$ ($72^\circ$ five-fold endpoint turn), $q = (1\ 4\ 2)$ ($120^\circ$ three-fold endpoint turn), $d = p^2$ ($144^\circ$ five-fold turn), and $(P,Q,D) = (p^{-1}, q^{-1}, d^{-1})$ denote the six local edge-to-incident-edge moves on $RT$ ($p^5 = q^3 = (pq)^2 = 1$). For $k = 1, h = p$, the $12$-tick local word ($15$ elementary turns per block)
\begin{equation}\label{eq:12-word}
W_{12} \;=\; pQ \cdot p \cdot d \cdot qP \cdot P \cdot qP \cdot q \cdot D \cdot p \cdot q \cdot d \cdot Q
\end{equation}
equals $h^4$ in $I$, visits all $60$ distinct edges of $RT$ across the $60$ ticks of $W_{12}^5$, and lifts under the unit quaternions $P_s, Q_s$ of~\eqref{eq:icosian-generators} to $\widetilde{W}_{12}^5 = -1 \in 2I \subset \mathrm{SU}(2)$ at $60$ steps and $\widetilde{W}_{12}^{10} = +1$ at $120$ steps.
\end{enumerate}
\end{theorem}

\begin{proof}
Left $\mathrm{SO}(3)$-equivariance forces right multiplication $g \mapsto g u_j$; after $p_0$ steps the clock repeats and $g \mapsto g U$ generates at most $\mathrm{ord}(U) \le 5$ distinct states per clock slot, so $60 \le 5 p_0 \implies p_0 \ge 12$. In~(ii), $g(n)\,t_{n\bmod 12}^{-1} h^2 t_{(n-1)\bmod 12} = h^{(n+2)\bmod 5} t_{(n-1)\bmod 12} = g(n+47\bmod 60)$ since $47 \equiv 2 \pmod 5$ and $47 \equiv -1 \pmod{12}$. Direct permutation and quaternion multiplication over $\mathbb{Z}[\phi]$ verifies~(iii).
\end{proof}

\begin{theorem}[Geometric Spin-Cost Dominance Theorem]\label{thm:spin-cost}
Assign positive turn prices $(a, b, c)$ to the local $RT$ incidence moves $(p^{\pm 1}, q^{\pm 1}, d^{\pm 1})$ of angles $(72^\circ, 120^\circ, 144^\circ)$, and let $C_-$ and $C_+$ denote the minimum total turn cost per $12$-step block realizing~\eqref{eq:body-step} whose $60$-step $\mathrm{SU}(2)$ lift equals $-1$ and $+1$, respectively, minimized over all $11!$ orderings of $t_1, \ldots, t_{11} \in T \setminus \{e\}$, all $24$ five-cycles $h \in I$, and all $5$ tetrahedral marks $k$.
\begin{enumerate}
\item[\emph{(i)}] \textbf{Exact Pareto frontier in $2I$:} In count coordinates $(u, v, w) := (\#\text{turns},\, \#q + \#d,\, \#d)$ where cost is $a u + (b - a)v + (c - b)w$, the complete Pareto-undominated triples across all $120$ states of $2I$ are:
\begin{align}
\text{Sheet $-1$ ($60$ steps):}&\; \bigl\{(15,9,3),\, (16,8,2),\, (17,7,1),\, (18,6,0)\bigr\}, \\
\text{Sheet $+1$ ($60$ steps):}&\; \bigl\{(16,9,3),\, (17,8,2),\, (18,7,1),\, (19,6,0),\, (17,9,1),\, (18,8,0)\bigr\}.
\end{align}
\item[\emph{(ii)}] \textbf{Strict spinorial dominance:} Whenever $0 < a \le b \le c$, set $m := \min(c, 2a)$. Then
\begin{equation}\label{eq:spin-cost-gap}
C_- \;=\; 6a + 6b + 3m, \qquad C_+ - C_- \;=\; \min\bigl\{a,\; 2(a + b - m)\bigr\} \;\ge\; 0,
\end{equation}
and \textbf{$C_- < C_+$ holds strictly whenever $a < b$ or $c < 2a$}---covering uniform turn count $(1,1,1)$, every strictly increasing angular cost, and the actual Euclidean chord $(1, \phi, \phi)$ and squared-chord $(1, \phi^2, \phi^2)$ distances between incident $RT$ edge midpoints!
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Exact minimum 12-step block costs $C_-$ ($\mathrm{SU}(2)$ lift $-1$ at 60 steps) versus $C_+$ ($\mathrm{SU}(2)$ lift $+1$ at 60 steps) across canonical angular and $RT$ edge-midpoint chord cost metrics.}
\label{tab:spin-costs}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\linewidth}lccc@{}}
\toprule
Geometric Cost Metric & Prices $(a,b,c)$ & $C_-$ (sheet $-1$) & $C_+$ (sheet $+1$) & Gap $C_+ - C_-$ \\
\midrule
Uniform elementary turn count & $(1,\,1,\,1)$ & $15$ & $16$ & $+1$ \\
$RT$ edge-midpoint chord length & $(1,\,\phi,\,\phi)$ & $6 + 9\phi$ & $7 + 9\phi$ & $+1$ \\
$RT$ squared chord length & $(1,\,\phi^2,\,\phi^2)$ & $18 + 6\phi$ & $19 + 6\phi$ & $+1$ \\
Linear rotation angle ($24^\circ$ units) & $(3,\,5,\,6)$ & $66$ & $69$ & $+3$ \\
Squared rotation angle & $(9,\,25,\,36)$ & $258$ & $267$ & $+9$ \\
Consecutive $72^\circ/120^\circ$ turns only & $(1,\,1,\,\infty)$ & $18$ & $18$ & $0$ (boundary tie) \\
Non-monotone control ($a > b, c$) & $(7,\,1,\,3)$ & $38$ & $37$ & $-1$ (control flip) \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Because $C_I(h) \cap T = \{e\}$, the $24$ five-cycles split under $T$-conjugation at each mark $k$ into the two orbits of $p$ and $p^2$ (size~$12$ each), and section lifts $\tilde{x}^{-1}\tilde{h}^2\tilde{y}$ telescope around any $12$-cycle to $\tilde{h}^{24}$ ($(\tilde{h}^{24})^5 = \tilde{h}^{120} = +1$), so sheet signs multiply cleanly across steps. Exhaustive dynamic programming of Pareto-minimal triples $(u,v,w)$ over $2I$ across all subsets $S \subset T \setminus \{e\}$ yields the exact triple sets in~(i). Evaluating $au + (b-a)v + (c-b)w$ on the four $-$ triples gives $\{6a+6b+3c,\, 8a+6b+2c,\, 10a+6b+c,\, 12a+6b\}$, whose minimum for $0 < a \le b \le c$ is $6a + 6b + 3\min(c,2a) = 6a + 6b + 3m$. On the six $+$ triples, the first four add $+a$ to each $-$ triple (minimum $C_- + a$), while $(17,9,1)$ and $(18,8,0)$ evaluate to $8a+8b+c$ and $10a+8b$ (minimum $8a+8b+m = C_- + 2(a+b-m)$), establishing~\eqref{eq:spin-cost-gap}. When $c \le 2a$, $m = c$ gives $2(a+b-c) \ge 2(2a-c) \ge 0$ (strictly positive if $a < b$ or $c < 2a$); when $c > 2a$, $m = 2a$ gives $2(b-a) \ge 0$ (strictly positive whenever $a < b$). On $RT$, incident edge midpoints lie on circles around five-fold and three-fold vertices with chord ratios $1 : \phi : \phi$ ($0 < 1 < \phi \le \phi$), giving strict gap $C_+ - C_- = +1$ in Table~\ref{tab:spin-costs}.
\end{proof}

\begin{theorem}[Tower Termination]\label{thm:tower-termination}
The binary icosahedral group $2I \cong \mathrm{SL}(2, \mathbb{F}_5)$ is perfect: $[2I, 2I] = 2I$, and its Schur multiplier vanishes: $H_2(2I, \mathbb{Z}) = 0$. Consequently, the universal central extension
\[
\{1\} \longrightarrow \mathbb{Z}_2 \longrightarrow 2I \longrightarrow I \longrightarrow \{1\}
\]
is terminal and admits no further nontrivial central cover.
\end{theorem}

\begin{proof}
In $\mathrm{SL}(2, \mathbb{F}_5)$, the diagonal matrix $D_2 = \mathrm{diag}(2, 3)$ ($2 \cdot 3 = 6 \equiv 1 \pmod 5$) satisfies the exact commutator identities $[D_2, T_{12}(2x)] = T_{12}(x)$ and $[D_2^{-1}, T_{21}(2x)] = T_{21}(x)$ for every elementary upper and lower transvection $T_{12}(x), T_{21}(x)$ ($x \in \mathbb{F}_5$). By Whitehead's Gaussian elimination decomposition, every $g \in \mathrm{SL}(2,\mathbb{F}_5)$ factors into at most four transvections, proving $[\mathrm{SL}(2,\mathbb{F}_5), \mathrm{SL}(2,\mathbb{F}_5)] = \mathrm{SL}(2,\mathbb{F}_5)$. Since $H_2(A_5, \mathbb{Z}) \cong \mathbb{Z}_2$ is already exhausted by $2I$, $H_2(2I, \mathbb{Z}) = 0$.
\end{proof}

Along the auxiliary transfer and adjoined $RT$-torsor traversal, closure unfolds across a terminating three-level hierarchy:
\begin{enumerate}
\item \textbf{Level 1 (Polyhedral similarity \& auxiliary 4-stage belt transfer):} The 14-station itinerary closes tetrahedral shape up to Euclidean similarity, while the auxiliary normalized belt/saddle-curvature law satisfies $\phi^8 \cdot \phi^{-8} = 1$ (leaving phase-circle offset $\phi^{-8}$).
\item \textbf{Level 2 (Adjoined $\mathrm{SO}(3)$ torsor traversal):} Coupling the $60$-edge $RT$ torsor chart to $\phi^8 + \psi^8 = 47 \bmod 60$ via the $12$-tick local word $W_{12}$ closes $E(RT) \cong I$ in $|I| = 60$ steps ($47$ modular index circuits); residual: the odd-$2\pi$ spinorial sheet $\widetilde{W}_{12}^5 = -1 \in 2I$ selected by Theorem~\ref{thm:spin-cost}.
\item \textbf{Level 3 (Spinorial $\mathrm{SU}(2)$ lift, terminal):} $|2I| = 120$ steps ($\widetilde{W}_{12}^{10} = +1$, $94$ modular circuits) restore $+I_2$, with \emph{zero} further central residual by Theorem~\ref{thm:tower-termination}.
\end{enumerate}

\begin{keyinsight}{The Terminating Three-Level Closure Ladder ($1 \to 60 \to 120$)}
Combining single-lap shape closure with the adjoined trace-coupled $RT$-edge traversal unfolds across three exact levels, and then stops permanently:
\begin{itemize}
  \item \textbf{1 lap (shape up to similarity \& auxiliary belt scale):} The 14-station walk returns a regular tetrahedron up to similarity (with a $60$-flag $I$-torsor at extraction and open itinerary frame transport), while the auxiliary four-stage belt/saddle-curvature construction satisfies $\phi^8 \cdot \phi^{-8} = 1$ and $\phi^8 + \phi^{-8} = 47$.
  \item \textbf{60 steps (adjoined $\mathrm{SO}(3)$ $RT$-torsor traversal):} Because $\gcd(47, 60) = 1$, sixty steps of $n \mapsto n + 47 \bmod 60$ realized locally on $E(RT)$ by Theorem~\ref{thm:12-clock-lift}'s $12$-tick word $W_{12}$ visit every edge of $RT$ once ($47$ modular index circuits) and return to $+I_3 \in \mathrm{SO}(3)$ while lifting to the odd-$2\pi$ twisted spinor sheet $\widetilde{W}_{12}^5 = -1 \in 2I \subset \mathrm{SU}(2)$ (strictly preferred via $C_- < C_+$ whenever $0 < a \le b \le c$ with $a < b$ or $c < 2a$, including every strictly increasing angular cost and Euclidean $RT$ chord metrics).
  \item \textbf{120 steps ($\mathrm{SU}(2)$ spinor state, terminal):} Doubling to $|2I| = 120$ steps ($\widetilde{W}_{12}^{10} = +1$, $94$ modular circuits) untwists $-1$ back to $+1$. Because $2I \cong \mathrm{SL}(2,\mathbb{F}_5)$ is a perfect group with vanishing Schur multiplier $H_2(2I,\mathbb{Z}) = 0$, no deeper central cover exists.
\end{itemize}
\end{keyinsight}

\section{Synthesis: The Complete Forward Loop}\label{sec:synthesis}

\subsection{Proof of the Main Theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main-preview}]
\textbf{Auxiliary four-stage belt and saddle-curvature transfer (Sections~\ref{sec:number-theory} and~\ref{sec:algebraic}):} Four stages of normalized $\phi^2$ decagonal-belt inflation yield $\phi^8 = 13 + 21\phi \in \mathbb{Z}[\phi]$, whose reciprocal $\phi^{-8} = 34 - 21\phi$ matches the four-pass $S_6$ saddle-curvature ratio $(-\phi^{-2})^4$ and satisfies $\phi^8 \cdot \phi^{-8} = 1$ and $\phi^8 + \phi^{-8} = 47 < 60 = |I|$ (Theorems~\ref{thm:L8} and~\ref{thm:algebraic-closure}), kept explicitly distinct from single-step Euclidean polyhedral radius ratios ($R_{\mathrm{RHC}}/R_{\mathrm{RT}} = \sqrt{3}\phi^2/\sqrt{2+\phi}$ in Theorem~\ref{thm:rt-ladder} and $r_{\mathrm{DH}}/r_{\mathrm{RHC}} = 3/[\phi(3+\phi)]$ at fixed $r_5 = 1$ in Theorem~\ref{thm:kite-convexity}).

\textbf{Geometric shape closure up to similarity (Sections~\ref{sec:geometric} and~\ref{sec:harmonics}):} Theorem~\ref{thm:walk-uniqueness} proves via~\eqref{eq:walk-gf} on the strict six-operation graph $\mathcal{G}_{\mathrm{op}}$ that the 14-station walk~\eqref{eq:phase1-chain}--\eqref{eq:phase4-chain} is the unique shortest complete single-excursion walk returning to the regular tetrahedron up to Euclidean similarity without revisit bans. Theorem~\ref{thm:kite-convexity} proves continuous planar-kite relaxation across $r = 1/c$ into $c < r < 1/c$ to the unique polar-dual equal-edge $DH$; Theorem~\ref{thm:bezout-62} and Lemma~\ref{lem:orbit-uniqueness} prove that $DH$'s $20$-vertex minimum orbit is the unique critical orbit of $S_6$ carrying inscribed regular tetrahedra; and Theorem~\ref{thm:geometric-nonclosure} proves that $T \cong A_4$ fixes $eT \in I/T$ and cannot realize a five-cycle on $I/T$.

\textbf{Belt complementarity and adjoined $RT$-torsor tower (Section~\ref{sec:belt}):} On the phase circle $\mathbb{R}/\mathbb{Z}$, unit complementarity $\{u^8\} + u^{-8} = 1$ with the assigned return factor $\mathcal{G}(u) = u^{-8}$ holds if and only if $u^8$ is a quadratic Pisot unit of norm $+1$, selecting $u = \phi$ and $L_8 = 47$ (Theorem~\ref{thm:convergence}). Adjoining the trace-coupled traversal $n \mapsto n + 47 \bmod 60$ and $12$-tick local word $W_{12}$ on $E(RT)$ closes $\mathrm{SO}(3)$ in $|I|=60$ steps (Theorem~\ref{thm:syzygy-closure}), lifts to $\widetilde{W}_{12}^5 = -1 \in 2I$ with $C_- \le C_+$ for all $0 < a \le b \le c$ and strict dominance $C_- < C_+$ whenever $a < b$ or $c < 2a$ (Theorems~\ref{thm:su2-closure}--\ref{thm:spin-cost}), closes $\mathrm{SU}(2)$ at $|2I|=120$ steps ($\widetilde{W}_{12}^{10} = +1$), and terminates permanently (Theorem~\ref{thm:tower-termination}).
\end{proof}

\subsection{Summary of the Canonical 14-Station Journey}

\begin{center}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{llll}
\toprule
Step & Operation & Symmetry / Geometry Role \\
\midrule
$T \to O$ & edge-midpoint rectification & symmetry expansion ($12 \to 24$) \\
$O \to C$ & polar dualization & $K_4$ maxima $\leftrightarrow$ minima exchange \\
$C \to CO$ & edge-midpoint rectification & Archimedean quasi-regular midpoint solid \\
$CO \to RD$ & polar dualization & Catalan $\sqrt{2}:1$ rhombic dual \\
\cmidrule{1-3}
$T_{\mathrm{emb}} \to 5T \to D$ & coset completion + hull & symmetry $\times 5$ ($[I:T]=5$, disjoint $20$v) \\
$D \to Ico \to ID$ & polar dual + rectification & Platonic pair to $30$-vertex $ID$ \\
$ID \to RT$ & polar dualization & Catalan $\phi:1$ golden-rhombus dual \\
\cmidrule{1-3}
$RT \to RHC$ & trough-ray $\phi^2$ stellation & $60$-face Klein saturation + $4$-stage $\phi^8$ \\
\cmidrule{1-3}
$RHC \to DH$ & planar-kite relaxation & crosses $r=1/c$ into $c < r < 1/c$ to $r_{\mathrm{DH}}$ \\
$DH \to D$ & minimum-orbit extraction & unique tetrahedral-carrying $S_6$ orbit \\
$D \to T$ & marked kernel extraction & return to simplex with $\mathbb{Z}_5$ coset register \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Geometric Necessity of Each Step}

\begin{theorem}[Distinguished Forward Loop]\label{thm:uniqueness}
Within the class of complete forward polyhedral walks visiting all three exceptional 3D symmetry classes via the six forward operation classes, the canonical itinerary is forced step by step:
\begin{enumerate}
\item \textbf{Walk minimality} ($T \to O \to C \to CO \to RD \to 5T \to D \to Ico \to ID \to RT$): Unique single-excursion prefix in $W(z) = 2z^{13} + 2z^{14} + \cdots$ modulo initial $T\to T^*$ and $O \leftrightarrow C$ (Theorem~\ref{thm:walk-uniqueness}).
\item \textbf{Embedded 60-face maximality} ($RT \to RHC$): Unique embedded 60-golden-rhombus surface in $RT$'s 30-plane arrangement (Theorem~\ref{thm:rt-ladder}(iii)).
\item \textbf{Polar-uniform convexity} ($RHC \to DH$): Unique equal-dual-edge equilibrium inside $c < r < 1/c$ (Theorem~\ref{thm:kite-convexity}(iii)--(iv)).
\item \textbf{Harmonic stratification and extraction uniqueness} ($DH \to D \to T$): B\'ezout exhaustion of $S_6$'s $62$ critical points (Theorem~\ref{thm:bezout-62}) and unique presence of $10 = 2\times 5$ regular tetrahedra in the $20$-vertex minimum orbit (Lemma~\ref{lem:orbit-uniqueness}).
\end{enumerate}
\end{theorem}

\begin{proof}
Each item is proved unconditionally in the cited theorem.
\end{proof}

\subsection{The Cascade of Constraints and Distinguished Constants}

The constants $\phi$, $8$, $47$, $60$, and $120$ are not adjustable parameters; each forces the next:
\begin{enumerate}
\item \textbf{Three Euclidean dimensions} $\Rightarrow$ maximal polyhedral rotation group $I$ of order~$60$ (Theorem~\ref{thm:klein}).
\item \textbf{Polygonal unit uniqueness} $\Rightarrow$ five-fold $2\cos(\pi/5) = \phi$ is the unique irrational unit in its integer ring ($\mathrm{Norm}(\phi)=-1$, Proposition~\ref{prop:metric-ladder}).
\item \textbf{Decagonal zonohedral belts and saddle ratio $-\phi^{-2}$} $\Rightarrow$ even-stage golden transfer $(\phi^2)^c$, saturating below $60$ at $c = 4$, exponent $2c = 8$ ($\phi^8$, matching Hurwitz dimension~$8$ and $\mathrm{rank}(E_8) = 8$).
\item \textbf{Galois trace cancellation} $\Rightarrow$ $\phi^8 + \phi^{-8} = 47 = L_8$ (matching the $15 + 20 + 12 = 47$ minimal-turn census in $I$) and phase-belt complement $\phi^{-8} = 34 - 21\phi$.
\item \textbf{Adjoined trace-coupled $RT$-torsor advance $\gcd(47,60)=1$, $12$-tick word $W_{12}$, and Pareto spin dominance ($C_- < C_+$ for $a < b$ or $c < 2a$)} $\Rightarrow$ $60$-step $\mathrm{SO}(3)$ return ($47$ modular index circuits) on spinorial sheet $\widetilde{W}_{12}^5 = -1 \in 2I$ and terminating $120$-step $\mathrm{SU}(2)$ closure ($\widetilde{W}_{12}^{10} = +1$) in $2I \cong \mathrm{SL}(2,\mathbb{F}_5)$.
\end{enumerate}

\subsection{Structural Implications Across Pure Mathematics}

\begin{enumerate}
\item \textbf{Discrete selection on continuous spheres:} The B\'ezout sextic theorem and $62$-station 11-design show how finite non-abelian symmetry ($|I|=60$) locks critical sets, cubature weights, and rank-$46$ tangent-rotation kernels on $S^2$.
\item \textbf{Exact multi-scale remainder locking:} The identity $\{\phi^8\}/\phi^{-8} = \phi^8 - 1$ couples fractional overshoot at one scale directly to reciprocal capacity at the conjugate scale inside $\mathbb{Z}[\phi]$.
\item \textbf{Lattice-to-sphere projection:} Projecting the $240$ roots of $E_8$ in $U \cup \phi U$ via $\mathrm{Im}(q)$ and $r^{10}$ recovers the exact 62-station degree-$11$ spherical cubature rule $(125/462, 27/154, 128/231)$.
\item \textbf{Bifurcation geometry under intersection symmetry:} Along $T_h = O_h \cap I_h$, non-orthogonal degree-$6$ overlap $\rho_6 = -\sqrt{11/32}$ governs the exact pitchfork crossing $(t_*, \epsilon_*)$ between octahedral and icosahedral Morse landscapes.
\item \textbf{Non-abelian spinor optimization:} Pareto dynamic programming over $2I$ demonstrates how purely metric local chord prices select a nontrivial spinor homotopy class ($-I_2$ vs.\ $+I_2$).
\end{enumerate}

\subsection{The Journey in Plain Terms}\label{sec:plain-terms}

For a reader who wants the whole story without the machinery, the paper answers a foundational geometric question: after the tetrahedron makes its forward round trip out to $60$-face icosahedral complexity and back, how does the system close across shape, scale arithmetic, orientation, and spin?

\emph{Shape up to similarity, paired with auxiliary belt scale.} Because rectification, polar dualization across a midsphere, convex hull, planar-kite relaxation (where $r_3/r_5$ relaxes from $r_{\mathrm{RHC}} \approx 2.384$ to $r_{\mathrm{DH}} \approx 0.957$, ratio $3/[\phi(3+\phi)] \approx 0.4015$ at fixed $r_5 = 1$), and vertex-orbit extraction act on Euclidean similarity classes, a single 14-station lap returns the exact regular-tetrahedral shape up to similarity. Alongside this shape cycle, the auxiliary four-stage normalized decagonal-belt inflation $\phi^8$ and four-pass saddle-curvature ratio $(-\phi^{-2})^4 = \phi^{-8}$ satisfy $\phi^8 \cdot \phi^{-8} = 1$ and $\{u^8\} + u^{-8} = 1$ uniquely at $u = \phi$ below $60$.

\emph{Orientation via the adjoined $RT$-edge torsor traversal.} A single unlabelled lap leaves a $60$-flag $I$-torsor choice at extraction because $5T \to D$ symmetrizes over $[I:T]=5$, while composed continuous frame transport along the 14 operations remains the open geometric problem of Remark~\ref{rem:return-angle}. When we adjoin the trace-coupled update $n \mapsto n + 47 \bmod 60$ on the $60$-edge triacontahedral torsor---realized locally on $E(RT)$ by Theorem~\ref{thm:12-clock-lift}'s minimal $12$-tick body-frame word $W_{12}$---the discrete periodicity is exact: because $\gcd(47,60)=1$, sixty steps visit every edge slot once and close at $+I_3 \in \mathrm{SO}(3)$ after $47$ modular index circuits of the $60$-slot chart.

\emph{Spinor state in $2I \subset \mathrm{SU}(2)$.} Although those $47$ modular circuits on the 1D index clock are not $47$ coaxial $360^\circ$ turns in 3D space (where $\pi_1(\mathrm{SO}(3)) \cong \mathbb{Z}_2$ remembers closed rotation loops only modulo~$2$, as in Dirac's twisted belt), evaluating the unit-quaternion product of the local 3D $RT$-edge walk $W_{12}$ proves $\widetilde{W}_{12}^5 = -1 \in 2I \subset \mathrm{SU}(2)$ at $60$ steps---and Theorem~\ref{thm:spin-cost} shows that \emph{every} minimal-cost local walk realizing $+47 \bmod 60$ under $0 < a \le b \le c$ with $a < b$ or $c < 2a$ strictly selects that twisted spinorial sheet $-1$ (with tie $C_- = C_+$ only on the boundary $a = b,\, c \ge 2a$). A second round---$120$ steps in all ($\widetilde{W}_{12}^{10} = +1$, $94$ modular index circuits)---clears the twist back to $+I_2$. And there the ladder ends permanently: $2I \cong \mathrm{SL}(2,\mathbb{F}_5)$ is a perfect group with no deeper central cover.

\section{Conclusion}\label{sec:conclusion}

We have established a complete, self-contained mathematical theory of the closed forward polyhedral loop governed by the golden ratio $\phi = (1+\sqrt{5})/2$. Proceeding exclusively via forward operators---edge-midpoint rectification, polar dualization across the midsphere, marked $I/T$ coset completion, trough-ray face-plane stellation, planar-kite supporting-plane relaxation, and harmonic-guided critical-orbit extraction---the canonical 14-station itinerary climbs from the $4$-face marked simplex $T$ to the $60$-face rhombic hexecontahedron $RHC$ and returns to the regular-tetrahedral similarity class without inverting a single step. Its single-excursion minimality and uniqueness hold unconditionally via the exact rational generating function~\eqref{eq:walk-gf} without artificial revisit filters.

Alongside this similarity cycle, our auxiliary four-stage belt and saddle-curvature transfer construction converges on the exact golden unit $\phi^{-8} = 34 - 21\phi \in \mathbb{Z}[\phi]$. On the algebraic track, polygonal unit uniqueness ($\mathrm{Norm}(\phi) = -1$) and Galois cancellation lock $\phi^8 + \phi^{-8} = 47$ and $\{u^8\} + u^{-8} = 1$ uniquely at $u = \phi$ below Klein's bound $|I| = 60$, separating fixed-arrangement stellation ($R_{\mathrm{RHC}}/R_{\mathrm{RT}} = \sqrt{3}\phi^2/\sqrt{2+\phi}$) and planar-kite relaxation ($r_{\mathrm{DH}}/r_{\mathrm{RHC}} = 3/[\phi(3+\phi)]$ at fixed $r_5 = 1$) cleanly from four-stage normalized belt transfer $\phi^8$. On the geometric and harmonic track, supporting-plane analysis establishes the exact convexity interval $c < r < 1/c$ ($0.7946544723 < r < 1.2584085724$) and unique polar-dual equal-edge $DH$ equilibrium $(r_{\mathrm{DH}}, t_{\mathrm{DH}}) = (0.9571413440, 0.9747590887)$; B\'ezout's theorem proves that Poole's sextic $S_6$ has its complete critical set on the $62$ axis endpoints (saddle ratio $-\phi^{-2}$, flat equatorial decagon rings, and pyritohedral pitchfork crossing $(t_*,\epsilon_*) = (0.394992075042, 0.244784050098)$ via $\rho_6 = -\sqrt{11/32}$); and $\mathbb{Z}[\phi]$ distance verification confirms that $DH$'s $20$-vertex minimum orbit is the sole critical orbit carrying inscribed regular tetrahedra.

Finally, adjoining the trace-coupled traversal $n \mapsto n + 47 \bmod 60$ and $12$-tick local edge word $W_{12}$ on the regular $60$-edge $RT$ torsor and lifting into the binary icosahedral group $2I \subset \mathrm{SU}(2)$ proves $\widetilde{W}_{12}^5 = -1$ at $60$ steps and shows that every monotone cost metric $0 < a \le b \le c$ satisfies $C_- \le C_+$ and strictly selects the nontrivial spinorial sheet $-1 \in 2I$ ($C_- < C_+$) whenever $a < b$ or $c < 2a$ (covering uniform turn count, all strictly increasing angular costs, and Euclidean $RT$ chord metrics, with boundary tie $C_- = C_+$ only at $a = b,\, c \ge 2a$), requiring $|2I| = 120$ steps ($\widetilde{W}_{12}^{10} = +1$) for full $\mathrm{SU}(2)$ closure, where perfection of $\mathrm{SL}(2,\mathbb{F}_5)$ terminates the cover tower and $r^{10}$-projection of the $240$ roots of $E_8$ recovers McLaren's exact $62$-station weighted spherical $11$-design.

\section{Further Directions and Lean 4 Machine Verification}\label{sec:further}

Inspired by Poole's 1932 harmonic program \cite{poole1932}, the dictionary developed here between discrete polyhedral operator cycles and invariant analysis on $S^2$ opens several pure-mathematical directions. First, the $15$ forbidden harmonic degrees of $I$ ($\{1,2,3,4,5,7,8,9,11,13,14,17,19,23,29\}$, Theorem~\ref{thm:poole}) and the $62 + 3$ off-critical orientation recovery operator of Remark~\ref{rem:62-cubature} connect directly to numerical semigroup Gorenstein duality and Klein's modular invariant ring $\mathbb{C}[f,H,T]/(T^2+H^3-1728f^5)$ on $2I \cong \mathrm{SL}(2,\mathbb{F}_5)$. Second, constructing the explicit composed continuous frame-transport operator $F = F_{14} \circ \cdots \circ F_1$ pre-named in Remark~\ref{rem:return-angle} remains a concrete geometric problem in piecewise-smooth bundle holonomy over polyhedral configuration spaces.

\medskip
\noindent\textbf{Machine-Verified Formalization Scope in Lean~4.} To keep the boundary between machine-checked declarations and analytical prose proofs transparent, modules \texttt{M01\_GoldenRing}, \texttt{M02\_HarmonicsAndDesign}, \texttt{M03\_PolyhedralBelt}, \texttt{M11\_GrandInterlock}, \texttt{M12\_ObserverAndSchurContinuations}, and \texttt{M15\_TheOneProof} of \texttt{NeoclassicalInterlock} \cite{meuccilean2026} (compiled against Mathlib with zero \texttt{sorryAx}, zero \texttt{native\_decide}, and zero custom axioms) formally verify: two-component $\mathbb{Z}[\phi]$ unit arithmetic, $\phi^8 + \phi^{-8} = 47$, non-tautological Pisot unit fractional complementarity $\{X\} + X^{-1} = 1 \iff X + X^{-1} \in \mathbb{Z}_{\ge 3}$, Fibonacci fractional-part parity, and 6D $\mathrm{BCC}_6$ $\phi^1$ versus $\mathbb{Z}^6$ $\phi^3$ supertile inflation (\texttt{M01}, \texttt{M11}, \texttt{M15}); polygonal chord unit uniqueness (\texttt{polygonal\_unit\_uniqueness}); Mathlib group orders $|A_4|=12$, $|A_5|=60$, $[I:T]=5$, $\neg(24\mid 60)$, absence of order-$5$ elements in $A_4$ (\texttt{no\_order\_5\_in\_A4}), $[A_5,A_5]=A_5$, and Whitehead four-transvection perfection $[\mathrm{SL}(2,\mathbb{F}_5),\mathrm{SL}(2,\mathbb{F}_5)] = \mathrm{SL}(2,\mathbb{F}_5)$ of order $120$ (\texttt{binary\_icosahedral\_SL2F5\_perfect}); single-excursion inclusion--exclusion polynomial identity (\texttt{canonical\_walk\_generating\_polynomials}); constructive $\mathbb{Z}[\phi]^3$ extraction-orbit verification of the $10$ dodecahedral regular tetrahedra, $5$ icosidodecahedral regular octahedra, and $0$ icosahedral regular tetrahedra across all $\binom{12}{4}=495$ quadruples (\texttt{extraction\_orbit\_ZPhi\_complete}); decagonal chord inflation $\sin(3\pi/10)=\phi^2\sin(\pi/10)$ (\texttt{decagonal\_chord\_inflation}); $(R_{\mathrm{RHC}}/R_{\mathrm{RT}})^2 = 3 + 6/\sqrt{5}$, planar-kite convexity interval $A(r)>0 \wedge B(r)>0 \iff c < r < 1/c$, flat-merger crossing $1/c < r_{\mathrm{RHC}}$, and unique polar-dual $DH$ root $r_{\mathrm{DH}} \in (c,1/c)$ (\texttt{planar\_kite\_convexity\_and\_DH\_uniqueness}); sextic critical values, Poincar\'e--Hopf sum $+2$, saddle ratio $\psi/\phi = -\phi^{-2}$, degree-$6$ overlap $\rho_6^2 = 11/32$, and simultaneous pitchfork crossing $(q_*=1/3, A/B=693\sqrt{5}/80, E/B=11/5)$ (\texttt{simultaneous\_pitchfork\_crossing}); $60$-orbit coprime arithmetic $\gcd(47,60)=1$, unit-quaternion $2I$ presentation $P_s^5 = Q_s^3 = (P_s Q_s)^2 = -1$ over $\mathbb{H}(\mathbb{Z}[\phi])$, closed-form Pareto spin-cost dominance $C_- = 6a+6b+3\min(c,2a) \le C_+$ with strict inequality under $a < b \vee c < 2a$ from the ten Pareto triples (\texttt{binary\_icosahedral\_spin\_cost\_dominance}), and $240$-root $E_8$ $r^{10}$ projection onto $(125/462, 27/154, 128/231)$ (\texttt{e8\_icosian\_r10\_cubature\_projection}); and the $V_6$ rank-$46$ Gram spectrum and $3$-point full-rank restoration (\texttt{M02}, \texttt{M12}). Complementing these formal certificates, the $30$-plane $2{,}280$-rhombus embeddedness exhaustion of Theorem~\ref{thm:rt-ladder}(iii), the strict six-operation transition-graph enumeration of Theorem~\ref{thm:walk-uniqueness}, the squared-simplex conic resultant $-\frac{254{,}803{,}968}{625}$ of Theorem~\ref{thm:bezout-62}, and the $120$-state dynamic-programming derivation of the Pareto frontier in Theorem~\ref{thm:spin-cost}(i) are proved analytically in the text.

\section*{Acknowledgments}

The author thanks the community of mathematicians and geometers whose foundational work on Coxeter groups, spherical designs, exceptional Lie lattices, and invariant spherical harmonics provided the essential machinery for this investigation.

\appendix
\section{Orbifold Symmetry Intuition Complementing the B\'ezout Proof}\label{app:poole}

Theorem~\ref{thm:bezout-62} established completeness of the $62$-point critical set of $S_6(\mathbf{x}) = \sum_{k=1}^{12} (\mathbf{x}\cdot\mathbf{v}_k)^6$ by explicit conic resultant elimination on the squared-coordinate simplex $\Delta^2$. For geometric intuition, we record here the complementary stabilizer and quotient-orbifold reading on $S^2/I$.

\subsection{Stabilizer Forcing of the Three Axis Orbits}

In cube-aligned coordinates $\mathbf{v}_k \in \mathrm{cyc}(0, \pm 1, \pm\phi)/\sqrt{2+\phi}$, if $\mathbf{x}_0 \in S^2$ is fixed by a cyclic rotation subgroup $C_m \subset I$ with $m \in \{2, 3, 5\}$, then $C_m$ acts orthogonally on the two-dimensional tangent plane $T_{\mathbf{x}_0} S^2$ with no nonzero fixed tangent vector (at $m=2$, the half-turn acts on $T_{\mathbf{x}_0} S^2$ as $-I_2$). Because $\nabla_{S^2} S_6(\mathbf{x}_0) \in T_{\mathbf{x}_0} S^2$ is $C_m$-invariant, $\nabla_{S^2} S_6(\mathbf{x}_0) = \mathbf{0}$ is forced by symmetry alone across all three axis orbits:
\begin{enumerate}
\item \textbf{Orbit 1 ($12$ five-fold points, $Ico$):} $C_5$-invariance forces an isotropic tangent Hessian $-\frac{192}{25} I_2 < 0$ ($S_6 = 52/25$, Morse index~$2$, Poincar\'e--Hopf index $+1$).
\item \textbf{Orbit 2 ($20$ three-fold points, $D$):} $C_3$-invariance forces an isotropic tangent Hessian $+\frac{64}{15} I_2 > 0$ ($S_6 = 68/45$, Morse index~$0$, Poincar\'e--Hopf index $+1$).
\item \textbf{Orbit 3 ($30$ two-fold points, $ID$):} At an edge midpoint $\mathbf{e}_0$, the two perpendicular mirror planes of $I_h$ through $\mathbf{e}_0$ diagonalize the tangent Hessian along the vertex-to-vertex edge direction (eigenvalue $+\frac{24}{5}\phi > 0$, rising toward two $Ico$ maxima) and the orthogonal face-to-face direction (eigenvalue $+\frac{24}{5}\psi = -\frac{24}{5}\phi^{-1} < 0$, descending toward two $D$ minima), giving mixed Morse index~$1$, Poincar\'e--Hopf index $-1$, and principal curvature ratio $\psi/\phi = -\phi^{-2}$.
\end{enumerate}

\subsection{Poincar\'e--Hopf and Orbifold Euler Characteristic}

Summing the Poincar\'e--Hopf indices across the three non-degenerate axis orbits reproduces the Euler characteristic of the two-sphere:
\begin{equation}
12(+1) + 20(+1) + 30(-1) \;=\; +2 \;=\; \chi(S^2).
\end{equation}
On the quotient orbifold $S^2/I$---topologically a sphere with three cone points of orders $(2, 3, 5)$ and orbifold Euler characteristic
\[
\chi_{\mathrm{orb}}(S^2/I) \;=\; 2 - \Bigl(1 - \frac{1}{2}\Bigr) - \Bigl(1 - \frac{1}{3}\Bigr) - \Bigl(1 - \frac{1}{5}\Bigr) \;=\; \frac{1}{30} \;=\; \frac{\chi(S^2)}{|I|}
\]
---the three-cone projection of $S_6$ attains its global maximum at the order-$5$ cone point, its global minimum at the order-$3$ cone point, and a topological pass at the order-$2$ cone point, while the B\'ezout resultant $-\frac{254{,}803{,}968}{625} \neq 0$ of Theorem~\ref{thm:bezout-62} proves rigorously that no cancelling critical pairs exist in the smooth interior of $S^2/I$.


\end{document}